\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Sha}{\mathrm{Sh}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\tor}{\mathrm{tors}}
\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}[lemma]{Theorem}
\title[Multiquadratic rank growth]{Simultaneous multiquadratic rank growth for abelian varieties with local conditions and discriminant counts}
\subjclass[2020]{Primary 11G05, 11G10. Secondary 11D72, 11N36, 11R21}
\hypersetup{pdftitle={Simultaneous multiquadratic rank growth for abelian varieties with local conditions and discriminant counts},pdfsubject={Research manuscript}}
\keywords{Powerful numbers, quadratic twists, discriminants, ranks, squarefree sieve}
\begin{document}
\begin{abstract}
We count multiquadratic fields in which several abelian varieties
gain rank while preserving torsion and prescribed local splitting.
For each finite list of elliptic curves over a number field, one
can obtain rank gains of order at least \(b^2\log b\) in degree
\(2^b\). We give discriminant estimates, including counts at
fixed ramification size, and construct towers with simultaneous
rank jumps at every sufficiently late quadratic step.
For targets receiving a nonzero homomorphism from the Jacobian
of a double cover with split branch locus these jumps can exceed
every fixed polynomial in \(b\).
For a rational cover with one quadratic branch orbit and all other
branch points rational, we count distinct contributing twists with
prime support bounded by an arbitrarily small power of the height.
Multiplication in the quadratic field and a theorem of Lachand on
linear forms give a bound on exceptional primes for the relative
rank jumps. For two quadratic orbits and locally realizable
conditions we obtain at least a constant times
\(X^2/(\log X)^4\) classes with both height and prime support
bounded by \(X\). In a different construction using rational twist
results of Kriz and Li, the curves of conductors 37 and 243
specified below simultaneously have rank equal to the degree
in every finite subfield of one multiquadratic tower. We compute
the integral character index and factor the leading coefficient
quotient into rational twist quotients. For the curve with complex
multiplication we isolate the additional consequence of a recent
preprint of Wan, Xiang and Xu. For every fixed degree bound we
obtain infinitely many twists of each curve admitting integral
normal bases compatible under trace over all subfields up to
that degree in one infinite tower. In all degrees two compatible
orbits generate the full groups integrally. Over every infinite
intermediate base we obtain compatible integral bases of countable
rank. For discrete modules with regular dyadic completions over
elementary abelian two-groups we give a classification in all
cardinalities, cancellation and the exact simultaneous generator
count. A separate weighted count
transfers any density-one condition to all nontrivial characters
of a varying field, with a sharp universal logarithmic exponent.
This determines simultaneous Selmer corank profiles for arbitrary
finite lists over the rationals. With an explicit low-corank
input it also transfers the full leading coefficient formula.
In the integral module classification, the classes invisible
on all character subspaces of dimension at most \(h\ge2\)
are exactly the multiples of \(2^{h-2}\).
\end{abstract}
\maketitle
\enlargethispage{4pt}\tableofcontents
\section{Introduction}
Write \(E:y^2=f(x)=x^3+x+2\). For a number field \(F\) and a finite set \(S\) of finite places containing all places over 2, let \(\mathcal U(F,S)\) consist of quadruples \(a\in(F^\times)^4\) such that
\[
 a_0=1,\quad \sum_{i=0}^3 a_i=0,\quad a_i+a_j\ne0\ (i\ne j),\qquad
 v(a_i)-\min_j v(a_j)\in\{0\}\cup\Z_{\ge7}\quad(v\notin S).
\]
Valuations are additive and normalized. The minimum makes the power condition projective. We use the named external input
\begin{equation}\tag{SF}\label{sf}
 \#\mathcal U(F,S)=\infty\quad\Longleftrightarrow\quad \#E(F)=\infty
\end{equation}
of Alp\"oge, Anonymous and Claude \cite{sf}. The affine formulation there differs by one point. We also isolate the rational rank assertion of \cite[Theorem 1.1]{bsd} as (R). Neither assertion enters our count of fields. The implication from positive rank to infinitely many sums is proved directly in the companion paper \cite[Section 3]{iib}.

The twist decomposition is classical and is used explicitly in \cite[Section 16.2]{bsd}. Costa and Lozano-Robledo \cite{costa} construct twists with prescribed sign and a point, and obtain multiquadratic rank growth. Here the focus is a specified curve dictated by \eqref{sf}, simultaneous positive signs for \emph{all} characters, a count with multiplicities removed, and a comparison with a tower of rank zero. Rubin and Silverberg \cite[Corollary 3.3]{rs} give the underlying two-section family. Our additional requirements concern specialization at every retained parameter, simultaneous local conditions, and a count of distinct fields. For positive sign the bound reported in the abstract of \cite{costa} includes \(\max(2m,2^{m-1})\) under parity or further hypotheses. Our assertion for the sextic data uses no rank parity conjecture and makes no claim of a rank record at a given degree.

\subsection{Main results}
For \(n\ge1\) put
\[
 t_n=112n+16,\qquad A(n)=\tfrac12 f(t_n)
 =(t_n+1)(t_n^2-t_n+2)/2,\qquad c_0=112^3/2 .
\]
For fixed \(m\ge1\) take tuples \(\boldsymbol n\) with \(\prod_i A(n_i)\) squarefree. Put \(a_i=A(n_i)\) in formulas for fields, independently of the coordinates used in \(\mathcal U\), and set
\[
 K_{\boldsymbol n}=\Q(\sqrt{2a_1},\ldots,\sqrt{2a_m}),\qquad
 \Delta_m=\prod_p p^{-2m}\#\{\boldsymbol u\bmod p^2:p^2\nmid\prod_i A(u_i)\}.
\]
\begin{introtheorem}[Discriminant asymptotic]\label{fields}
The fields are totally real of degree \(2^m\) and \(\Delta_m>0\). Let \(N_m(X)\) count the distinct fields of this construction of absolute discriminant at most \(X\). With \(Z=\bigl(\frac{X^{1/2^{m-1}}}{8c_0^m}\bigr)^{1/3}\), one has
\[
 |\operatorname{disc}K_{\boldsymbol n}|=(8\textstyle\prod_i a_i)^{2^{m-1}},
 \qquad N_m(X)\sim \frac{\Delta_m}{m!(m-1)!}\,Z(\log Z)^{m-1}.
\]
\abcproof{count}
\end{introtheorem}
Write \(w(A)\) for the global root number of an elliptic curve \(A\),
\(A^d\) for its quadratic twist by \(d\), and \(\Sha(A/L)\) for
the kernel of localization on \(H^1(L,A)\). For rational square
classes \(d\), \(\chi_d\) denotes the associated quadratic character,
evaluated on primes by the Kronecker symbol of the fundamental
discriminant. An everywhere locally trivial subgroup of a first
cohomology group is the kernel of restriction to all completions.
For a finite multiquadratic \(K\), write \(D_K=\{d\in\Q^\times/\Q^{\times2}:\sqrt d\in K\}\). Its elements index the quadratic characters, including the trivial one. We use \(E^d:Y^2=X^3+d^2X+2d^3\).
\begin{introtheorem}[Positive signs and rank growth]\label{growth}
For every field in Theorem~\ref{fields},
\[
 w(E^d)=+1\quad(d\in D_K),\qquad \rk E(K)\ge m,\qquad
 \ord_{s=1}L(E/K,s)\ge 2m .
\]
For every prime \(p\), writing \(s_p\) for the full \(p^\infty\)-Selmer corank, one also has
\[
 s_p(E/K)=\rk E(K)+\operatorname{corank}_{\Z_p}\Sha(E/K)[p^\infty]\ge2m.
\]
Either \textup{(R)} for the \(m\) generating twists or finiteness of \(\Sha(E/K)[p^\infty]\) at one prime alone gives \(\rk E(K)\ge2m\). Unconditionally, we have \(\#\mathcal U(K,S)=\infty\) for every allowed \(S\).
\abcproof{growthproof}
\end{introtheorem}
\begin{introtheorem}[Same signs, opposite outcome]\label{zero}
There is an infinite totally real multiquadratic extension \(K_\infty/\Q\) such that for every finite subfield \(F\),
\[
 w(E^d)=+1\ (d\in D_F),\qquad E(K_\infty)=E(F)=E(\Q).
\]
Under \eqref{sf}, \(\mathcal U(F,S)\) is finite for every allowed \(S\).
\abcproof{tower}
\end{introtheorem}
The last assertion concerns each finite field separately. No uniform bound on the sizes of the finite sets is implicit.

\subsection{A second family and its generalization}
Use variables \(u,v\), and put
\[
 B=u^2+4v^2,\quad C_\pm=u^2\pm3uv+4v^2,\qquad
 C=C_+C_-,\qquad G=BC .
\]
Take \(M=128\cdot3\cdot7\), \(u>4v>0\), \((u,v)\equiv(15,1)\bmod M\).
Put \(A_*=G/16\), \(d=3A_*\). For a tuple of \(m\) such pairs require \(\prod_i A_{*,i}\) squarefree and set \(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_m})\). Define
\begin{align*}
 \Lambda&=M^{-2}\operatorname{area}\{(u,v)\in\R^2:u>4v>0,\ G(u,v)\le16\},\\
 \Delta_m^*&=\prod_{p\nmid M}p^{-4m}
 \#\{(\boldsymbol u,\boldsymbol v)\bmod p^2:p^2\nmid\textstyle\prod_i G(u_i,v_i)\}.
\end{align*}

\begin{introtheorem}[A rank-two family with a discriminant asymptotic]\label{sextic}
Every such field is totally real of degree \(2^m\), with
\[
 |\operatorname{disc} F|=(3\textstyle\prod_i A_{*,i})^{2^{m-1}},
 \qquad w(E^b)=1\quad(b\in D_F).
\]
For every prime \(p\) the following bounds hold without \textup{(R)}, \eqref{sf} or any finiteness assumption on Tate--Shafarevich groups.
\[
 \rk E(F)\ge2m,\qquad
 \ord_{s=1} L(E/F,s)\ge2m,\qquad
 \operatorname{corank}_{\Z_p}\Sel_{p^\infty}(E/F)\ge2m .
\]
The everywhere locally trivial subgroup of \(H^1(F,E[p^\infty])\) has corank at least \(m\). Unconditionally, \(\mathcal U(F,S)\) is infinite. For fixed \(m\), the number \(N_m^*(X)\) of distinct fields in this family of absolute discriminant at most \(X\) satisfies, with \(Z=X^{1/2^{m-1}}/3\),
\[
 N_m^*(X)\sim
 \frac{\Lambda^m\Delta_m^*}{3^{m-1}m!(m-1)!}\,Z^{1/3}(\log Z)^{m-1},
 \qquad \Lambda^m\Delta_m^*>0 .
\]
\abcproof{sec:sextic}
\end{introtheorem}

Let \(E_0:y^2=x(x^2+ax+b)\) with \(a,b\in\Z\), \(ab(a^2-4b)\ne0\). The construction below includes split two-torsion. We separate a local seed from the count. Define
\[
 B_0=u^2+b^2v^2,\qquad C_0=B_0^2-a^2b u^2v^2,\qquad
 G_0=B_0 C_0,\qquad g=-abG_0 .
\]
Select a primitive integral vector \(P_0\) with \(g(P_0)\ne0\) and let \(d_0\) be the signed squarefree part of \(g(P_0)\). Write \(D_0\) for its fundamental discriminant, with \(D_0=1\) if \(d_0=1\).

\begin{introtheorem}[A prescribed local seed]\label{sxall}
For any fixed \(m\ge1\), there is a family of degree \(2^m\) multiquadratic fields \(F\) with generators \(d_i=d_0 A_i\), \(A_i>1\) pairwise coprime and squarefree. At any prescribed finite set of places, including all bad places and those above \(2\), all \(d_i\) can be required to have the local square class of \(d_0\). At infinity their signs are those of \(d_0\). One has
\[
 \rk E_0(F)\ge \rk E_0(\Q)+2m,\qquad
 |\operatorname{disc} F|=(|D_0|\textstyle\prod_i A_i)^{2^{m-1}} .
\]
A product of an even number of generating classes gives root number \(w(E_0)\), and an odd product gives \(w(E_0^{d_0})\). The everywhere locally trivial corank is at least \(m\) for every \(p\). There is a positive explicit \(\kappa\) for this family such that its count by discriminant is asymptotic to
\[
 \kappa X^{1/(3\cdot2^{m-1})}(\log X)^{m-1}.
\]
The family may be required to be disjoint from any given finite extension.
\abcproof{sxgeneral}
\end{introtheorem}

\subsection{Arbitrary rational elliptic curves}
For an elliptic curve \(A/L\), let \(h_p(A/L)\) be the \(\Z_p\)-corank of the everywhere locally trivial subgroup of \(H^1(L,A[p^\infty])\). Write \(s_p(A/L)\) for the full Selmer corank. A subscript \(\tor\) denotes the torsion subgroup.

\begin{introtheorem}[Quartic count with prescribed local data]\label{quarticfamily}
Let \(A/\Q\) be any elliptic curve of conductor \(N_A\), \(B/\Q\) a finite extension, and \(m\ge1\). Fix a finite set \(S_0\) of primes containing those dividing \(2N_A\). Prescribe signs \(\varepsilon_i,\eta_{i,\ell}\in\{\pm1\}\) for \(1\le i\le m\), \(\ell\in S_0\). There is a family of degree \(2^m\) fields \(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_m})\), with pairwise coprime odd fundamental discriminants \(d_i\) of absolute value greater than one, satisfying
\[
 \operatorname{sgn}(d_i)=\varepsilon_i,\quad
 \chi_{d_i}(\ell)=\eta_{i,\ell},\quad
 F\cap B=\Q,\quad A(F)_{\tor}=A(\Q)_{\tor}.
\]
All \(d_i\) are prime to \(\operatorname{disc}B\). Put
\[
 w_I=w(A)\prod_{i\in I}\left(\varepsilon_i
 \prod_{\ell\mid N_A}\eta_{i,\ell}^{v_\ell(N_A)}\right),
 \quad k_+=\#\{i:w_{\{i\}}=1\},\quad
 k_-=\#\{I\ne\varnothing:w_I=-1\}.
\]
These are the root numbers of the corresponding twists. For every prime \(p\),
\begin{align*}
 \rk A(F)&\ge\rk A(\Q)+m,\\
 s_p(A/F)&\ge s_p(A/\Q)+2k_++k_-,\\
 h_p(A/F)&\ge h_p(A/\Q)+k_+.
\end{align*}
For this family the number of distinct fields up to absolute discriminant \(X\) is asymptotic to
\[
 \kappa X^{1/(2\cdot2^{m-1})}(\log X)^{m-1},\qquad \kappa>0.
\]
One can take \(k_+=m\) by choosing \(\varepsilon_i=w(A)\) and all \(\eta_{i,\ell}=1\).
\abcproof{allcurves}
\end{introtheorem}
For \(j(A)\notin\{0,1728\}\), Proposition~\ref{torsionfree} obtains two independent points per generator with a different counting bound. The two statements do not require the same choice of local data.

Proposition~\ref{split12} improves the logarithmic factor when the ordered pairs of quartic roots have small orbits. Proposition~\ref{surplus} uses a fixed subfield to improve the discriminant power under a rank condition, with explicit examples in Corollary~\ref{rankthree5}.

Corollary~\ref{manythree} applies a supply of rank-three twists. Proposition~\ref{self6} pairs characters. Corollary~\ref{cm6} treats two exceptional invariants in all degrees \(2^m,\ m\ge2\), with restrictions on the avoidance field. Proposition~\ref{sparse6} quantifies the remaining rank obstruction for arbitrary curves.
\subsection{Arbitrary ground fields and normal closures}
Write \(C_2=\Z/2\Z\).
For an elliptic curve \(A/K\) over a number field write \(e_K=\operatorname{rank}_{\Z}\operatorname{End}_K(A)\). Thus \(e_K=2\) if the complex multiplication is defined over the ground field and \(e_K=1\) otherwise.
\begin{introtheorem}[Local data over number fields]\label{relative7}
Let \(K\) be a number field, \(A/K\) any elliptic curve, \(m\ge1\) fixed and \(B/K\) finite. For each of \(m\) ordered generators prescribe arbitrary local square classes at a fixed finite set of places of \(K\), independently. There is a family of \(C_2^m\)-extensions \(L/K\) with such generators, disjoint from \(B\) and satisfying
\[
 A(L)_{\tor}=A(K)_{\tor},\qquad
 \rk A(L)-\rk A(K)\ge m e_K .
\]
Its number of distinct fields over \(K\) of absolute discriminant at most \(X\) is asymptotic to
\[
 \kappa X^{1/2^m}(\log X)^{m-1},\qquad\kappa>0 .
\]
One can require that outside a fixed finite set the ramification sets of the generators be pairwise disjoint and nonempty.
\abcproof{relativeproof7}
\end{introtheorem}
The count concerns a selected family. Ramified local data can be imposed even at places over two. Theorem~\ref{quarticfamily} gives additional assertions on fine Selmer groups over \(\Q\). The factor \(e_K\) counts independent points without a parity conjecture. Proposition~\ref{generic7} doubles that gain for \(j\ne0,1728\) with a slower counting bound over the same arbitrary ground field.

\subsection{Simultaneous growth in intermediate fields}
Let \(K\) be a number field and \(G_1,\ldots,G_m\in K[u,v]\)
separable binary forms of the same even degree \(r\ge4\), with
\(m\ge1\). For any smooth projective curve \(C\) write \(J(C)\) for its Jacobian. Let \(C_i\) be the smooth projective double cover with
affine equation \(y^2=G_i(t,1)\), and put
\[
 h_i(A)=\rk_{\Z}\operatorname{Hom}_K(J(C_i),A).
\]
Allow the forms to coincide. For a square class \(d\) write
\(A^{(d)}\) for the quadratic twist by inversion.

\begin{introtheorem}[Simultaneous specialization and counting]\label{hom8}
Assume each irreducible factor of every \(G_i\) over \(K\) has
degree at most five. Fix a finite list of abelian varieties \(A/K\),
a finite extension \(B/K\) and, at finitely many places for each
\(i\), square classes of nonzero local values of \(G_i\).
There is a selected family of distinct \(C_2^m\)-extensions
\[
 L=K(\sqrt{d_1},\ldots,\sqrt{d_m}),\qquad d_i=G_i(u_i,v_i),
\]
disjoint from \(B\) over \(K\) and realizing the prescriptions.
For every listed \(A\) and every \(K\subseteq F\subseteq L\),
\[
 \begin{gathered}
 A(F)_{\tor}=A(K)_{\tor},\qquad
 \rk A^{(d_i)}(K)\ge h_i(A)\quad(1\le i\le m),\\
 \rk A(F)\ \ge\ \rk A(K)+
 \sum_{i:\ K(\sqrt{d_i})\subseteq F} h_i(A).
 \end{gathered}
\]
The number of fields in the family of absolute discriminant at most
\(X\) is asymptotic to
\[
 c X^{2/(r\,2^{m-1})}(\log X)^{m-1},\qquad c>0.
\]
The joint limit and mixed moment assertions of \cite[Theorem A]{types8}
and its relative genus group laws \cite[Theorem B]{types8} hold on
this same family, with \(p=2\) and the chosen local data.
\abcproof{simproof8}
\end{introtheorem}

Only generating characters contained in the intermediate field
enter the bound. A quadratic subfield associated solely with a
product of two or more generators need not receive a contribution.
The coefficient can also be zero if a target has no corresponding
Jacobian factor. For sextics Corollary~\ref{recip8} below gives
gain \(2m e_K\) over the full field under a rational two-torsion
condition. Example~\ref{pair8} exhibits simultaneous growth for
two geometrically nonisogenous curves.

\subsection{What quartic parameters can supply generically}
In this subsection and Section~\ref{rigidproof9}, \(F\) denotes a function field. Let \(n,m\ge1\) and put \(F=K(t_1,\ldots,t_n)\) with independent variables over a
number field. Let \(W\subset F^\times/F^{\times2}\) be a space
of dimension \(m\) over \(\F_2\) which stays of dimension \(m\)
over \(\bar K(t_1,\ldots,t_n)\). Put \(F_W=F(\sqrt w:w\in W)\),
using arbitrary representatives, and let \(F_i\) be the rational
function field over \(K\) omitting \(t_i\). In the \(i\)-th
projective line over \(\overline{F_i}\), write \(B_i(w)\) for the
points where \(w\) has odd order, including infinity if applicable.
Set
\[
 B_i=\bigcup_{w\in W}B_i(w),\qquad
 S(w)=\{i:B_i(w)\ne\varnothing\}.
\]
Call a nonidentity class \(w\) contributing for \(A/K\) if the
twist \(A^{(w)}(F)\) has positive rank.

\begin{introtheorem}[Generic rigidity with at most four branch points]\label{rigid9}
Assume \(|B_i|\le4\) for each \(i\). For any finite list of
abelian varieties over \(K\), the classes contributing to at least
one member have pairwise disjoint nonempty supports \(S(w)\).
They are independent in \(W\). For an elliptic curve \(A/K\),
let \(b_A\) count the classes contributing to it. Then
\[
 \rk A(F_W)-\rk A(K)=e_K b_A
 \le e_K\min(m,n).
\]
When \(m=n\), equality in the bound holds precisely when, after
changing generators and reordering variables, a basis of \(W\)
consists of individual classes \(w_i(t_i)\) with four branch
points and double-cover Jacobian \(K\)-isogenous to \(A\).
\abcproof{rigidproof9}
\end{introtheorem}

This bounds rational sections even if the original generators mix
the variables. The bound does not apply to extra points arising
only upon specialization, or to rank supplied by constant subfields.
For elliptic curves with \(e_K=1\) the gain \(2m\) therefore needs
an additional ingredient in this class of constructions.

\subsection{Many more characters than generators}
The preceding rigidity suggests using a large branch set on
one line and reusing its factors in different characters.
For the following result the generators are not subject to
independent local prescriptions.

\begin{introtheorem}[Ranks from shared factors]\label{grid10}
Let \(A/K\) be an elliptic curve over a number field with a
nonzero rational point of order two, and \(B/K\) any finite
extension. Put \(\nu=2\) for full rational two-torsion and
\(\nu=3/2\) otherwise. There is \(c_0>0\) depending on
\(A,K,B\) such that for every sufficiently large \(m\) and
every \(0\le b<m\) with \(b\) sufficiently large, there is a
selected family of \(C_2^m\)-extensions \(L/K\), disjoint from
\(B\) and with unchanged torsion, satisfying
\[
 \rk A(L)-\rk A(K)\ \ge\
 e_K\big(m-b+c_0 b^\nu\big).
\]
The number of distinct fields through absolute discriminant
\(X\) is asymptotic to
\[
 c_{m,b} X^{1/2^m}(\log X)^{m-b-1},
 \qquad c_{m,b}>0,
\]
with \(m,b\) fixed in this limit. One can attain gain at least
\(2me_K\) with \(b=O_{A,K,B}(m^{1/\nu})\).
\abcproof{gridproof10}
\end{introtheorem}

Thus the discriminant power of the quartic construction survives,
with a cost in the logarithmic exponent. The result applies after
a fixed extension to every elliptic curve, but the next result works directly over the original base using a different source of characters.
Over the rationals Costa and Lozano-Robledo \cite{costa} give
larger exponential lower bounds under parity or alternative
technical assumptions. Here each counted character is supplied
by a point, without a parity input.

\subsection{Small prime support on any elliptic curve}
For a general cubic, one can replace exact reuse of polynomial factors by reuse of prime ideals. We isolate a bound for all curves over the original base.

\begin{introtheorem}[Many characters on an arbitrary curve]\label{allrank10}
Let \(A/K\) be any elliptic curve over a number field, \(B/K\) finite. There exists \(c_1>0\) depending on \(A,K,B\) such that for every sufficiently large \(b\) and every \(m>b\) there is a selected family of \(C_2^m\)-extensions \(L/K\), disjoint from \(B\) and preserving torsion, with
\[
 \rk A(L)-\rk A(K)\ \ge\ c_1 e_K b^2\log b.
\]
The rank in this bound is supplied by a fixed \(C_2^b\)-subfield, which may itself be used for the bound at \(m=b\). For fixed \(m>b\) the number of distinct fields in the family up to absolute discriminant \(X\) is asymptotic to
\[
 c_{m,b}' X^{1/2^{m-1}}(\log X)^{2^{m-b}-2},
 \qquad c_{m,b}'>0.
\]
In particular for all sufficiently large \(m\) one can obtain a gain of \(2me_K\) with \(b=O(\sqrt{m/\log m})\). Alternatively one may require trivial classes at any fixed finite set of places, including all the archimedean places, with the bound \(c_\epsilon e_K b^{2-\epsilon}\) for each fixed \(0<\epsilon<1\) in place of the displayed rank bound. In this alternative the fixed subfield can be chosen with inertia spanning, split at the real places and unramified above two.
\abcproof{smallproof10}
\end{introtheorem}

The proof is independent of parity and of the factorization of the cubic. We compare with friable values of binary forms \cite{fri10}. Our construction needs only a supply of distinct square classes, not positive density in a box. The asymptotic uses the intrinsic family in \cite[Theorem D]{types8}, with no requirements that the varying characters supply points. It is a different counting problem from requiring independent rank growth in each of the varying generators. Neither the asymptotic nor its leading constant is uniform in \(m\).

\subsection{Local splitting and rank in new character spaces}
For an elementary quadratic extension \(L/K\) let \(W_L\) be its space of square classes in \(K^\times/K^{\times2}\), equivalently its character group with values in \(\{1,-1\}\). A class contributes for \(A\) if the corresponding eigenspace of \(A(L)\otimes\Q\) is nonzero. For \(K\subseteq J\subseteq L\) the classes outside \(W_J\) measure the gain over \(J\). In the next result both fields of the last quadratic step may be chosen.

\begin{introtheorem}[Full local bound and relative gains]\label{fresh11}
For any finite nonempty list of elliptic curves over \(K\), any finite \(B/K\) and any fixed finite set of places \(S\), the bound \(c_1e_K b^2\log b\) of Theorem~\ref{allrank10} holds simultaneously for every curve with splitting at \(S\), with the same exponents in the field count and positive constants allowed to depend on the list and splitting conditions. Here \(e_K\) is taken for the individual curve. The same improvement holds in the second version of Corollary~\ref{rankfix10} with its stated local convention.

There is also a nested sequence of multiquadratic fields \(L_i/K\) of degrees \(2^i\), starting with \(L_0=K\), disjoint from \(B\), split at \(S\), with unchanged torsion for every curve. For infinitely many \(b\), simultaneously for the list,
\[
 \rk A(L_b)-\rk A(L_{b-1})\ \ge\ c_* e_K b^2\log b,\qquad c_*>0.
\]
More precisely for each such \(b\) one can take \(r=\lfloor2\log_2 b\rfloor-C_{\rm pr}\) for a fixed nonnegative integer \(C_{\rm pr}\) and have at least \(c_* b^2\log b/2^r\) contributing classes for each curve in every nonzero coset of \(W_{L_{b-r}}\) in \(W_{L_b}\).
\abcproof{avoidproof11}
\end{introtheorem}
The relative assertion concerns growing degrees. For a fixed \(b\), the complement used in counting fields of degree \(2^m\) still need not contribute a point. In particular the theorem does not bound the ranks of infinitely many quadratic extensions of one prescribed field by a superlinear function of its degree exponent.

\subsection{Growth at every sufficiently late step}
For an elliptic curve in a monic cubic model let \(g\) be the largest degree of an irreducible factor of the cubic over \(K\). Thus \(g=1\) for full rational two-torsion, \(g=2\) for exactly one nonidentity rational two-torsion point, and \(g=3\) otherwise. For \(g>1\) mark each good prime where the nonlinear factor has a residual root. For \(g=1\) mark all good primes.

\begin{introtheorem}[Relative rank throughout a tower]\label{steps12}
Let \(K\) be any number field, \(A/K\) any elliptic curve, \(B/K\) finite and \(S\) any fixed finite set of places. There is a nested tower of multiquadratic fields \(L_b/K\) of degrees \(2^b\), with \(L_0=K\), split at \(S\), disjoint from \(B\), and with \(A(L_b)_{\tor}=A(K)_{\tor}\). At every sufficiently large integer \(b\),
\[
 \rk A(L_b)-\rk A(L_{b-1})
 \gg e_K\, b^{\gamma_g}/(\log b)^{124},
 \qquad(\gamma_1,\gamma_2,\gamma_3)=(3,1,1/2).
\]
One may compute \(g\) and the marked set on a \(K\)-isogenous model. The tower works simultaneously for any finite list admitting models with the same \(g\) and the same marked set up to finitely many primes.
\abcproof{stepsproof12}
\end{introtheorem}
In particular the relative bound is superquadratic at every late step for curves isogenous to ones with full rational two-torsion. The other two bounds give growth at every late step with a smaller exponent than the intermittent gain in Theorem~\ref{fresh11}. The towers need not coincide.

\begin{introcorollary}[Total rank beyond every fixed polynomial]\label{rational12}
If each listed curve over \(K\) is \(K\)-isogenous to the base change of an elliptic curve over \(\Q\) with full rational two-torsion, one can retain the first relative bound of Theorem~\ref{steps12} and also have, in the same tower,
\[
 \lim_{b\to\infty}\frac{\rk A(L_b)}{b^D}=+\infty
 \qquad\text{for every fixed }D>0.
\]
\abcproof{stepsproof12}
\end{introcorollary}
We use Lachand's theorem on simultaneous smooth values of linear forms \cite{lach12} only for the total bound. Its fixed-coefficient hypothesis would need attention if one tried to prescribe the last prime in this argument.

\subsection{When the complementary characters must contribute}
Fix a number field \(K\), a finite extension \(B/K\), a finite nonempty list of elliptic curves over \(K\), and any multiquadratic \(J/K\) of degree \(2^b\), including \(J=K\). For example one can use a field of large rank from Theorem~\ref{fresh11} or Theorem~\ref{steps12}. Let \(w\ge1\), \(m=b+w\), and assign to each of \(w\) positions a curve \(A_i\) in the list, with repetitions allowed. For a finite set \(S_0\) of places let \(R_{S_0}(d)\) be the product of norms of finite primes outside \(S_0\) where the square class \(d\) has odd valuation. Put \(Y=X^{1/2^{m-1}}\).

\begin{introtheorem}[Escaping complements]\label{escape12}
For any \(0<\theta<1/w\) and fixed \(S_0\), there is a selected family of multiquadratic fields \(L/K\) of degree \(2^m\) containing \(J\), with \(L\cap B=J\cap B\) and \(A(L)_{\tor}=A(J)_{\tor}\) for every listed curve \(A\). There is a complement to \(W_J\) in \(W_L\) with basis \(d_1,\ldots,d_w\) giving
\[
 \rk A_i^{(d_i)}(K)\ge e_K(A_i).
\]
For each sufficiently large field in the family,
\[
 R_{S_0}(d)\ge |\operatorname{disc} L|^{\theta/2^{m-1}}
 \quad(d\in W_L\setminus W_J).
\]
With arbitrary fixed local prescriptions on these basis elements at \(S_0\) the family count through absolute discriminant \(X\) is asymptotic to
\[
 c\,Y^{1/2}(\log Y)^{w-1},\qquad c>0.
\]
Over \(\Q\), dropping the local prescriptions on the complement, a second family with the same escape bound has count
\[
 \gg_\epsilon Y^{1-\epsilon}\qquad(\epsilon>0).
\]
\abcproof{movingproof12}
\end{introtheorem}
For a single curve the gain over any intermediate field containing \(J\) is at least \(e_K\) times its codimension in the extension, measured by the logarithm to base two of the relative degree. The rational count uses modular nonvanishing \cite{pp12,pom12} and the analytic rank-one theorem \cite{gzk12}. Neither construction requires the parity conjecture. The new field counts do not assert a positive proportion of the family in Theorem~\ref{allrank10}.

\subsection{Faster than every power at every late step}
Consider a finite list of smooth geometrically connected double
covers \(C\to\mathbf P^1_K\) of positive genus with every geometric
branch point rational over \(K\). For a finite list of abelian
varieties over \(K\) put
\[
 h(A)=\max_C\rk_{\Z}\operatorname{Hom}_K(J(C),A)
\]
and assume \(h(A)>0\) for each listed variety. The curves need
not have the same genus. This includes any list of elliptic curves
\(K\)-isogenous to curves with full rational two-torsion.

\begin{introtheorem}[Superpolynomial relative growth]\label{fast13}
For every finite extension \(B/K\) and finite set of places \(S\)
there is one tower of multiquadratic fields \(L_b/K\) of degree
\(2^b\), \(L_0=K\), split at \(S\), disjoint from \(B\), with
unchanged torsion on every listed variety. Simultaneously, for
every fixed real \(D>0\),
\[
 \lim_{b\to\infty}
 \frac{\rk A(L_b)-\rk A(L_{b-1})}{h(A)b^D}=+\infty .
\]
More precisely, for fixed \(R\ge1\), \(D>0\) and all sufficiently
large \(Y\), take any nonempty set of primes outside \(S\) of norms
at least \(Y\) and product of norms at most \(Y^R\). There are
at least \(Y^D\) square classes with odd support at norms at least
\(Y\) equal to this set, locally trivial at \(S\), and satisfying
\(\rk A^{(d)}(K)\ge h(A)\) for the specified \(A\), where \(d\)
denotes the class. The classes may depend on \(A\).
\abcproof{fastproof13}
\end{introtheorem}

Proposition~\ref{height13} gives a quantitative version with arbitrary
fixed local square classes. Here relative height is the absolute
multiplicative Weil height raised to \([K:\Q]\), and \(N\) denotes
absolute ideal norm. At relative height at most \(C_{\rm ht} X\)
the count of classes on the cover has order \(X^2/N\mathfrak P\)
over every number field, where \(X=Y^a\), \(a\ge2\) is any fixed
integer, and \(\mathfrak P\) prescribes the odd support at norms
at least \(Y\), with \(N\mathfrak P\le c_* X\).
The parameter \(b\) is the logarithm of the field degree to base
two. The split result strengthens Corollary~\ref{rational12} both
in the ground field and in the quantifier on the rank jumps.
The new proof uses the finite configuration theorem of Furstenberg
and Katznelson \cite{fk13}. We choose many algebraic multipliers
with small prime factors before applying it. Marked prime divisors
of the linear factors then force a determinant to vanish when two
specializations have the same square class and the same assignment
of marked primes. This avoids a divisor bound loss.
The claim on relative jumps does not assert exponential
growth, or the same estimate for nonsplit covers.

\subsection{All characters outside a prescribed space}
There is a second setting where every lift of a new character
contributes. We specify the required input on rational twists.
A finite list of elliptic curves \(E_i/\Q\) has an associated
set \(\mathcal P\) of rational primes of density \(\delta>0\),
given up to finitely many exceptions by a union of Frobenius classes
in a fixed finite Galois extension of \(\Q\). Let \(M\) be a fixed
positive multiple of eight. Assume that for every positive squarefree
\(d\) supported on \(\mathcal P\), locally square at all primes
dividing \(M\), each \(E_i^{(d)}(\Q)\) has rank one. Include \(d=1\).
We give concrete sufficient hypotheses from Kriz and Li \cite{kl13}
below.

Take a number field \(K\), abelian varieties \(A/K\) in a finite
list, and a multiquadratic \(J/K\) with \([J:K]=2^b\).
For each \(A\) and each class \(c\in W_J\) assume that some
\(E_i\) in the list has a nonzero \(K\)-homomorphism to \(A^{(c)}\)
after base change. Here \(W_J\) is the space of quadratic classes
defining \(J/K\), including the identity class. Write \(d_K=[K:\Q]\).

\begin{introtheorem}[Simultaneous rank in every exterior character]\label{every13}
Fix \(B/K\) finite and \(S\) a finite set of places. For \(w\ge1\)
put \(m=b+w,\ \nu=2^w-1\) and \(Y=X^{1/(d_K2^{m-1})}\).
For any fixed \(0<\theta<2^{w-1}/\nu\) there is a selected
family with
\[
 \asymp Y(\log Y)^{\delta\nu-1}
\]
distinct multiquadratic \(L/K\) containing \(J\) with
\([L:K]=2^m\), \(|\operatorname{disc}L|\le X\),
\(L\cap B=J\cap B\), and a complementary field split at \(S\).
For each such field, \(A(L)_{\tor}=A(J)_{\tor}\) and
\[
 \begin{aligned}
 R_S(d)&\ge|\operatorname{disc}L|^{\theta/2^{m-1}}
                      &&(d\in W_L\setminus W_J),\\
 \rk A^{(d)}(K)&\ge 1  &&(d\in W_L),\\
 \rk A(F')-\rk A(F)&\ge [F':K]-[F:K]
                      &&(K\subseteq F\subseteq F'\subseteq L).
 \end{aligned}
\]
The endpoint for \(\theta\) cannot be increased for fixed \(J,w\)
in any infinite family, irrespective of the rank hypothesis.
There is also an infinite nested tower extending \(J\), one
quadratic step at a time, with the same rank, torsion, intersection
and splitting properties, without the escape condition.
\abcproof{everyproof13}
\end{introtheorem}

\begin{introcorollary}[An explicit exponential tower]\label{curve13}
For \(E_*=37\mathrm{a}1:\ y^2+y=x^3-x\), \(K=J=\Q\), one
may take \(\delta=1/6\) and the rank of \(E_*\) in every
intermediate field is exactly its degree over \(\Q\). In particular
the rank jump from degree \(2^{j-1}\) to \(2^j\) is \(2^{j-1}\)
in the nested tower. The same statements about degree and rank
hold for \(J\) generated by any finite subset of the quadratic
generators of this tower, with torsion and intersection now measured
from \(J\).
\abcproof{everyproof13}
\end{introcorollary}

The rank input for this example is already in \cite[Example 6.1]{kl13}.
Our use of it imposes the conditions on all characters at once
and counts the fields subject to an asymptotically optimal lower
bound on the support of each exterior class. The hypotheses on
\(W_J\) and the rational curves are essential to this application.
Theorem~\ref{escape12} remains available for arbitrary elliptic
curves and arbitrary prescribed subfields.

\subsection{Integral structure in the explicit tower}
For an abelian variety \(A\) over a number field \(D\) let
\(A(D)_{\rm fr}\) be the quotient by torsion. Write
\(\Sel_p(A/D)\) for the kernel of localization on
\(H^1(D,A[p])\) modulo the local Kummer images at all places.
Write \(\Sha(A/D)\) for the kernel of localization on \(H^1(D,A)\).
Here the 2-part of the Birch--Swinnerton-Dyer formula means that
the quotient of the actual leading coefficient by the predicted
one is rational and a 2-adic unit, with the usual periods,
regulator, Tamagawa and torsion factors and the order of \(\Sha\).
We use this only where the latter is finite.

\begin{introtheorem}[Integral structure for the curve of Corollary~\ref{curve13}]\label{regular13}
Let \(D\) be any intermediate field in either construction of that
corollary, \(G=\Gal(D/\Q)\), \(N=[D:\Q]=2^m\), and use \(E=E_*\) locally in this theorem and its proof.
The algebraic and analytic ranks are \(N\), the group \(\Sha(E/D)\) is finite of odd order,
and the 2-part of the Birch--Swinnerton-Dyer formula holds. Moreover
\[
 \begin{aligned}
 E(D)\otimes\Z_2&\simeq\Z_2[G],&
 \Sel_2(E/D)&\simeq\F_2[G].
 \end{aligned}
\]
For every \(h\ge1\), \(\Sel_{2^h}(E/D)\) is the regular
\((\Z/2^h\Z)[G]\)-module. There is an isomorphism
\[
 \Sha(E/D)\simeq\bigoplus_{d\in W_D}\Sha(E^{(d)}/\Q).
\]
In the nested tower the inverse limit of \(E(D)\otimes\Z_2\)
along its levels under trace is free of rank one over the completed
group ring of its Galois group.
The trace on points between any two nested intermediate fields is
surjective. If \(U\) is the sum in \(E(D)_{\rm fr}\) of the images
of \(E^{(d)}(\Q)_{\rm fr}\) for \(d\in W_D\), then
\[
 E(D)_{\rm fr}/U\simeq
 \bigoplus_{i=1}^{m}(\Z/2^i\Z)^{\binom mi}.
\]
The analytic and 2-part inputs on the rational twists come from
Kriz and Li \cite[Example 6.1]{kl13}. The integral calculation below
does not assume a general rank or leading coefficient formula.
\abcproof{regularproof13}
\end{introtheorem}
The point of the integral assertion is that a rational character
decomposition by itself does not determine the index of the sum of
the character lattices. Proposition~\ref{psel13} gives a criterion
for arbitrary finite \(p\)-groups.

\subsection{A quadratic branch orbit and the size of the exceptional set}
Let \(C/\Q\) be a smooth geometrically connected double cover of
the line of positive genus with exactly one pair of conjugate
quadratic branch points, defined over the quadratic field \(H\).
Assume that every other branch point is rational. There are then
at least two rational branch points. Write \(d(t)\) for the square
class of a nonbranch fibre over \(t\in\mathbf P^1(\Q)\). For a
finite set of places \(S\), prescribe classes in
\(\Q_v^\times/\Q_v^{\times2}\) at \(v\in S\). Let
\(A/\Q\) be an abelian variety and put
\(h_C=\rk_{\Z}\operatorname{Hom}_{\Q}(J(C),A)>0\).
Count distinct classes \(d(t)\) with these prescriptions,
\(\rk A^{(d(t))}(\Q)\ge h_C\), and absolute parameter height
at most \(X\). For \(t=[u:v]\) in coprime integer coordinates
this height is \(\max(|u|,|v|)\).

\begin{introtheorem}[Small prime support with a quadratic factor]\label{pair14}
For every \(0<\delta<1\) the count with every prime of odd
valuation at most \(X^\delta\) has order \(X^2\).
Fix also \(0<\alpha<1,\ a\ge2\) and put \(X=Y^a\).
For a prime \(p\) split in \(H\) with \(Y^\alpha<p\le Y\),
let \(M_p\) count classes under the original height, local and
rank conditions, now with \(p\) the only prime of odd
valuation exceeding \(Y^\alpha\). Given any \(\epsilon>0\),
\[
 \sum_{\substack{Y^\alpha<p\le Y,\ p\ {\rm split\ in}\ H\\
                  M_p<X^{2-\epsilon}/p}}\frac1p=o(1).
\]
In fact for every \(\eta>0\) there is \(c_\eta>0\) such that
the sum with \(M_p<c_\eta X^2/p\) is at most \(\eta\) for all
large \(Y\). Uniformly \(M_p\ll X^2/p\).
\abcproof{pairproof14}
\end{introtheorem}
The dependence on \(\eta\) permits fixed multipliers when applying
the linear-forms theorem of Lachand \cite{lach12}.
The lower bound concerns a single quadratic factor and any
positive even number of distinct rational linear factors.
Compare the general binary form estimates of Balog, Blomer,
Dartyge and Tenenbaum \cite{fri10}, and the earlier mixed
case with one linear factor discussed in \cite[Section 1]{lach12}.
We do not obtain a Dickman asymptotic for the mixed product.
Proposition~\ref{orbits15} includes two quadratic orbits with
marked prime divisors and a logarithmic loss at the linear
support threshold. Theorem 1 of \cite{fri10} gives positive
density of parameter pairs for support \(X^{1+\epsilon}\)
in this case. Our count at \(X\) concerns distinct square
classes. Arbitrarily small support exponents for two orbits
remain open here.

\begin{introcorollary}[Large jumps on a set of split primes]\label{jumps14}
For a finite list of such pairs \((C,A)\), any number field
\(K\), finite extension \(B/K\) and finite set of places of \(K\),
there is a single multiquadratic tower \((L_b/K)_{b\ge0}\) of degrees
\(2^b\), disjoint from \(B\), split at the specified places
and preserving torsion on all the \(A\). For every fixed \(D>0\),
\[
 \lim_{b\to\infty}\frac{\rk A(L_b)}{b^D}=+\infty.
\]
All sufficiently late steps are indexed by consecutive rational
primes \(p\). At the step \(b=b(p)\), simultaneously for the list,
\[
 \rk A(L_b)-\rk A(L_{b-1})>b^D
\]
for primes splitting in all the indicated quadratic fields,
apart from an exceptional set of reciprocal sum \(o(1)\)
in each window \(Y^\alpha<p\le Y\) with \(0<\alpha<1\) fixed.
\abcproof{pairproof14}
\end{introcorollary}
This includes elliptic curves over \(\Q\) with exactly one
nonidentity rational point of order two, after arbitrary fixed
base change. The assertion controls logarithmic windows and
leaves the every-step assertion open for these covers.

\subsection{Leading coefficients and a second explicit tower}
For an elliptic curve \(A/D\) with analytic rank equal to the
algebraic rank and finite \(\Sha\), write \(\mathcal B(A/D)\)
for its leading Taylor coefficient divided by the quantity
predicted by Birch--Swinnerton-Dyer, with the normalization
of Theorem~\ref{regular13}. Set
\[
 E_\diamond:\ y^2+y=x^3-1
 \quad\text{(Cremona \(243\mathrm a1\))}.
\]

\begin{introtheorem}[Simultaneous towers and exact factorization]\label{twin14}
The family and tower of Corollary~\ref{curve13} can instead be
constructed for \(E_\diamond\) with \(\delta=1/6\), or for the
two curves \(E_*,E_\diamond\) simultaneously with \(\delta=1/36\).
Use \(K=\Q\) and \(J=\Q\) or a field generated by a finite subset
of generators of the corresponding tower. In every finite
intermediate field \(D\), for each selected curve \(A\), both
ranks equal \([D:\Q]\), and all the conclusions of
Theorem~\ref{regular13} on points, Selmer modules and
Tate--Shafarevich groups hold. Moreover,
\[
 \mathcal B(A/D)=\prod_{d\in W_D}\mathcal B(A^{(d)}/\Q).
\]
The identity also holds for the original \(E_*\) family after
excluding three from the variable primes and requiring local
squareness there.
\abcproof{twinproof14}
\end{introtheorem}
The last identity is compatible with the classical invariance
under isogeny and Weil restriction. We compute all the factors
directly. For \(E_*\) the established 2-part remains as in
Theorem~\ref{regular13}. For \(E_\diamond\) one may further use
the recent rational CM theorem as indicated separately below.

\begin{introcorollary}[Transfer of the rational CM formula]\label{cm14}
Use the full leading coefficient formula for rational elliptic
curves with complex multiplication and analytic rank one, as
stated by Wan, Xiang and Xu \cite{wxx14}. With this input
\[
                    \mathcal B(E_\diamond/D)=1
\]
in every field of Theorem~\ref{twin14} in which this curve is
selected, including every finite intermediate field of its
infinite tower.
\abcproof{twinproof14}
\end{introcorollary}
The last input is a recent preprint. We keep the deduction
separate from the rank and lattice statements and make no
claim of an independent verification of its proof.

\subsection{Integral normal bases and simultaneous Selmer profiles}
A normal basis of a free Mordell--Weil lattice over a Galois
extension \(D/\Q\) means a \(\Z\)-basis consisting of the conjugates
of one class of points modulo torsion. Freeness at two in
Theorem~\ref{regular13} leaves an integral gluing problem.
For the general background on integral group rings see
Fr\"ohlich \cite{froh15}. We give a test using dyadic coordinates
of rational generators and then use the finite unions form
of Hindman's theorem \cite{hind15,baum15}.
For a statistical treatment of the module of points in quadratic
extensions see Bartel and Morgan \cite[Section 1.1]{bartelm15}.
Here the twist and the tower are chosen together, with trace
compatibility required across a bounded range of degrees.

\begin{introtheorem}[Simultaneous integral normal bases]\label{normal15}
Fix \(h\ge1\), a finite extension \(B/\Q\) and a finite set
\(S\) of places. There is an infinite totally real multiquadratic
extension \(D_\infty/\Q\), split at \(S\) and disjoint from \(B\),
and an infinite set \(\mathcal C\) of positive squarefree integers
greater than one. For every \(c\in\mathcal C\), both
\(A=E_*^{(c)}, E_\diamond^{(c)}\) have the following properties
simultaneously for every finite subfield \(D\) of \(D_\infty\).
\[
 \rk A(D)=\ord_{s=1}L(A/D,s)=[D:\Q],\qquad
 \#\Sha(A/D)<\infty,\qquad 2\nmid\#\Sha(A/D).
\]
The exact product of Proposition~\ref{prod14} holds for \(A/D\).
For \([D:\Q]\le 2^h\) one can choose \(Q_D\in A(D)_{\rm fr}\)
so that
\[
 A(D)_{\rm fr}=\Z[\Gal(D/\Q)]Q_D,\qquad
 \operatorname{Tr}_{D/F}Q_D=Q_F\quad(\Q\subseteq F\subseteq D).
\]
For each of the two original curves the resulting twists are
pairwise nonisogenous even over \(D_\infty\).
\abcproof{normalproof15}
\end{introtheorem}
The degree bound is fixed before the construction. Nothing here
ensures an integral normal basis in every degree for a single
twist in one infinite tower. The rank and finiteness assertions
have no degree bound. The proof uses the rational rank inputs
of Theorem~\ref{twin14} and no leading coefficient conjecture.

Corollary~\ref{arith16} gives two conclusions with no degree
cutoff. In the same construction the groups of points are
torsion-free and generated by two compatible orbits, whose
separate indices are powers of three and five. Over each
infinite intermediate field the points at every finite step
have compatible integral group-ring bases of countable rank.
The underlying restriction theorem (Theorem~\ref{restrict16})
also applies to nonabelian groups. For elementary abelian
two-groups Theorem~\ref{repair16} identifies exactly which
bounded collection of integral tests decides freeness after
inverting an odd prime. Proposition~\ref{limit16} shows why
a single integral orbit in all degrees cannot be deduced from
arbitrary dyadic unit data by an infinite selection argument.

For a different construction take \(w\ge1\) and put
\[
 k=2^{w-1},\qquad \nu=2^w-1,\qquad z=\nu/k,\qquad
 \beta_w=z(1+\log k)-1 .
\]
Throughout this discussion all parameters except \(Y\) are fixed.
The density of a set of positive integers is its ordinary natural
density. The next transfer uses only a density-zero exceptional set,
as in the application to Selmer coranks of Smith \cite{smith}.
Compare Diaconu \cite{diaconu15} on simultaneous nonvanishing for
a common twist and a fixed list. Here all the nontrivial characters
of a varying field enter the count.

\begin{introtheorem}[Avoidance by every nontrivial character]\label{transfer15}
Fix \(\theta\) with \(0<\theta<k/\nu\), a positive multiple \(M\)
of eight and a set \(\mathcal E\) of positive integers of density zero.
There are at least
\[
             Y(\log Y)^{\beta_w-o(1)}
\]
distinct totally real multiquadratic fields \(D/\Q\) of degree
\(2^w\), with \(Y/2<|\operatorname{disc}D|^{1/k}\le Y\),
such that every nonidentity class in \(W_D\), represented by
its positive squarefree integer \(d\), satisfies
\[
              d\equiv1\bmod M,\qquad d>Y^\theta,\qquad
              d\notin\mathcal E.
\]
The exponent \(\beta_w\) is best possible for a conclusion based
only on density zero. There is a single density-zero set giving
the upper bound \(Y(\log Y)^{\beta_w+o(1)}\) for every fixed \(w\)
in this assertion.
\abcproof{transferproof15}
\end{introtheorem}

Corollary~\ref{profile15} prescribes all new \(2^\infty\)-Selmer
coranks for any fixed finite list of rational elliptic curves,
even above a fixed multiquadratic starting field. The argument
also allows specified unit classes at finitely many places.
The next assertion separates the additional analytic input.
Write \textup{(LC)} for the statement in
\cite[Theorem 1.1]{low} restricted to \(q=2\). A rational
elliptic curve of full \(2^\infty\)-Selmer corank zero or one
has both ranks equal to that corank, its Tate--Shafarevich group is
finite and the full leading coefficient formula holds. We treat
this recent preprint as an explicit hypothesis.

\begin{introcorollary}[Leading coefficients at unbounded ranks]\label{lc15}
Assume \textup{(LC)}. In all fields of Theorems~\ref{twin14}
and~\ref{normal15} the indicated curves satisfy the full
Birch--Swinnerton-Dyer formula, including the odd part.
More generally, fix any finite list of elliptic curves \(A/\Q\)
with \(s_2(A/\Q)\le1\). With the count and support bound of
Theorem~\ref{transfer15} one can arrange the full formula for
each listed curve over every \(F\subseteq D\), with
\[
 \rk A(F)=\ord_{s=1}L(A/F,s)
              =[F:\Q]\,s_2(A/\Q).
\]
There is also one infinite multiquadratic tower with these
conclusions at every finite subfield for the list. In both cases
one can preserve torsion, split a fixed finite set of places
and avoid a fixed finite extension.
\abcproof{transferproof15}
\end{introcorollary}
The last transfer uses classical isogeny and Weil restriction
invariance. The simultaneous choice and count of fields are the
point of the construction. We supply no independent proof of
\textup{(LC)}. The optimality in Theorem~\ref{transfer15} is
for arbitrary exceptional sets. It gives no upper bound specific
to exceptional twists of any elliptic curve.

\subsection{Positive density with several marked factors}
Theorem~\ref{windows16} refines Proposition~\ref{orbits15} for largest orbit size \(g\in\{2,3,4\}\). With \(j\ge2\) largest orbits, every support exponent strictly above \(g-2/j\) gives order \(X^2\) distinct classes with the prescribed local data and rank gain. We can prescribe different prime windows on the factors. Outside an exceptional set of arbitrarily small reciprocal mass, the count for a given prime tuple has the natural lower order \(X^2\) divided by its product.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Prime windows on each orbit};
\node[block] (v) at (0,0) {Successive minima on average};
\node[main] (w) at (4.65,0) {Bounded class multiplicity};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,.8) {Lifting bases\\Lemma~\ref{lift16}};
\node[block] (b) at (0,.8) {Infinite index\\Theorem~\ref{restrict16}};
\node[block] (c) at (-4.65,-.8) {Character test\\Lemma~\ref{glue15}};
\node[block] (d) at (0,-.8) {Localization\\Theorem~\ref{repair16}};
\node[main] (e) at (4.65,0) {Points in towers\\Corollary~\ref{arith16}};
\node[block] (f) at (0,-2.4) {Twists and towers\\Theorem~\ref{normal15}};
\draw[arr] (a)--(b);
\draw[arr] (b)--(e);
\draw[arr] (c)--(d);
\draw[arr] (d)--(e);
\draw[arr] (c.south)|-(f.west);
\draw[arr] (f.east)-|(e.south);
\end{tikzpicture}
\end{center}
Theorem~\ref{normal15} uses Theorem~\ref{twin14}, the dyadic
calculation in Lemma~\ref{glue15} and the finite unions theorem.
Theorem~\ref{transfer15} is independent of the results on Selmer
groups. Its application in Corollary~\ref{profile15} uses Smith
and parity. Only Corollary~\ref{lc15} in this chain uses
\textup{(LC)}.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Ideal count\\Lemma~\ref{norm14}};
\node[ext] (b) at (-4.65,-1.45) {Linear forms\\Lachand \cite{lach12}};
\node[main] (c) at (0,-.72) {Mixed factors\\Theorem~\ref{pair14}};
\node[main] (d) at (4.65,-.72) {Rank jumps\\Corollary~\ref{jumps14}};
\draw[arr](a.east)--(c.west);
\draw[arr](b.east)--(c.west);
\draw[arr](c)--(d);
\end{tikzpicture}

\medskip
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Base descents\\Lemmas~\ref{base37}, \ref{base24314}};
\node[block] (b) at (0,0) {Exact product\\Prop.~\ref{prod14}};
\node[ext] (e) at (-4.65,-1.65) {Rank input\\Kriz and Li \cite{kl13}};
\node[main] (c) at (0,-1.65) {Common tower\\Theorem~\ref{twin14}};
\node[hyp] (f) at (4.65,0) {Rational CM input\\Wan et al.~\cite{wxx14}};
\node[main] (d) at (4.65,-1.65) {CM consequence\\Corollary~\ref{cm14}};
\draw[arr](a.south east)--(c.north west);
\draw[arr](b)--(c);
\draw[arr](e)--(c);
\draw[arr](c)--(d);
\draw[arr](f)--(d);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Base descent\\Lemma~\ref{base37}};
\node[block] (b) at (0,0) {Equality test\\Prop.~\ref{psel13}};
\node[main] (c) at (4.65,0) {Integral tower\\Theorem~\ref{regular13}};
\node[ext] (d) at (0,-1.6) {Rational twists\\Kriz and Li \cite{kl13}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\draw[arr](d)-|(c);
\end{tikzpicture}
\end{center}

The constructions of Theorems~\ref{fast13} and \ref{every13} are independent. One imposes a
specified high part of the support by partitioning a dense set
into residue classes. The other uses the twist input with
all nonzero functionals on a binary vector space.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Dense patterns\\\cite{fk13,lach12}};
\node[block] (b) at (0,0) {Local differences\\Lemma~\ref{difference13}};
\node[block] (c) at (4.65,0) {Dense elements\\Lemma~\ref{dense13}};
\node[main] (d) at (2.3,-1.7) {Every late step\\Theorem~\ref{fast13}};
\node[block] (e) at (-4.65,-1.7) {Specialization\\Lemma~\ref{gram8}};
\node[ext] (f) at (-4.65,-3.4) {Rank-one twists\\\cite{kl13}};
\node[main] (g) at (0,-3.4) {All characters\\Theorem~\ref{every13}};
\node[main] (h) at (4.65,-3.4) {Exact rank\\Cor.~\ref{curve13}};
\draw[arr] (a)--(b);\draw[arr] (b)--(d);\draw[arr] (c)--(d);
\draw[arr] (e)--(d);\draw[arr] (f)--(g);\draw[arr] (g)--(h);
\end{tikzpicture}
\end{center}

For the every-step theorem the ordering depends on the factorization of the cubic. The proof is independent of the cofactor sieve for Theorem~\ref{fresh11}. The varying complement result has two counting arguments.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Last prime\\Lemma~\ref{prime12}};
\node[main] (b) at (0,0) {Tower\\Theorem~\ref{steps12}};
\node[main] (c) at (4.6,0) {Total growth\\Corollary~\ref{rational12}};
\node[ext] (d) at (4.6,-1.8) {Smooth forms\\\cite{lach12}};
\node[block] (f) at (-4.6,-1.8) {Quartic count\\Theorem~\ref{relative7}};
\node[main] (g) at (0,-1.8) {Moving classes\\Theorem~\ref{escape12}};
\node[ext] (h) at (0,-3.6) {Twists over \(\Q\)\\\cite{pp12,pom12,gzk12}};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (d)--(c);
\draw[arr] (f)--(g);\draw[arr] (h)--(g);
\end{tikzpicture}
\end{center}

For Theorem~\ref{fresh11} the cofactor sieve supplies the estimate that keeps the shortest minimum at the natural scale. A flag in the resulting character space gives the separate tower assertion.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Root average\\Lemma~\ref{cofac11}};
\node[block] (b) at (0,0) {Short vectors\\Lemma~\ref{thin11}};
\node[main] (c) at (4.6,0) {Local and relative gains\\Theorem~\ref{fresh11}};
\node[block] (d) at (0,-1.9) {Prime triples\\Lemma~\ref{triple10}};
\node[ext] (e) at (4.6,-1.9) {Counts only\\\cite{types8,ixrank10}};
\draw[arr] (a)--(b);\draw[arr] (d)--(b);\draw[arr] (b)--(c);\draw[arr] (e)--(c);
\end{tikzpicture}
\end{center}

Theorem~\ref{allrank10} starts from Lemma~\ref{triple10} and a dimension estimate for square classes. Only its counting step uses the independent theorem on inertia lines in \cite{types8}. Corollary~\ref{rankfix10} uses the prime-product count of \cite{ixrank10} in its place. Neither count uses the quartic sieve of this paper.

Theorem~\ref{grid10} uses Lemma~\ref{spec10} for a fixed field
and Theorem~\ref{relative7} for the varying factors.

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Local sieve\\Lemma~\ref{sieve}};
\node[block] (b) at (0,0) {Isogeny descent\\Lemma~\ref{small}};
\node[ext] (c) at (4.6,0) {Selmer distribution\\\cite[Thm.~1.1]{smith}};
\node[main] (d) at (-4.6,-1.85) {Field count\\Theorem~\ref{fields}};
\node[block] (e) at (0,-1.85) {Point and signs\\Lemma~\ref{signs}};
\node[main] (f) at (4.6,-1.85) {Stable tower\\Theorem~\ref{zero}};
\node[main] (g) at (-2.3,-3.75) {Growth\\Theorem~\ref{growth}};
\node[hyp] (h) at (2.7,-3.75) {\eqref{sf} and (R)\\C and B respectively};
\draw[arr](a)--(d);\draw[arr](b)--(e);\draw[arr](b)--(f);\draw[arr](c)--(f);
\draw[arr](d)--(g);\draw[arr](e)--(g);\draw[arr](h)--(g);\draw[arr](h)--(f);
\end{tikzpicture}
\legendtext
\end{center}
The sign calculation uses the classical twist formula. The analytic lower bound uses analytic rank zero implying algebraic rank zero. Only \eqref{sf} enters the last conclusion of Theorem~\ref{zero}.

\newpage
\subsection{Rank two and counting}
\begin{center}
\begin{tikzpicture}
\node[ext] (rs) at (-4.7,0) {Two sections\\\cite{rs}};
\node[ext] (sx) at (0,0) {Value collisions\\and sieve \cite{sx,sxk}};
\node[block] (pts) at (-4.7,-1.8) {Descent\\Section~\ref{sxpoints}};
\node[block] (count) at (0,-1.8) {Product count\\Section~\ref{sxcount}};
\node[main] (rank) at (-2.35,-3.6) {Families\\Theorems~\ref{sextic}, \ref{sxall}};
\node[block] (extra) at (4.7,0) {Signs\\Lemma~\ref{signs}};
\node[block] (loc) at (4.7,-1.8) {Local profiles\\Prop.~\ref{sxprescribe}};
\foreach \s/\t in {rs/pts,sx/count,pts/rank,count/rank,extra/loc}
\draw[arr](\s)--(\t);
\end{tikzpicture}
\legendtext
\end{center}

The descent uses the two factors of the defining sextic to distinguish the sections in the presence of torsion. The positive implication in \eqref{sf} uses only the elementary parametrization and valuation computation of \cite[Section 3]{iib}.

\subsection{Bounds without a two-torsion assumption}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.7,0) {Parity and signs\\\cite{dd,rad}};
\node[ext] (b) at (0,0) {Sieve and collisions\\\cite{sxk,sx}};
\node[ext] (c) at (4.7,0) {Specialization\\\cite{sttw}};
\node[block] (d) at (-4.7,-1.8) {Local profiles\\Section~\ref{quarticsigns}};
\node[block] (e) at (0,-1.8) {Product count\\Section~\ref{sxcount}};
\node[ext] (f) at (4.7,-1.8) {Two maps\\\cite{xarles}};
\node[main] (g) at (-4.7,-3.6) {Quartic family\\Theorem~\ref{quarticfamily}};
\node[main] (h) at (0,-3.6) {Three-isogeny\\Corollary~\ref{threeisog}};
\node[main] (i) at (4.7,-3.6) {Two points\\Proposition~\ref{torsionfree}};
\foreach \s/\t in {a/d,b/e,d/g,e/g,e/h,f/i}
\draw[arr](\s)--(\t);
\draw[arr](c.east)--++(.35,0)|-(i.east);
\draw[arr](c.south west)--(h.north east);
\end{tikzpicture}
\legendtext
\end{center}
Corollary~\ref{threeisog} uses the sections of \cite[Corollary 3.5]{rs}. The mixed rank bound in Proposition~\ref{torsionfree} uses Theorem~\ref{quarticfamily} for the last generator.

\newpage
\section{Squarefree values and discriminants}\label{count}
The progression gives \(A(n)\equiv1\bmod8\) and \(A(n)\equiv6\bmod7\). For every odd \(p\ne7\), the substitution \(112n+16\) is invertible modulo \(p\). The two factors are coprime at odd primes because \(t^2-t+2\) takes value 4 at \(-1\). The quadratic discriminant is \(-7\). Thus there are at most three roots modulo \(p\), all simple, and at most three roots modulo \(p^2\). If \(r_p\) denotes the root count modulo \(p\), the local factor for these primes is
\[
 (1-r_p/p)^m+m(r_p/p-r_p/p^2)(1-r_p/p)^{m-1}.
\]
Indeed either all valuations vanish or exactly one equals one and the rest vanish. Taking \(t\equiv0\bmod p\) avoids the roots. The loss is at most \((3m+9\binom m2)/p^2\) by a union bound. The factors at 2 and 7 equal one. This proves positivity of the product.

\begin{lemma}[Uniform rectangular sieve]\label{sieve}
On integer boxes \(\prod_i [T_i,2T_i)\), \(T_i\ge1\), the fraction with squarefree product tends to \(\Delta_m\) as \(\min T_i\to\infty\), with no bound on side ratios.
\end{lemma}
\begin{proof}
For a fixed cutoff \(P\ge7\), the Chinese remainder theorem and counting residues in an interval give the truncated product plus \(o(1)\), uniformly as the shortest side tends to infinity. For one side of size \(T\), a square prime divisor \(p^2\) of \(A(n)\) must divide a single factor. Both factors are \(O(T^2)\), so \(p\le CT\) with an absolute \(C\). The proportion lost at primes above \(P\) is at most
\[
 O\left(\sum_{p>P}p^{-2}+\pi(CT)/T\right)=O(1/P)+o(1).
\]
Here the elementary Chebyshev estimate suffices. For two sides of sizes \(T\le U\), the loss from common primes \(P<p\le T\) is \(O(\sum_{p>P}p^{-2})\), since the number of choices on either side is bounded by three times its length divided by \(p\), plus three. For \(p>T\), fix the smaller coordinate. Its value is \(O(T^3)\), hence has a bounded number of such prime factors for large \(T\). For each one the fraction on the larger side is \(O(1/p+1/U)=O(1/T)\). Summing over the fixed number of indices and pairs, then letting \(P\) grow, proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fields}]
Each odd \(a_i>1\) has a prime divisor absent from every other \(a_j\). This proves independence of the \(2a_i\) in the square-class group and the degree assertion. A nonempty subset \(J\) gives squarefree representative \(2^{|J|\bmod2}\prod_{i\in J}a_i\). Its quadratic discriminant is \(\prod_{i\in J}a_i\) for even cardinality and eight times this product for odd cardinality. The conductor--discriminant formula for abelian extensions \cite[Ch.~3]{wash} now gives the asserted discriminant, since half the subsets are odd and half contain each given index. Among the odd parts of nontrivial quadratic discriminants the minimal elements for divisibility are exactly the \(a_i\). The polynomial \(A\) is strictly increasing on positive integers. Thus the field recovers the unordered parameters and every field occurs \(m!\) times. All fields are Galois over \(\Q\), so isomorphic fields in a fixed closure coincide.

We give the details of passage from boxes to a product constraint. For fixed congruences on the coordinates modulo \(M\) and \(m\ge2\), the number with \(\prod n_i\le Z\) is
\[
 \frac{Z(\log Z)^{m-1}}{M^m(m-1)!}
 +O_{m,M}\bigl(Z(1+\log Z)^{m-2}\bigr).
\]
For one coordinate the count is \(Z/M+O(1)\). In the induction sum over the last coordinate \(n\le Z\). The decreasing function \(x^{-1}(\log(Z/x))^j\) has integral \((\log Z)^{j+1}/(j+1)\) on \([1,Z]\). The sum in one residue class differs from \(1/M\) times this integral by \(O_M((1+\log Z)^j)\), by partial summation of the bounded discrepancy. Summing the preceding error with \(Z/n\) in place of \(Z\) gives the stated error, including \(O(Z)\) for \(m=2\).

For a fixed prime cutoff this evaluates the count by summing over good residue tuples. To remove the cutoff, cover the region by dyadic boxes with lower endpoints \(2^{k_i}\), \(\sum k_i\le\log_2 Z\). Their total volume is
\[
 \sum_{j\le\log_2 Z}2^j\binom{j+m-1}{m-1}
 =O_m(Z(1+\log Z)^{m-1}).
\]
For fixed \(T_0\), boxes with any lower endpoint below \(T_0\) contribute \(O_{T_0,m}(Z(1+\log Z)^{m-2})\) for \(m\ge2\), by fixing that coordinate, and \(O(T_0)\) for \(m=1\). On all other boxes the tail estimate in Lemma~\ref{sieve} costs a fraction \(O_m(1/P)+o_{T_0\to\infty}(1)\), even if a box meets the boundary, since an upper bound suffices. First send \(Z\) to infinity, then \(T_0\), then \(P\). The resulting density is \(\Delta_m\).

Finally \(A(n)\ge c_0 n^3\) and \(A(n)/(c_0 n^3)\to1\). For \(n_i\ge T_0\) each ratio is at most \(1+\eta(T_0)\), where \(\eta(T_0)\to0\). The field constraint is squeezed between product bounds \(Z(1+\eta(T_0))^{-m/3}\) and \(Z\). The omitted small coordinates are negligible as above. Dividing by \(m!\) proves Theorem~\ref{fields}.
\end{proof}

\section{Signs and explicit points}\label{growthproof}
Write \(s_2\) for the \(\Z_2\)-corank of the full \(2^\infty\)-Selmer group. We use Monsky's parity theorem \cite{monsky}, in the form \(w(B)=(-1)^{s_2(B)}\) for \(B/\Q\) as recorded in \cite[(1.2)]{smith}.
\begin{lemma}[The two initial twists]\label{small}
For the two initial curves,
\[
 (\rk E(\Q),s_2(E),w(E))=(0,0,+1),\qquad
 (\rk E^2(\Q),s_2(E^2),w(E^2))=(1,1,-1).
\]
\end{lemma}
\begin{proof}
After translating the root to zero the two equations have the form \(y^2=x^3+ax^2+bx\), with \((a,b)=(-3,4),(-6,16)\). Their 2-isogenous curves have coefficients \((-2a,a^2-4b)\), respectively \((6,-7),(12,-28)\). We recall the 2-isogeny descent \cite[Ch.~X, Section 4]{silver}. On either member the quotient map to square classes sends the origin to 1, \((0,0)\) to \(b\), and other points to \(x\), using that member's coefficients. Its locally soluble classes have squarefree representatives \(d\mid b\) with either sign and obey
\[
 W^2=dU^4+aU^2V^2+(b/d)V^4 .
\]
Indeed negative valuations of \(x\) are even by the equation and positive ones away from \(b\) are even. Substitution \(x=dU^2/V^2\) gives the displayed condition. At 2 scale \(U,V\) to integral elements with at least one unit.

On the original members the quadratic factors are positive everywhere, so the possibilities are \(1,2\), both attained using \((2,2)\) and \((2,4)\) on the respective translated models. On the first partner the classes contain \(1,-7\). The class \(-1\) requires
\[
 W^2=-U^4+6U^2V^2+7V^4.
\]
Opposite parities give 7 modulo 8 and two units give 12 modulo 16. Thus precisely \(1,-7\) survive. On the second partner the points with abscissae \(2,-14\) give a subgroup of order four in \(\langle-1,2,7\rangle\). The other coset contains \(-1\), which would require \(W^2=-U^4+12U^2V^2+28V^4\). For odd \(U\) this is 7 modulo 8, and for even \(U\) and odd \(V\) it is 12 modulo 16.

Both isogeny Selmer groups in each pair are therefore exhausted by points. By the isogeny Kummer sequence both corresponding isogeny kernels on the Tate--Shafarevich groups vanish. Their composition is multiplication by two, so \(\Sha[2]=0\) on the original member, hence its full 2-primary part vanishes. For clarity, the product of the two point-quotient orders equals \(4\cdot2^r\). Indeed the original member has exactly two rational 2-torsion points including the origin. Mapping the partner quotient by the dual isogeny to the original group modulo doubles gives kernel of order two, and the remaining quotient is the original isogeny quotient. Thus \(2^{r+1}\) equals half the product. The products \(4,8\) give the ranks and the claimed signs follow by parity.
\end{proof}

\begin{lemma}[Root numbers and generating points]\label{signs}
All twists indexed by \(D_K\) have sign \(+1\). Each generating twist has a rational point of infinite order.
\end{lemma}
\begin{proof}
The discriminant of \(E\) is \(-2^8\cdot7\) and that of its displayed twist by 2 is multiplied by \(2^6\). Both have multiplicative reduction at 7 since the discriminant has valuation one and \(c_4\) is a unit there. Thus both conductors have support in \(\{2,7\}\) with exponent one at 7. For a subset \(J\) put \(a=\prod_{i\in J} a_i\). It is a positive fundamental discriminant if \(J\ne\varnothing\), equal to 1 modulo 8 and prime to 7. Twisting \(B=E\) for even \(|J|\), or \(B=E^2\) for odd \(|J|\), gives by \cite[p.~2]{rad}
\[
 w(B^a)=w(B)\chi_a(-N_B)=w(B)(a/7)=w(B)(-1)^{|J|}=1 ,
\]
using \((6/7)=-1\) and Lemma~\ref{small}. The empty subset is covered directly by that lemma.

For \(t=t_{n_i}\) and \(d=f(t)=2a_i\), \(P=(dt,d^2)\) lies on \(E^d\). The tangent slope is \((3t^2+1)/2\), so \(X(2P)=(3t^2+1)^2/4-2dt\) is nonintegral. By the Nagell--Lutz theorem on the integral short equation, \(2P\), and hence \(P\), has infinite order.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{growth}]
Over \(K\) the images of the \(m\) points belong to distinct sign eigenspaces. The projectors \(2^{-m}\sum_{\sigma\in\Gal(K/\Q)}\chi(\sigma)\sigma\) on \(E(K)\otimes\Q\) isolate them, proving independence. More generally the image of each projector is the rational point space of the corresponding twist after tensoring with \(\Q\). This follows by clearing denominators and killing torsion discrepancies before descending via the twist isomorphism. Artin formalism gives \(L(E/K,s)=\prod_{d\in D_K} L(E^d,s)\), with all factors entire by modularity. For each generator the analytic rank cannot vanish by the rank-zero implication of Gross--Zagier and Kolyvagin \cite[pp.~193--195]{zhang}, since a nontorsion point exists. Even sign forces order at least two. Sum these orders. Under (R) the same lower bounds hold algebraically. There is a second route. The rational generating twists have \(s_p\ge1\) by Kummer and even \(s_p\) by the \(p\)-parity theorem of T. and V. Dokchitser \cite[Theorem 1.4]{dd}. Hence each contributes at least two. Take the Pontryagin dual of the full Selmer group and tensor over \(\Z_p\) with \(\Q_p\). Restriction and corestriction preserve the Kummer conditions by inclusion and norm on points. Their composites are multiplication by the degree and the Galois sum, still after dualization. Thus the rational Selmer space over the base identifies with the invariant summand, even at \(p=2\). Twisting changes the action by its character, a sign also on the dual, so
\[
 s_p(E/K)=\sum_{d\in D_K}s_p(E^d/\Q)\ge2m.
\]
The full Kummer sequence gives the equality with rank plus the corank of the Tate--Shafarevich group. Finiteness of any single primary part already suffices. For sums, use on affine points the projective quadruple
\[
 [(x^2+3-2y)^2:(x^2+3+2y)^2:-2(x+1)^4:-32].
\]
The sum vanishes by expansion. Zeros of entries and pair sums
exclude only finitely many points, as seen by testing
\((0,\sqrt2)\) for nonidentity. Fibers are finite by the last two
entries. At an odd place with \(v(x)<0\), one has
\(2v(y)=3v(x)\) and the first three valuations all equal
\(4v(x)\le-8\). Otherwise the last entry is a unit.
The product of the two unsquared factors is \((x-1)^4\).
If either vanishes modulo the place then \(x\equiv1\), so
their sum is a unit and its partner is a unit. Thus the
corresponding square has valuation \(8v(x-1)\). If
\(v(x+1)>0\), the other factor \(x^2-x+2\) of \(y^2\)
is a unit, giving \(v(x+1)=2v(y)\). Hence division by the
first entry gives infinitely many elements of \(\mathcal U(K,S)\)
from multiples of a point of infinite order. This proves Theorem~\ref{growth}.
\end{proof}

\section{A tower of rank zero}\label{tower}
\begin{proof}[Proof of Theorem~\ref{zero}]
First the torsion of \(E\) over the compositum of all quadratic fields is finite. At any fixed odd good prime the residue degree in a finite multiquadratic field is at most two. Reduction injects the prime-to-residue-characteristic torsion into the group over the quadratic residue extension. Using two different good primes bounds the order of every finite torsion subgroup uniformly. Any finite set of torsion points lies in one such field, proving the claim. Let \(L\) be the finite Galois field generated by these torsion points.

Build independent, pairwise coprime, positive squarefree integers \(d_j>1\) inductively. At a step let \(b\) run over all products of earlier generators, including 1. Require \(d_j\equiv1\) modulo a fixed multiple of 8, all earlier generators, the primes ramified in \(L\), and all \(4N_{E^b}^2\). By periodicity \cite[Theorem 2.13(i)]{ck}, each new twist \(E^{bd_j}\) has the sign of \(E^b\), inductively positive. By \cite[Theorem 1.1]{smith}, for each of the finitely many \(E^b\), outside \(o(X)\) integers \(d\) with \(1\le d\le X\), the corank \(s_2((E^b)^d)\) is zero or one. This follows by adding the two half-density limits over signed integers. The required squarefree progression has positive density by the one-variable squarefree sieve. Indeed truncating at \(p\le P\) gives positive local product and the larger squares cost \(O(X/P+\sqrt X)\). A finite union of exceptional sets cannot exhaust it. Parity gives corank zero, hence rank zero, for every new component.

The union of the resulting fields has rank zero by the same projectors as above. Every nontrivial quadratic subfield ramifies at an odd prime outside the ramification of \(L\), by coprimality and \(d_j\equiv1\bmod8\). A nontrivial intersection with \(L\) would contain a quadratic subfield, so the intersection is trivial over \(\Q\). Thus torsion is unchanged. Apply \eqref{sf} to each finite subfield. This proves Theorem~\ref{zero}.
\end{proof}

\section{Two independent points per generating character}\label{sec:sextic}
The preceding cubic progression gives one visible point. We now change the family and retain the same order of growth in the discriminant. We use the sextic of Rubin and Silverberg \cite[Corollary 3.3]{rs}, which has generic rank two. We verify independence for every member we count by an explicit descent. We also control repeated values and common prime divisors across the different generators.

\subsection{Specialization without an exceptional set}\label{sxpoints}
Here \(B\) is odd, \(v_2(C_+)=1\) and \(v_2(C_-)=3\), by reduction at \((15,1)\). At the seed \(B=229,\ C_+=274,\ C_-=184\). The modulus gives \(3G/16\equiv1\bmod8\) and \(3G/16\equiv1\bmod7\). At 3 all three factors are units. Consequently \(A_*\) is prime to \(42\), and \(B,C/16\) are coprime squarefree integers greater than one. The last size assertion follows from \(u>4v>0\). For example \((15,1)\) gives \(d=3\cdot229\cdot137\cdot23\).

Translate \(E^d\) by putting \(x=X+d\), \(y=Y\). The equation is \(y^2=x(x^2-3dx+4d^2)\). More generally let \(d=3G/L^2\) with \(L\) a positive integer. Direct substitution gives the points
\[
 P=\left(\frac{dB}{3v^2},\frac{Ld^2}{9v^3}\right),\qquad
 Q=\left(\frac{4dB}{3u^2},\frac{8Ld^2}{9u^3}\right).
\]
We use \(L=4\) here. For any such \(L\) the following test suffices. One prime outside \(42L\) divides \(B\) exactly once and misses \(C\), and another divides \(C\) exactly once and misses \(B\). These conditions hold in our family.

Write \(\alpha,\beta=(3\pm\sqrt{-7})/2\), so \(\alpha\beta=4\), and set \(T=(0,0)\). Over \(J=\Q(\sqrt{-7})\), the Kummer maps \(\delta_r\) for roots \(r=0,\alpha d,\beta d\) send a point to the square class of \(x-r\), with value 1 at the origin and \(\prod_{r'\ne r}(r-r')\) at \((r,0)\). They are homomorphisms killing doubles by the standard full two-descent \cite[Ch.~X]{silver}. In \(J^\times/J^{\times2}\) one has
\[
 \delta_0(P)=\delta_0(Q)=C,\quad \delta_0(T)=1,\qquad
 \delta_{\alpha d}(P+Q)=-C,\quad \delta_{\alpha d}(T)=-\alpha d .
\]
Indeed \(4-3\alpha=-\alpha^2\) and
\((u^2-\alpha^2v^2)(u^2-\beta^2v^2)=C\). The selected primes are unramified in \(J\), and \(\alpha\) is a unit there. At the prime of \(C\) the first character excludes a relation modulo doubles using exactly one of \(P,Q\). At the prime of \(B\) the second excludes both \(T\) and \(P+Q+T\) as doubles. The prime of \(C\) also excludes \(P+Q\) as a double. Thus \(P,Q,T\) are independent modulo doubles over \(\Q\). The rational two-torsion has order two, so the finite torsion contributes exactly one dimension modulo doubles, already accounted for by \(T\). Hence \(P,Q\) are independent modulo torsion.

Each generator has a private prime and is \(1\bmod 8\) and \(1\bmod 7\). The squarefree part of every product still has positive sign at infinity and is a square at 2 and 7. The root number formula used in Lemma~\ref{signs} therefore gives sign \(+1\) on the entire character group. In a product indexed by a subset \(I\), the quadratic discriminant is exactly \(3^{|I|\bmod2}\prod_{i\in I} A_{*,i}\). The conductor--discriminant formula gives the stated field discriminant. The global projectors and analytic rank-zero implication used in Theorem~\ref{growth} give the two rank bounds. Kummer gives the full Selmer bound at every prime.

For the last corank assertion take the \(2m\) independent points in the \(m\) generating character spaces. For any \(p\), the product of local point groups above \(p\), after completion and tensoring with \(\Q_p\), identifies by the formal logarithm with \(F\otimes\Q_p\) as a Galois module. Each sign character occurs once, by the normal basis theorem. Localization on the indicated point space thus has rank at most \(m\). Passing to point groups tensored with \(\Q_p/\Z_p\) gives a kernel of corank at least \(m\) by Smith normal form. All other local point groups tensored with \(\Q_p/\Z_p\) vanish, by the open pro-residue-characteristic subgroup at finite places and divisibility of the identity component at infinity. The global Kummer injection identifies this kernel with a subgroup of the everywhere locally trivial classes. This argument inverts \(p\) only to compute ranks and includes \(p=2\). Finally apply the geometric and local lemmas used in the proof of Theorem~\ref{growth} to a point of infinite order.

\subsection{Counting the distinct fields}\label{sxcount}
In the cone the number of admissible pairs before squarefreeness with \(A_*\le T\) is \(\Lambda T^{1/3}+O(T^{1/6}+1)\). Indeed the region is a dilation by \(T^{1/6}\) of a bounded region with piecewise smooth boundary, and the squares of a fundamental grid that intersect the boundary contribute the error. The same estimate holds with the area divided by the index for each further fixed compatible congruence.

We give the product count explicitly. If \(m\) lists of positive integer weights have one-variable counts \(\lambda_i T^\gamma+O(T^{\gamma/2}+1)\), \(\gamma=1/3\), then the number with product at most \(Z\), for \(m\ge2\), equals
\[
 \frac{\gamma^{m-1}\prod_i\lambda_i}{(m-1)!}
 Z^\gamma(\log Z)^{m-1}
 +O\bigl(Z^\gamma(1+\log Z)^{m-2}\bigr).
\]
Indeed partial summation of the count on list \(i\) gives
\[
 \sum_{a\le Z}a^{-\gamma}(\log(Z/a))^j
 =\frac{\gamma\lambda_i}{j+1}(\log Z)^{j+1}
  +O((1+\log Z)^j)
\]
with each weight taken with multiplicity. Sum over the last coordinate and induct. At \(m=2\) the error from the first list is bounded by \(\sum_{a\le Z}O((Z/a)^{\gamma/2}+1)=O(Z^\gamma)\), again by partial summation. This proves the displayed count. Imposing prime-square exclusions through any fixed cutoff multiplies the main term by the corresponding product of local densities, by summing over the allowed tuples of residue classes.

For \(p\nmid M\) the three quadratics have distinct simple projective roots over an algebraic closure modulo \(p\). Indeed their discriminants are \(-16,-7,-7\), their differences are multiples of \(3uv\) or \(6uv\), and neither coordinate axis is a root. There are at most six roots, all in the chart \(v\ne0\). The proportion with \(p\mid G\) is \(O(1/p)\), and with \(p^2\mid G\) is \(O(1/p^2)\), allowing also for \(p\mid u,v\). Thus each local loss is \(O_m(p^{-2})\), and taking \((u,v)=(1,0)\) shows that no local factor is zero.

To control the tails use dyadic shells \(W\le A_*<2W\), \(H=W^{1/6}\), with \(|u|,|v|\ll H\). Count errors relative to \(H^2\). Nonprimitive pairs with \(p\mid u,v\) cost \(O(p^{-2})\) since both coordinates are positive. For the remaining pairs a square factor at \(p\nmid M\) must divide a single quadratic, so \(p\ll H\). For each unit \(v\bmod p\) the at most six roots modulo \(p^2\) give a bound \(O(H^2/p^2+H)\) on the total number of pairs. Summing for \(p>P\) costs \(O(1/P)+o_{H\to\infty}(1)\) by the prime counting upper bound. For shared primes in two shells of scales \(H\le H'\), a single divisibility test costs \(O(1/p+1/H)\) on the first shell, with the analogous bound on the second. For \(P<p\le H\) multiply these bounds and sum. Above \(H\) fix the first pair. Its value is \(O(H^6)\), so only a bounded number of primes above \(H\) can divide it, and for each the second shell loses \(O(1/H)\).

The product of the shell volumes summed over \(\prod W_i\le Z\) is \(O_m(Z^\gamma(1+\log Z)^{m-1})\), by grouping powers of two with fixed sum of exponents. Shells where any \(W_i\) stays bounded lose a logarithm for \(m\ge2\) and contribute a bounded count for \(m=1\). We may therefore let \(Z\), the minimum retained shell scale and then \(P\) tend to infinity, just as in the proof of Theorem~\ref{fields}. This gives the asserted density for parameter tuples.

It remains to pass from representations to fields. By Stewart and Xiao \cite[Lemma 2.4]{sx}, for an integral binary form of degree six and nonzero discriminant, the number of representing pairs of absolute value of the form at most \(T\) and nonzero whose value admits more than one orbit under the rational automorphism group is \(O(T^{1/3-\eta})\) for some \(\eta>0\). Our form has distinct roots. The factor \(B\) is distinguished by its splitting field \(\Q(i)\), whereas \(C_\pm\) split over \(\Q(\sqrt{-7})\). A rational automorphism therefore sends \(B\) to a positive scalar multiple of itself. The group is finite, since the projective group acts faithfully on six roots and scalar automorphisms satisfy \(z^6=1\). Thus the scalar is one. Since \(C=B^2-9u^2v^2\), the automorphism also preserves \((uv)^2\). The only possibilities are independent sign changes and their composites with \((u,v)\mapsto(2v,u/2)\). Each orbit contains at most one pair in \(u>4v>0\). The exceptional representations contribute \(o(Z^\gamma(\log Z)^{m-1})\) to the tuple count, by the same shell argument with a saving \(W_i^{-\eta}\) in the exceptional coordinate.

After removing the factor 3 from the quadratic discriminants, the minimal nontrivial elements for divisibility are exactly the \(A_{*,i}\). Thus the field determines the unordered values. Every nonexceptional tuple has exactly \(m!\) ordered representatives, and the total contribution involving any exceptional value is negligible. This proves Theorem~\ref{sextic}.

\subsection{Prescribed Frobenius signs and an infinite growing tower}\label{sxlocal}
\begin{proposition}[Prescribed local signs]\label{sxprescribe}
For each generator one can independently prescribe the Legendre symbols \((d_i/q)=\pm1\) at any fixed finite set of primes \(q\notin\{2,3,7\}\), with these primes unramified. One can simultaneously require disjointness from a fixed finite extension of \(\Q\). A subfamily of distinct fields satisfying all the conclusions on signs, ranks and local kernels in Theorem~\ref{sextic} then has the same order of growth in \(X\), with a positive leading constant. There is also an infinite totally real multiquadratic tower with an infinite sequence of generators such that the field of any \(m\) of them satisfies those conclusions.
\end{proposition}
\begin{proof}
For \(q\ge29\), the two quadratic twists of the smooth double cover \(y^2=3G(u,1)\) of the projective line over \(\F_q\) each have at least \(q+1-4\sqrt q>6\) points by the genus-two Weil bound. There are at most six branch points. Nonbranch points on the two twists furnish both symbols, using the homogeneous value at infinity if needed. For \(q=13,17,19,23\), respectively, the pairs of affine arguments giving \(+1,-1\) are \((0,1),(1,0),(2,0),(0,2)\). At \(5,11\), respectively, the arguments \(1,3\) are simple roots modulo \(q\). Choose a lift modulo \(q^3\) for which \(3G(u,1)\equiv q^2s\bmod q^3\), with \(s\) a unit of the desired symbol. Such lifts exist by Hensel's lemma. Here and below the symbol is taken after removing the forced square factor.

Let \(R\) be the product of the prescribed primes among \(5,11\), and use \(A_*=G/(16R^2)\), \(L=4R\). Enlarge the modulus by the primes in the prescription, to the third power at \(5,11\), keeping the original conditions at \(2,3,7\). At each additional prime outside \(42\) ramifying in the fixed extension, impose a unit value by taking \((u,v)\equiv(1,0)\) if it is not already prescribed. The normalized values are units at the new primes. The local tests at \(2,7\) are unchanged as square-class tests. For sufficiently large parameters each of \(B,C\) retains a prime outside the modulus under the squarefree condition, since their valuations inside the modulus are fixed or bounded and both factors grow. This gives the same proof of independence. Each nontrivial product ramifies at a private prime outside the fixed ramification set, proving disjointness.

For each distinct vector of prescribed signs fix one compatible pair of residues and use the same pair for every copy of that vector. In the count replace \(\Lambda\) by the area for \(G\le16R^2\) in the cone divided by the square of the enlarged modulus. Omit the primes of this modulus from \(\Delta_m^*\). Replace \(m!\) by the product of the factorials of the multiplicities of the vectors, since the recovered generator discriminants determine these vectors. Removing the finitely many small pairs has lower order. This proves the count. For the infinite tower apply the one-pair construction repeatedly, avoiding all primes of the previous \(A_{*,i}\) by the same unit conditions. Every finite selection of generators then satisfies the point and sign arguments above.
\end{proof}

\section{Extension to elliptic curves with a rational point of order two}\label{sxgeneral}
We retain the notation of Theorem~\ref{sxall}.
\begin{proof}
First we verify the two-section argument over a general specialization. Write the twist in the model \(y^2=x(x^2+ad x+bd^2)\) with \(d=g(u,v)/l^2\) and \(uv\ne0\). Substitution gives the two points of \cite[Corollary 3.3]{rs}, in these coordinates,
\[
 \left(-\frac{dB_0}{abv^2},\frac{ld^2}{a^2b^2v^3}\right),\qquad
 \left(-\frac{bdB_0}{au^2},\frac{bld^2}{a^2u^3}\right).
\]
Call them \(P,Q\). Let \(\alpha,\beta\) be the roots of \(z^2+az+b\). Assume that there are primes of valuation one in \(B_0,C_0\), respectively, outside the primes of \(2ab(a^2-4b)l\), each missing the other factor. The Kummer computation over \(\Q(\alpha)\) now gives
\[
 \delta_0(P)=\delta_0(Q)=C_0,\quad
 \delta_{\alpha d}(P+Q)=-bC_0,\quad
 \delta_0(T)=b,\quad\delta_{\alpha d}(T)=-\alpha d.
\]
Here \(T=(0,0)\), and the product identity is
\((u^2-b\alpha^2v^2)(u^2-b\beta^2v^2)=C_0\).
At the prime of \(C_0\) the first component forces equal coefficients for \(P,Q\). At the prime of \(B_0\) the second component forces the coefficient of \(T\) to vanish. At the prime of \(C_0\) that same component then excludes \(P+Q\). This gives independence modulo doubles of \(P,Q,T\). In the split case also include \(T'=(\alpha d,0)\). The value \(\delta_0(T')=\alpha d\) has odd valuation at the selected prime of \(B_0\), while the other three values there have even valuation. Thus the independent torsion images account for the entire rational torsion modulo doubles in both cases. Independence modulo torsion follows.

We specify a lattice and a real region on which to count. Let \(\Sigma\) include the given finite primes, the primes of \(2ab(a^2-4b)g(P_0)\), those dividing the discriminant of \(G_0\), and those ramified in the fixed extension. The form \(G_0\) is separable, since \(B_0\) and \(C_0\) have no common root and the quadratic in \(u^2/v^2\) giving \(C_0\) has discriminant \(a^2b^2(a^2-4b)\) and nonzero constant. Choose a vector \(Q_0\) completing \(P_0\) to a unimodular basis. Take \(M_0\) supported on \(\Sigma\), divisible by \(8\) and by \(|G_0(P_0)|\prod_{p\in\Sigma}p\). The binary form
\[
   J(w,z)=G_0(wP_0+M_0 z Q_0)/G_0(P_0)
\]
is integral, has \(J(1,0)=1\), is separable and has irreducible factors of degree at most four. Require \((w,z)\equiv(1,0)\bmod M_0\). Put \((u,v)=wP_0+M_0zQ_0\), \(A=J(w,z)\), and \(l^2=g(P_0)/d_0\). Then \(g(u,v)=l^2 d_0 A\), and \(A\) is a unit and local square throughout \(\Sigma\).

Choose a small open cone \(\mathcal C\) on which \(J>0\), with its closed angular interval avoiding the zeros of \(J,uv\), and disjoint from its images under all nonidentity rational automorphisms of \(J\). To do this choose a direction sufficiently near \((1,0)\) avoiding the finitely many fixed projective directions of nonscalar automorphisms, then shrink the cone and exclude its negative. The only nonidentity scalar is \(-I\). On this cone \(J\) is comparable to the sixth power of the norm. Both \(|B_0|\) and \(|C_0|\) grow uniformly with the norm. Their valuations at primes in \(\Sigma\) are bounded since \(G_0=G_0(P_0)A\). Therefore once \(\prod A_i\) is squarefree and all pairs are large enough, the two required primes exist, and no prime used by one pair occurs in another outside \(\Sigma\).

The discriminant and root number formulas follow as in Theorem~\ref{sextic}. More explicitly the discriminant for a subset \(I\) is \(D_0^{|I|\bmod2}\prod_{i\in I} A_i\), as the \(A_i\) are \(1\bmod8\) and prime to \(D_0\). Twisting \(E_0\) or \(E_0^{d_0}\) by this positive product of the \(A_i\) contributes sign \(+1\) because it is a local square at all primes of the respective conductors. A private prime gives disjointness as before, and the character argument gives the rank and local-kernel bounds.

For clarity we justify the one sieve change needed for an irreducible quartic factor. For nonzero values of \(J\) up to absolute value \(T\), the number of all integer pairs is \(A_JT^{1/3}+o(T^{1/3})\), where \(A_J\) is the full real area, by \cite[Lemma 2.1]{sxk}. For any fixed prime cutoff \(P\), imposing \(p^2\nmid J\) for \(p\le P\) multiplies this main term by the finite product of local densities. Indeed first bound the coordinates by \(BT^{1/6}\) and count residue classes in this bounded dilation. The omitted tail is bounded by the unrestricted count minus the count in the bounded region, so its relative size tends to zero as \(B\to\infty\). By \cite[Theorem 1.2]{sxk}, the count of squarefree values with their representing pairs has the main term with the full Euler product, since \(2>7\cdot4/18\) and there is no fixed square divisor. Subtracting these counts shows that among pairs passing the finite sieve the loss to larger prime squares is \(o_{P\to\infty}(1)T^{1/3}\) in the limit superior as \(T\to\infty\). This upper bound applies in our cone and congruence class too, since the small-prime conditions at \(\Sigma\) hold automatically.

The shared-prime estimate of Section~\ref{sxcount} still holds. Indeed, outside \(\Sigma\) there are at most six simple projective roots and \(J(1,0)=1\). The same shell summation, collision bound and division by \(m!\) therefore give the formula of Theorem~\ref{sextic} with
\[
 Z=X^{1/2^{m-1}}/|D_0|,\qquad
 \Lambda=M_0^{-2}\operatorname{area}\{(w,z)\in\mathcal C:J(w,z)\le1\},
\]
and \(\Delta_m^*\) formed with \(J\) in place of \(G\) and \(M_0\) in place of \(M\). This specifies the constant and proves its positivity.
\end{proof}

\section{Removing the rational two-torsion hypothesis}\label{allcurves}

\subsection{Local profiles and rational points}\label{quarticsigns}
The rational abscissa construction is classical. See \cite[Section 3.1]{wat} and \cite{petit} for related counts of twists by point height. Costa and Lozano-Robledo \cite{costa} construct positive-rank twists with prescribed signs and discuss Mestre's rank-two construction. For the counting problem we vary both coordinates in the abscissa and apply a binary squarefree sieve. This also gives a simultaneous lower bound for the fine coranks by using \(p\)-parity.

\begin{proof}[Proof of Theorem~\ref{quarticfamily}]
Choose an integral short equation \(A:y^2=f(x)=x^3+a x+b\). We first make a finite enlargement of the field to avoid. The torsion of \(A\) in the compositum of all quadratic fields is finite. Indeed at two distinct odd good primes \(\ell_1,\ell_2\) the residue degrees in every finite multiquadratic field divide two. Reduction injects prime-to-\(\ell_i\) torsion into \(A(\F_{\ell_i^2})\), by the formal group. Thus every torsion order divides the product of these two group orders. Adjoin to \(B\) the coordinates of all such torsion and take a normal closure \(B'\). Disjointness from \(B'\) implies the required torsion equality.

Enlarge \(S_0\) to a finite set \(\Sigma\) containing three, all primes ramified in \(B'\) and those dividing \(4a^3+27b^2\). At the new primes take symbol \(+1\). Put \(M=8\prod_{\ell\in\Sigma,\ \ell>2}\ell\), \(L=M^2\), and
\[
 J(u,v)=v(u^3+aL^2uv^2+bL^3v^3).
\]
This is separable of degree four, and \(J(u,v)=L^3v^4f(u/(Lv))\) when \(v\ne0\). Require \(v\equiv1\bmod M\) and take \(u\) in a fixed unit class modulo \(M\), with residues of the prescribed symbols at odd primes and with residue \(1\) or \(5\) modulo eight according as \(\eta_{i,2}=1\) or \(-1\). Since \(J\equiv u^3\bmod M\), every squarefree value \(d_i=J(u_i,v_i)\) has the required symbols and is \(1\bmod4\). Choose the same residue class for repeated prescriptions.

For each real sign take an open angular sector with \(v>0\) in which \(J\) has that sign. Both exist by taking \(u/v\) large positive or large negative. As in Section~\ref{sxgeneral}, shrink each sector so its closed angular interval misses the zeros of \(uvJ\), and the sector is disjoint from its images under all nonidentity rational automorphisms of \(J\). Fix one such sector per sign. Throughout the sectors require \(|J|>1\). For \(d=J(u,v)\), the twist \(d y^2=f(x)\) has the rational point
\[
 \left(\frac{u}{Lv},\frac{1}{M^3 v^2}\right).
\]
On \(A\) this gives a point over a quadratic field. The finite torsion set above excludes only finitely many abscissae. A squarefree nonzero value forces \(\gcd(u,v)=1\) by homogeneity, so deleting the corresponding pairs costs finitely many choices.

Require the product of all values to be squarefree. Each nonempty product \(d_I\) is an odd fundamental discriminant with a prime outside \(\Sigma\) occurring to order one. This proves independence of the square classes and disjointness from \(B'\), since a nontrivial intersection would contain a quadratic field. The conductor--discriminant formula gives
\[
 |\operatorname{disc}F|=\left(\prod_i |d_i|\right)^{2^{m-1}} .
\]
All products are prime to \(N_A\), so the twist formula of \cite[p.~2]{rad} gives \(w_I\) as claimed. The point construction in each generating character gives the rank bound. At every \(p\), the rational twist corank is odd for each negative sign by \cite[Theorem 1.4]{dd}, and even and positive for each positive generating sign. These characters contribute at least \(k_-+2k_+\) in total.

For precision, restriction and corestriction on the ordinary Selmer groups have composites given by the degree and by the group sum. The local Kummer conditions are stable under both maps, since the transfer of a Kummer class is the Kummer class of the sum of conjugate points. The same argument applies to the kernel of localization at all places. On Pontryagin duals tensored with \(\Q_p\) the degree is invertible. Twisting the actions by each quadratic character and using the two composites therefore identifies the coranks with sums of the corresponding rational twist coranks, including at two. On a rational twist the image of ordinary Selmer under localization has corank at most one. Away from \(p\) the local point group tensored with \(\Q_p/\Z_p\) vanishes and at \(p\) its corank is one. Each positive generating sign therefore contributes at least one to the fine corank in addition to the trivial character.

\smallskip
\noindent\emph{Counting.}
Let \(\mathcal C_i\) be the chosen sector, and write
\[
 \Lambda_i=M^{-2}\operatorname{area}\{(u,v)\in\mathcal C_i: |J(u,v)|\le1\},
 \quad \gamma=\tfrac12,\quad Z=X^{1/2^{m-1}}.
\]
Let \(n_\tau\) count the occurrences of each complete profile \(\tau=(\varepsilon_i,(\eta_{i,\ell})_{\ell\in S_0})\). Set
\[
 \Delta=\prod_{\ell\notin\Sigma}\ell^{-4m}
 \#\{(\boldsymbol u,\boldsymbol v)\bmod\ell^2:
       \ell^2\nmid\textstyle\prod_i J(u_i,v_i)\}.
\]
The count is asymptotic to
\[
 \frac{\gamma^{m-1}\Delta\prod_i\Lambda_i}
 {(m-1)!\prod_\tau n_\tau!}\,Z^\gamma(\log Z)^{m-1}.
\]
Here are the details needed to pass from the sextic estimate to this formula. In a sector, \(|J|\) is comparable to the fourth power of the norm. Before sieving, each single count is \(\Lambda_i T^{1/2}+O(T^{1/4}+1)\) by dilation, also with the corresponding index factor in further fixed residue classes. The partial summation of Section~\ref{sxcount} therefore applies with \(\gamma=1/2\). Each prime outside \(\Sigma\) has at most four simple projective roots, including the root at infinity. Counting separately in the two affine charts gives an \(O_m(\ell^{-2})\) local loss. The pair \((1,1)\) gives a unit at all primes of \(\Sigma\). For \(\ell\notin\Sigma\) one has \(\ell\ge5\), so the \(\ell+1\) projective directions outnumber the roots and a unit exists for every coordinate. In particular \(\Delta>0\).

The unrestricted squarefree tail bound of Section~\ref{sxgeneral} applies by \cite[Theorem 1.2]{sxk} since the largest irreducible factor has degree at most three and there is no fixed square divisor. For two shells of scales \(H\le H'\), with \(|J|\asymp H^4\) in the first, a single divisibility condition costs \(O(1/\ell+1/H)\) relative to \(H^2\), using both charts. For \(\ell\le H\) multiply the two estimates, and for \(\ell>H\) the first value has boundedly many such prime divisors, each costing \(O(1/H)\) on the second shell. This proves convergence of the simultaneous sieve as in Section~\ref{sxcount}. The exceptional pairs with more than one rational orbit per signed value are \(O(T^{1/2-\delta})\) for some \(\delta>0\) by \cite[Lemma 2.4]{sx}. They have negligible contribution to the product count by the shell argument there. Each remaining signed value occurs once within its prescribed sector. The absolute discriminants of the quadratic subfields determine the \(|d_i|\) as their minimal nontrivial elements for divisibility. The congruence \(d_i\equiv1\bmod4\) recovers the sign, hence the full profile. Thus the multiplicity to divide out is precisely \(\prod_\tau n_\tau!\) outside the negligible set. This proves Theorem~\ref{quarticfamily}.
\end{proof}

For \(A=E\) of the introduction, take all profiles positive and split at two and seven. This yields totally real fields with every twist sign positive. A private prime away from two and seven occurs in each nontrivial quadratic subfield, and the dyadic completions are \(\Q_2\). These are the local hypotheses of the stronger dyadic estimate of \cite[Theorem G]{selmer}.

For a numerical example without rational two-torsion, \(A:y^2=x^3+x+1\) has no rational root of its defining cubic. Use \(L=1\) with direct local tests on \(d=J(u,v)\) for \(|u|\le256\), \(1\le v\le128\) odd and \(\gcd(u,v)=1\). Require \(|d|>1\) squarefree, \(d\equiv1\bmod8\) and \((d/31)=1\). On \(Y^2=X^3+d^2X+d^3\) use the point \((du/v,d^2/v^2)\), retaining it when the double has nonintegral abscissa. The Nagell--Lutz test of Lemma~\ref{signs} then certifies infinite order. The program \texttt{quartic.py} gives \(678\) positive and \(482\) negative distinct discriminants, with \(164109\) and \(85508\) unordered coprime pairs within the two lists. These tests illustrate the point and symbol conditions, independently of sector restrictions, torsion preservation or the asymptotic count.

\subsection{Two points over a general rational curve}
\begin{proposition}[A construction away from two exceptional invariants]\label{torsionfree}
Let \(A/\Q\) have \(j(A)\notin\{0,1728\}\). Fix \(m\ge1\) and a finite extension \(B/\Q\). There are
\[
 \gg_{A,B,m}\frac{X^{1/(6\cdot2^{m-1})}}{(\log X)^2}
\]
distinct degree \(2^m\) multiquadratic fields of absolute discriminant at most \(X\), disjoint from \(B\), preserving the torsion of \(A\), and satisfying
\[
 \rk A(F)\ge\rk A(\Q)+2m,\qquad
 h_p(A/F)\ge h_p(A/\Q)+m\quad\text{for every }p.
\]
With the rank gain weakened to \(2m-1\), the field count is \(\gg_{A,B,m}X^{1/(2\cdot2^{m-1})}\) with the same fine corank bound.
\end{proposition}

\begin{proof}
We justify the one-variable specialization input in detail. Use the quartic construction of Xarles \cite[Theorem 2]{xarles}. It is important that the two maps to a quartic genus-one curve be converted into points on twists of its elliptic model. Write \(A:y^2=x^3+a x+b\), \(c=-a^3/b^2\), \(\lambda=-b/a\). Then \(c\ne0,27/4\) and \(A\) is the twist by \(\lambda\) of \(A_c:Y^2=X^3-cX+c\).
Put \(D:y^2=x^4+x^3+c/64\). On \(D\) set
\[
 T=2y+2x^2+x,\qquad X=4T,\qquad Y=4((4T-1)x+T).
\]
The identity \((4T-1)x^2+2Tx+c/16-T^2=0\) gives \(Y^2=X^3-cX+c\) and \(dX/Y=dx/(2y)\). For the parameter \(t\) let
\[
 q=t^2+t+1,\quad l=(t+1)(t^2+1),\quad
 x=-q/l,\quad z=t x,\quad H(t)=c l^4-64t^3 q^3 .
\]
On \(s^2=H(t)\), both \((x,s/(8l^2))\) and \((z,s/(8l^2))\) lie on \(D\), since \(x^4+x^3=z^4+z^3=-t^3q^3/l^4\). The degree-twelve polynomial is separable. Indeed, a root has \(tql\ne0\), and a multiple root would satisfy
\[
 4tq l'-3q l-3tq'l=0 .
\]
The left side equals \(R=(t-1)(t^2+2t+3)(3t^2+2t+1)\), and at \(c=27/4\) the polynomial \(H\) equals \(R^2(3t^2+2t+3)/4\). Since \(l\ne0\) at the given root, this would force \(c=27/4\), a contradiction.
Map both points to \(A_c\) and subtract from each its conjugate under \(s\mapsto-s\). These differences descend to the quadratic twist by \(H(t)\). Their pulled-back invariant differentials are \(dx/y\) and \(dz/y\) with \(y=s/(8l^2)\), because the involution changes the sign of the differential. They are linearly independent over \(\Q\). Indeed, any linear relation would give \((a_1+a_2t)q=a_3 l\) for constants, impossible by coprimality of \(q,l\) unless all three constants vanish. A torsion combination would have zero differential after multiplication by its order. This proves independence modulo torsion.

The specialization result in \cite[Section 3, Lemma 1]{sttw} applies to this nonconstant twist, yielding rank at least two at all but finitely many rational parameters. To count twists of \(A\), clear denominators by a square in the degree-twelve homogenization of \(\lambda H\). The sign of the factor is intentional since twisting twice by \(\lambda\) returns the original isomorphism class. The resulting integral form has nonzero discriminant. Apply \cite[Theorem 2]{sttw} with squarefree exponent two and modulus one. It yields \(\gg Y^{1/6}/(\log Y)^2\) distinct signed squarefree parts of size at most \(Y\). A rational parameter contributes only one square class because the homogenizing degree is even, so the excluded parameters remove only finitely many values.

Now choose \(m-1\) fixed such classes independent modulo the finite space of quadratic characters of \(B'\) in the proof of Theorem~\ref{quarticfamily}. At each stage only finitely many square classes are forbidden. Write \(K\) for the resulting multiquadratic field, taking \(K=\Q\) if \(m=1\). Vary the last squarefree part \(d\), discarding those whose quadratic fields are contained in \(B'K\). This yields the required disjointness, degree and torsion equality. By the conductor--discriminant formula,
\[
 |\operatorname{disc}K(\sqrt d)|\ll_K |d|^{2^{m-1}},
\]
since the \(2^{m-1}\) new characters are products of the last character with fixed characters of \(K\), each of conductor \(O_K(|d|)\). A field accounts for at most \(2^m-1\) possible \(d\). Taking \(Y\) a sufficiently small constant times \(X^{1/2^{m-1}}\) gives the count. The character argument of Theorem~\ref{quarticfamily} now uses two rational points on each generating twist for both bounds, without parity. To obtain the second assertion keep the first \(m-1\) classes and take the final quadratic field from Theorem~\ref{quarticfamily} with one generator, positive twist sign and disjointness from \(B'K\). Its twist has rank at least one and fine corank at least one by \(p\)-parity. The same discriminant estimate proves the asserted power.
\end{proof}

\begin{corollary}[Interpolation at fixed degree]\label{mixrank}
Assume \(j(A)\notin\{0,1728\}\), and fix the data \(B,m\) of Proposition~\ref{torsionfree}. For each \(1\le t\le m\), the number of fields of degree \(2^m\) and absolute discriminant at most \(X\), disjoint from \(B\), preserving torsion, giving rank gain at least \(2m-t\) and fine corank gain at least \(m\) at every prime is
\[
 \gg_{A,B,m} X^{1/2^m}(\log X)^{t-1}.
\]
The last \(t\) generators can have any fixed profiles of Theorem~\ref{quarticfamily} giving positive individual twist signs, with the constant then also depending on those profiles.
\end{corollary}
\begin{proof}
Fix \(m-t\) independent two-point classes as in the proof of Proposition~\ref{torsionfree}, giving a field \(K\) disjoint from \(B'\). Take \(K=\Q\) if \(t=m\). Apply Theorem~\ref{quarticfamily} with \(t\) generators and avoidance field \(B'K\), obtaining \(L\). For default profiles use the last sentence of that theorem. The degree identity \([B'KL:B']=[K:\Q][L:\Q]\) gives disjointness and preservation of torsion. The character spaces of the two sets of generators are distinct. The first set contributes two points and one fine direction per generator, the second at least one of each by the positive sign and the Selmer calculation. Contributions of all other new characters are nonnegative.

The construction makes the variable discriminants prime to the discriminant of \(K\). Thus \(\mathcal D_{KL}=\mathcal D_K^{2^t}\mathcal D_L^{2^{m-t}}\), writing \(\mathcal D_M=|\operatorname{disc}M|\), by the coprime discriminant formula. Apply the count for \(L\) up to \((X/\mathcal D_K^{2^t})^{1/2^{m-t}}\). Each compositum has at most the number of subspaces of \(\F_2^m\) possible intermediate fields \(L\). This bounded multiplicity suffices.
\end{proof}

\begin{corollary}[A model with a three-isogeny]\label{threeisog}
If \(A\) has a model
\[
 y^2=x^3+\frac{b^2}{4c}x^2+bx+c,\qquad bc(b^3-54c^2)\ne0,
\]
the full gain \(2m\) and fine corank gain \(m\) of Proposition~\ref{torsionfree} hold in a family with count asymptotic to \(\kappa X^{1/(3\cdot2^{m-1})}(\log X)^{m-1}\), \(\kappa>0\). This includes elliptic curves with a rational cyclic subgroup of order three and \(j\ne0\).
\end{corollary}
\begin{proof}
After translation of the common abscissa of the two nonzero subgroup points to zero, the tangent there has triple contact. Writing the equation as \(y^2=x^3+a x^2+b x+c\) gives \(c\ne0\) and \(a=b^2/(4c)\) by squaring the tangent. If \(b=0\), then \(j=0\). Take the homogenization \(G_3\) of
\[
 -bc\left(2t^6+(18c^2-b^3)t^4+(54c^4+2b^3c^2)t^2+54c^6-b^3c^4\right)
\]
from \cite[Corollary 3.5]{rs}, clearing denominators by a square. The polynomial inside the parentheses has discriminant \(2^{25}b^{12}c^{16}(b^3-54c^2)^3\). In particular \(G_3\) is separable. The two independent sections there and \cite[Section 3, Lemma 1]{sttw} give the required rank on each specialization except finitely many rational parameters. Apply the construction of Section~\ref{sxgeneral} to \(G_3\) with any primitive seed of nonzero value, including all primes ramified in \(B'\) in its exceptional set. The normalized form has value one at \((1,0)\), and the squarefree sieve \cite[Theorem 1.2, condition (1.4)]{sxk} includes the case of a degree-six irreducible factor when \(k=2\). The two-prime Kummer test there is replaced here by specialization. The finitely many excluded directions give finitely many retained primitive pairs and deleting them leaves the leading constant unchanged. All remaining steps use only the common seed square class, pairwise coprime squarefree normalized values, and separability of the sextic. Thus the discriminant count, disjointness and character argument give the conclusion.
\end{proof}

\section{Improved counts from factorization and from a fixed subfield}\label{better}
We give two ways of improving the lower bound of Proposition~\ref{torsionfree}. The first retains its power of \(X\) and varies all the parameters. The second can improve the power itself but requires a fixed supply of independent points.

\begin{proposition}[A factorization criterion]\label{split12}
In the notation of Proposition~\ref{torsionfree}, suppose every irreducible factor of \(H\) over \(\Q\) has degree at most six. For the full gains \(2m,m\) there is a family with count asymptotic to
\[
 \kappa X^{1/(6\cdot 2^{m-1})}(\log X)^{m-1},\qquad \kappa>0.
\]
The generators may all be prescribed the local square classes of any one nonzero value of the homogenized \(\lambda H\) at any fixed finite set of places. The factorization condition holds if \(x^4+x^3+c/64\) is reducible or has Galois group of order at most six.
\end{proposition}
\begin{proof}
The roots of \(H\) are the ratios \(z/x\) of distinct roots of the quartic. Indeed \(x=-q/l,\ z=tx\) in the proof of Proposition~\ref{torsionfree} give such a pair for every root of \(H\). Neither root of the quartic is zero and the ratio cannot be one, since \(c\ne27/4\). There are twelve distinct roots of \(H\) and exactly twelve ordered pairs, so this correspondence is equivariant and bijective. With a rational root the orbits have sizes at most six. If the quartic factors into two quadratics, its splitting field has degree at most four. More generally a group of order at most six has all orbits of size at most six, covering also the irreducible cyclic and Klein four cases.

Clear denominators by a square and write \(G\) for the integral form of degree twelve. Take the primitive seed \(P_0\), complement \(Q_0\) and modulus \(M_0\) as in Section~\ref{sxgeneral}, including the ramification of \(B'\), primes of the discriminant of \(G\), two and the primes of its seed value. A rational seed may be made primitive since the degree is even. Write \(d_0\) for the signed squarefree part and \(D_0\) for the fundamental discriminant of that class. The separable form
\[
 J(w,z)=G(wP_0+M_0zQ_0)/G(P_0)
\]
is integral and \(J(1,0)=1\). With \(M_0\) divisible by \(8\) and the indicated primes, the condition \((w,z)\equiv(1,0)\bmod M_0\) makes \(J\) a local square at those primes. Use a small cone with \(J>0\) near the seed, disjoint from its images by nonidentity rational automorphisms and bounded away in angle from zeros and axes. Each \(A_i=J(w_i,z_i)>1\) with squarefree product gives a private prime. The character discriminants and field recovery after removing \(D_0\) are exactly those in Section~\ref{sxgeneral}. Finitely many exceptional directions for specialization affect only finitely many primitive pairs. Independence, disjointness, preservation of torsion and both corank and rank estimates follow as in Proposition~\ref{torsionfree}.

Here are the changes to the sieve. Use \(\gamma=1/6\) in Section~\ref{sxcount}, shell radius \(W^{1/12}\), and at most twelve projective roots at each good prime. The large-square error for a single shell is negligible by \cite[Theorem 1.2, condition (1.4)]{sxk} and finite-sieve subtraction as in Section~\ref{sxgeneral}. For shared primes exceeding the smaller radius \(R\), each nonzero value in that shell has \(O(1)\) such divisors since its size is \(O(R^{12})\). For each of these primes the proportion in the other shell of radius \(R'\ge R\) is \(O(1/\ell+1/R')\) by counting the root lines, including the origin. This gives \(O(1/R)\). The smaller primes use the convergent sum of the paired divisibility bounds. The collision estimate \cite[Lemma 2.4]{sx} in degree twelve gives \(O(T^{1/6-\delta})\) exceptional representations for some \(\delta>0\). The cone eliminates all further duplications before dividing by \(m!\).

In detail, set \(\Lambda=M_0^{-2}\operatorname{area}\{\mathbf x\in\mathcal C:J(\mathbf x)\le1\}\) and let \(\Delta\) be the product over primes outside the modulus of the fractions of \(m\)-tuples of pairs modulo \(\ell^2\) with \(\ell^2\nmid\prod_i J(w_i,z_i)\). Every factor is positive by \((1,0)\) and the local loss is \(O_m(\ell^{-2})\). With \(Z=X^{1/2^{m-1}}/|D_0|\) the count is asymptotic to
\[
 \frac{\gamma^{m-1}\Lambda^m\Delta}{m!(m-1)!}\,Z^\gamma(\log Z)^{m-1},
\]
by the same shell convolution. This also specifies \(\kappa\).
\end{proof}

For \(c=-128\), the quartic has root one. The curve \(A_c:y^2=x^3+128x-128\) has no rational point of order two, since its cubic is increasing with unique real root strictly between zero and one. A rational cyclic subgroup of order three would give a rational root of
\(3x^4+768x^2-1536x-16384\). By the rational root test its denominator divides three. For negative 3-adic valuation the leading term has strictly smallest valuation, while for integral 3-adic input the constant is a unit and all other terms are nonunits. Thus neither small-isogeny criterion is needed here.

\begin{proposition}[An arbitrary fixed subfield]\label{surplus}
Let \(A/\Q\) be any elliptic curve. Suppose \(K/\Q\) is multiquadratic of degree \(2^u\), linearly disjoint from a fixed finite extension \(B/\Q\), with \(A(K)_{\tor}=A(\Q)_{\tor}\). One can take \(K=\Q\). For each nontrivial character of \(K\), let \(r_\chi\) be the rank of the associated quadratic twist over \(\Q\), and put
\[
 R=\sum_{\chi\ne1}r_\chi,\qquad H_0=\sum_{\chi\ne1}\max(0,r_\chi-1).
\]
Let \(b\ge0,\ t\ge1,\ m=u+b+t\). If \(b>0\), suppose \(A\) has infinitely many quadratic twists of rank at least two. This holds in particular for \(j(A)\ne0,1728\) by Proposition~\ref{torsionfree}. There are
\[
 \gg_{A,K,B,b,t} X^{1/2^m}(\log X)^{t-1}
\]
degree \(2^m\) fields containing \(K\), disjoint from \(B\), preserving torsion, with rank gain at least \(R+2b+t\) and fine corank gain at least \(H_0+b+t\) at every prime. For \(R\ge 2u+t\) and \(H_0\ge u\) this gives both full gains.
\end{proposition}
\begin{proof}
Choose \(b\) rank-two or higher classes successively independent of the quadratic characters of the normal closure of \(KB\) enlarged by the finite multiquadratic torsion field of \(A\), and of the classes already chosen. This excludes finitely many classes at every step. Write \(K'\) for the compositum with \(K\). Apply Theorem~\ref{quarticfamily} with \(t\) generators of positive twist sign, avoiding the enlarged field including \(K'\). Let \(L\) denote the varying field. The entire extension added to \(K\) is linearly disjoint from the original enlarged field, by the successive degree equalities. Thus \(K'L\) is disjoint from \(B\) and intersects the torsion field inside \(K\). This last assertion uses that \(K\) lies in the enlarged field. It does not require that \(K\) itself avoid the field of torsion coordinates.

Each character in the first sum contributes at least \((r_\chi-1)_+\) fine directions by the local dimension bound over \(\Q\), as in Theorem~\ref{quarticfamily}. Each of the next \(b\) gives at least two points and one fine direction. Each final generator gives one point and at least one fine direction by the positive sign and \(p\)-parity. The character summands are disjoint after tensoring with \(\Q_p\), including at two. The discriminants of \(L\) and \(K'\) are coprime by construction, so the varying bound for \(|\operatorname{disc}L|\) is a fixed multiple of \(X^{1/2^{u+b}}\). Each compositum contains a bounded number of possible \(L\), by counting subspaces. This proves the exponent and the logarithm.
\end{proof}

\begin{corollary}[Two exceptional invariants and a general example]\label{rankthree5}
For any of the three curves \(E:y^2=x^3+a x+b\) below and any fixed \(B\), all but finitely many quadratic classes \(\delta\) give curves \(A=E^\delta\) for which the two full gains hold with count \(\gg_{A,B}X^{1/4}\) in degree four. For the last curve the count is \(\gg_{A,B,m}X^{1/2^m}\) in every degree \(2^m,\ m\ge2\).
\end{corollary}
\begin{proof}
The triples of points in the following table are independent. Each row gives a prime \(q_0\) where the reduction order is prime to three, and three additional good primes.
\begin{center}\small
\begin{tabular}{cclcl}
\toprule
\(a\)&\(b\)&points&\(q_0\)&other primes\\
\midrule
0&113&\((-4,7),(2,11),(8,25)\)&19&\(5,7,11\)\\
\(-82\)&0&\((-9,3),(-8,12),(-1,9)\)&5&\(11,23,47\)\\
\(-44\)&1&\((-6,7),(-2,9),(0,1)\)&13&\(7,11,41\)\\
\bottomrule
\end{tabular}
\end{center}
The orders at \(q_0\) are \(28,10,16\) respectively. At the other primes, in order, the triples of orders are \((6,12,12),(12,24,48),(12,12,39)\). Each is divisible by three exactly once. Reduce the points modulo triples in the finite group. Use for \(+1\) the class of the first affine point in lexicographic order of residues outside the triples. In row order the resulting matrices, with one prime per row, are
\[
 \begin{pmatrix}1&-1&0\\0&1&1\\1&0&-1\end{pmatrix},\quad
 \begin{pmatrix}1&1&1\\1&-1&0\\-1&0&-1\end{pmatrix},\quad
 \begin{pmatrix}0&-1&0\\0&1&1\\1&1&0\end{pmatrix}.
\]
The finite calculation can be made by listing \(0\le x,y<q\), adjoining infinity, and marking \(2P+P\) for every point. The three determinants, all nonzero modulo three certify independence modulo torsion, since the prime \(q_0\) excludes rational three-torsion. Indeed a primitive integral relation up to torsion would reduce to a nontrivial kernel vector.

In each case the torsion over \(\Q\) has exponent dividing two by the listed good orders. For each prime component take the gcd omitting its residue characteristic. Only finitely many quadratic fields enlarge this torsion, by the finiteness argument in Theorem~\ref{quarticfamily}. Choose \(K=\Q(\sqrt\delta)\) outside these fields and the quadratic subfields of the normal closure of \(B\). Then \(A(K)\) has the same torsion as \(E(K)\) up to isomorphism and this is rational on \(A\), since twisting preserves the rational two-torsion. The nontrivial character contributes rank at least three since \(A^\delta\simeq E\). Apply Proposition~\ref{surplus} with \(u=t=1\), first with \(b=0\) and in the last case with \(b=m-2\). Here the letter \(b\) in that proposition counts additional fixed generators, independently of the displayed equation.
\end{proof}

The exceptional examples use one fixed quadratic subfield for each curve. They do not establish a rank-two specialization for every exceptional twist in degree two. In particular \cite[Corollaries 3--4]{xarles} refers the exceptional invariants to earlier work, and the printed set in Corollary 4 uses the opposite rank inequality. We rely on the explicit maps only in the range verified in Proposition~\ref{torsionfree}. The count in Corollary~\ref{rankthree5} also has no asserted uniformity in \(\delta\).

\subsection{Two sources of full gain at the faster power}\label{fast6}
The power \(1/2^m\) in Theorem~\ref{quarticfamily} is available for the full rank gain if the fixed characters contribute additional points. There is a second mechanism when the curve admits a quadratic self-twist up to isogeny. In that case a varying point produces two distinct character directions.

\begin{corollary}[A supply of rank-three twists]\label{manythree}
Suppose \(A/\Q\) has infinitely many quadratic twists of rank at least three. For \(m\ge2\), the number of degree \(2^m\) fields as in Proposition~\ref{surplus} with both full gains and arbitrary fixed avoidance field \(B\) is
\[
 \gg_{A,B,m} X^{1/2^m}(\log X)^{\lfloor m/2\rfloor-1}.
\]
This holds for every curve \(\Q\)-isogenous to a quadratic twist of \(y^2=x^3-x\) or of
\(y^2=x(x-1)(x-\lambda)\) where
\[
 \lambda\in\{-2a^2,(1-a^2)/(a^2+2),a(a-2)/(a^2+1)\}\setminus\{0,1\},\qquad a\in\Q.
\]
It also holds for every curve \(\Q\)-isogenous to a quadratic twist of a curve with full rational two-torsion and a rational cyclic subgroup of order four.
\end{corollary}
\begin{proof}
Take \(u=\lceil m/2\rceil\) rank-three classes successively independent over the field enlarged by \(B\) and the torsion coordinates as in Theorem~\ref{quarticfamily}. Then \(R\ge3u,\ H_0\ge2u\). Take \(b=0,\ t=m-u\) in Proposition~\ref{surplus}. The last assertions use \cite[Theorems 5.5 and 5.6(i), Remark 5.7]{rs}, which yield infinitely many such classes without a parity assumption. A fixed quadratic twist permutes all classes, and a rational isogeny twists compatibly and preserves rank. The torsion avoidance is made for \(A\) itself.
\end{proof}

\begin{proposition}[Quadratic self-twists]\label{self6}
Suppose \(A^\chi\) is \(\Q\)-isogenous to \(A\) for a nontrivial quadratic character \(\chi\). Let \(K\) in Proposition~\ref{surplus} contain the quadratic field of \(\chi\), with \(u\ge1\). For every \(t=m-u\ge1\) there is a family of degree \(2^m\) with
\[
 \#\{F:|\operatorname{disc} F|\le X\}\gg X^{1/2^m}(\log X)^{t-1}
\]
having the same avoidance and torsion properties and satisfying, for every prime \(p\),
\[
 \rk A(F)-\rk A(\Q)\ge R+2t,\qquad
 h_p(A/F)-h_p(A/\Q)\ge H_0+2t .
\]
The implied constant may depend on the fixed curve, fields and \(m\).
\end{proposition}
\begin{proof}
Use the varying extension in the proof of Proposition~\ref{surplus} with \(b=0\). For each of the \(t\) generating characters \(\psi\), the character \(\chi\psi\) gives an isogenous twist by tensoring the isogeny with \(\psi\). Isogenies preserve the rationalized fine corank, since they induce maps on the global and local kernels in both directions whose composites are multiplication by their degree. Thus each pair contributes at least two independent rank directions and two fine directions. The characters are distinct because the new generators are independent modulo the old character group. The count of fields does not need to recover the preferred character within each pair, since the possible subfields of the varying degree are bounded in number.
\end{proof}

\begin{corollary}[Both exceptional invariants in every higher degree]\label{cm6}
Take \(E\) to be one of \(y^2=x^3+113\) and \(y^2=x^3-82x\), and take \(L=\Q(\sqrt{-3})\) and \(\Q(i)\), respectively. Fix \(B\) disjoint from \(L\). For all but finitely many quadratic classes \(\delta\), the full gains hold for \(A=E^\delta\) for all \(m\ge2\), with avoidance of \(B\) and unchanged torsion. For \(m=2\) use Corollary~\ref{rankthree5}. For \(m\ge3\) the count is at least
\[
 \gg_{A,B,m} X^{1/2^m}(\log X)^{m-3}
\]
and the rank gain is at least \(2m+2\). For the untwisted \(E\) the count with gain at least \(2m+1\) is \(\gg_{E,B,m}X^{1/2^m}(\log X)^{m-2}\) for all \(m\ge2\).
\end{corollary}
\begin{proof}
For \(y^2=x^3+c\), the map
\[
 (x,y)\longmapsto ((x^3+4c)/x^2,\, y(x^3-8c)/x^3)
\]
maps to \(y^2=x^3-27c\) by expansion. It extends to a nonconstant morphism of the smooth projective curves taking origin to origin, hence an isogeny to the twist by \(-3\). For \(y^2=x^3+a x\) the twist by \(-1\) has the identical equation. The same self-isogeny property holds after twisting.

In the first case the split good primes \(7,13,19\) give reduction orders \(12,21,28\). In the second case \(5,13,17\) give \(10,20,26\). For each primary part omit its residue characteristic. In the first case at seven one must additionally use the split prime \(31\) of order \(39\). These orders bound the torsion over \(L\) by one and two respectively. In the second case the point \((0,0)\) supplies the order two. For the untwisted assertion use \(K=L\), \(R\ge3,\ H_0\ge2\) from Corollary~\ref{rankthree5} and the isogeny.

For the varying twist use \(K=L(\sqrt\delta)\). Exclude all classes contained in the normal closure of \(BL\), as well as those for which \(K\) contains any of the finitely many multiquadratic torsion points of \(E\) outside \(E(L)\). For each such point the quadratic extension of \(L\), if it exists, is fixed and has at most three quadratic subfields over \(\Q\). Then \([BK:B]=4\), and all torsion over \(K\) on \(E\) is rational of exponent dividing two, so twisting by \(\delta\) preserves it. The two distinct characters \(\delta,\chi\delta\) contribute \(R\ge6,\ H_0\ge4\). Apply Proposition~\ref{self6} with \(u=2\). The exceptional set is independent of \(m\), as is the one from the proof of Corollary~\ref{rankthree5}.
\end{proof}

\subsection{The remaining obstruction for an arbitrary curve}
Write \(\mathcal B\) for the signed fundamental discriminants \(d\ne1\) with \(w(A^d)=+1\) and rational rank exactly one. For every such twist the \(p\)-parity theorem and the Selmer exact sequence imply
\[
 \operatorname{corank}_{\Z_p}\Sha(A^d/\Q)[p^\infty]\ge1
 \quad\text{for every prime }p .
\]
Here \(\Sha\) denotes the Tate--Shafarevich group. Indeed the full corank is even, at least the rank and hence at least two. This gives a useful quantitative version of the obstruction even without assuming finiteness.

\begin{proposition}[A sparse exceptional set suffices]\label{sparse6}
Use profiles with \(k_+=m\) in Theorem~\ref{quarticfamily}, so each generating twist has positive sign. Retain its avoidance and local prescriptions. For \(m\ge2\), the same asymptotic, including its constant, holds for the subfamily with rank gain at least \(2m\) if
\[
 \sum_{\substack{d\in\mathcal B\\ |d|\le Z}} |d|^{-1/2}=o(\log Z).
\]
For \(m=1\) it suffices that \(\#\{d\in\mathcal B: |d|\le Z\}=o(\sqrt Z)\). Both assertions apply if the exceptional sets in these tests are enlarged to all twists with infinite primary part for every prime. Without either sparsity hypothesis, a field of the original family with rank gain \(2m-u<2m\) satisfies
\[
 \operatorname{corank}_{\Z_p}\Sha(A/F)[p^\infty]\ge u\quad\text{for every }p .
\]
\end{proposition}
\begin{proof}
Each generator already contributes a point, so the last assertion follows by counting the at least \(u\) generators of rank one. Their divisible defects add by rational character decomposition. Restriction and corestriction preserve local triviality and have degree composite, hence give the same isomorphism after rationalizing as for the Selmer groups, even at two.

Set \(Z=X^{1/2^{m-1}}\). Count generator values, without their representation multiplicities. For each profile the number of distinct values up to size \(T\) is \(O(\sqrt T)\) by the sector bound. The product convolution of \(m-1\) such lists up to \(Z/|d|\) is \(O((Z/|d|)^{1/2}(1+\log Z)^{m-2})\), by dyadic grouping as in Section~\ref{sxcount}. Dropping coprimality conditions can only increase this bound. Sum over the positions of the bad generator and its values. The displayed sparse condition makes this \(o(\sqrt Z(\log Z)^{m-1})\). The single-generator case uses the direct cardinality estimate. All remaining generators contribute two points each.
\end{proof}

Either the rational rank input \textup{(R)} or finiteness at one prime for each selected twist suffices to make the exceptional set empty on that selection. The broader announcement \cite{fullbsd6} includes such finiteness. We isolate the implication since the checks recorded there concern formal challenge statements. The proof of the quantitative alternative does not use that announcement.

\section{Several parameters over a number field}\label{relativeproof7}
We give the single-form argument from \cite{iib} here with the
large-prime step for quintics, since the joint count needs its
uniformity in boxes of different sizes.

\begin{lemma}[Five marked directions]\label{five18}
Let \(P\) be a separable binary form of degree at least five over
a number field \(K\). For a finite set \(T\) of prime ideals of
\(K\) the number of directions represented by primitive integral
pairs \((u,v)\) with \(P(u,v)\ne0\) and even valuation of
\(P(u,v)\) away from \(T\) is at most \(C^{1+|T|}\) for a
constant depending only on \(P,K\).
\end{lemma}
\begin{proof}
Over a fixed splitting field choose five linear factors
\(L_1,\ldots,L_5\). On the line adjoin the four square roots
of \(L_i/L_5\), \(1\le i\le4\), and take the smooth complete
model \(C_*\). Odd order at the first four distinct marks gives
geometric degree sixteen. At any of the five marks the geometric
ramification index is two, since units in the completed local ring
over the algebraic closure are squares. There is no other
ramification. Thus \(2g-2=16(-2+5/2)=8\).

Fix a number field \(F\) containing the splitting field and all
two-torsion of the Jacobian \(J_*\) of \(C_*\). Add to the primes
of \(F\) over \(T\) a fixed set including primes over two, primes
of bad reduction of \(J_*\), and primes where the full factorization
is not integral up to a unit with distinct reduced marks. Denote
this union by \(S\). Away from \(S\), primitivity implies that at
most one factor has positive order, which is then even. Each ratio
therefore has a square class in the space of classes of even
valuation outside \(S\). Its dimension is \(O_F(1+|S|)\), by the
exact sequence with \(S\)-units modulo squares and two-torsion in
the \(S\)-class group, a quotient of a fixed finite class group.
The four roots thus generate at most \(2^{O_F(1+|S|)}\) fields
\(L/F\), each multiquadratic of degree at most sixteen and
unramified outside \(S\).

Here is a uniform bound for the rank over any such \(L\).
Let \(\Gamma\) be the Galois group of the maximal pro-two
extension of \(F\) unramified outside \(S\) at finite places.
Its number of topological generators is \(O_F(1+|S|)\):
quadratic characters are bounded by the same square-class space,
and elements spanning the maximal elementary abelian quotient
generate, since every proper closed subgroup lies in an open
subgroup of index two. The last assertion follows in a finite
two-group quotient separating the subgroup from an outside
element. The subgroup corresponding to \(L\) has at most sixteen
times this many generators by rewriting along coset representatives.
Every quadratic extension of \(L\) unramified outside the places
above \(S\) occurs here, since the compositum of its conjugates
over \(L\) is elementary abelian over \(L\) and Galois of
two-power degree over \(F\). Kummer embeds \(J_*(L)/2J_*(L)\)
in characters with values in \(J_*[2]\), unramified outside these
places since division by two on the good model there is finite
\'etale. Thus the rank is \(O_F(1+|S|)\).
Dimitrov, Gao and Habegger \cite{dgh5} bound the number of
\(L\)-points of \(C_*\) exponentially in one plus this rank,
uniformly since \([L:\Q]\) is bounded. Every direction lifts
over one of the fields counted above. Summing gives the claim.
\end{proof}

For an integral quintic factor \(P\), in a bounded box dilated
by \(Y^{1/[K:\Q]}\), a prime square of norm \(q^2>Y^4\) dividing
a nonzero value leaves the squarefree part of its ideal of norm
\(O_P(Y)\). With \(\omega\) denoting the number of prime ideal
divisors, the preceding lemma bounds the number of such primitive
directions by
\[
 \sum_{N\mathfrak a\ll_P Y} C^{1+\omega(\mathfrak a)}
      \ll_{K,P,\epsilon} Y^{1+\epsilon}.
\]
Indeed the Dirichlet series for the weights converges at
\(1+\epsilon\) by its Euler product.

\begin{lemma}[Equal values off the lines]\label{offlines18}
For a separable binary form \(G\) of degree \(r\ge4\) over a number field \(K\), the surface \(G(u,v)=G(w,z)\) has \(O_{K,G}(Y^{7/4}\log^{12}(2Y))\) points of relative height at most \(Y\ge2\) outside its geometric lines.
\end{lemma}
\begin{proof}
Each binary gradient vanishes only at zero by Euler's identity and separability. The surface is smooth and geometrically integral. Paredes and Sasyk \cite[Theorem 5.2]{ps7}, with empty list of reductions, supply an auxiliary polynomial not divisible by its equation, of degree \(O_{K,G}(Y^{3/(2\sqrt r)}+\log(2Y))=O(Y^{3/4})\), vanishing at these points. By B\'ezout the distinct curve components have degrees \(d_i\) summing to \(O(Y^{3/4})\). On a geometric component not defined over \(K\), every \(K\)-point lies on a second conjugate component, costing \(O((\sum d_i)^2)\) in total. For the others use Binyamini, Cluckers and Kato \cite[Theorem 1]{bck7} with absolute height \(Y^{1/[K:\Q]}\), at cost \(O_K(d_i^2Y^{2/d_i}\log^{12}(2Y))\) per curve. For degrees two through seven use \(7Y\sum d_i\) before logarithms, and for larger degrees \(Y^{1/4}(\sum d_i)^2\).
\end{proof}

\begin{proposition}[A family counted by discriminant]\label{cone18}
Suppose the separable binary form \(G\) over \(K\) has even degree \(r\ge4\), with irreducible factors of degree at most five. At finitely many places prescribe, independently, the square class of a nonzero local value. There is a fixed family of quadratic extensions \(K(\sqrt{G(u,v)})/K\) realizing these data with count \(cX^{2/r}+o(X^{2/r})\), \(c>0\), up to absolute discriminant \(X\). One may omit finitely many directions and impose disjointness from any fixed finite extension. Fields are counted over \(K\).
\end{proposition}
\begin{proof}
Clear denominators by a square. Put \(b=[K:\Q]\) and write \(N\) for norm. Let \(S\) contain the specified finite places, those over two and all places of bad reduction of the form and its factorization into fixed integral multiples of irreducible factors, including collisions of zeros and nonunit scalar. Choose primitive local pairs at \(S\) using even homogeneity, and fix one residue class modulo an ideal \(\mathfrak m\) supported on \(S\) preserving primitivity, the valuations \(a_v\) and the local square classes. In \(V=(K\otimes_\Q\R)^2\) choose a relatively open small patch on \(|NG|=1\) with the prescribed signs, compact closure and piecewise smooth boundary. The level is regular by homogeneity. Let \(\mathcal C\) be its cone under scaling by \(0<t\le1\). We may shrink the patch later.
For pairs in \(Y^{1/b}\mathcal C\) in this residue class require primitivity and \(v(G)\le1\) everywhere outside \(S\). Their number is
\[
 \left(\frac{\operatorname{vol}(\mathcal C)}{\operatorname{covol}(\mathcal O_K^2)(N\mathfrak m)^2}
 \prod_{\mathfrak p\notin S}\delta_{\mathfrak p}+o(1)\right)Y^2 ,
\]
where the accepted fraction modulo \(\mathfrak p^2\) is \(\delta_{\mathfrak p}>0\), with \(1-\delta_{\mathfrak p}=O_r((N\mathfrak p)^{-2})\) by counting simple root lines and nonprimitive pairs. A simple root has lifts of order one. For a finite sieve this follows by lattice counting and the Chinese remainder theorem.

For the tail put \(q=N\mathfrak p,\ T=Y^{1/b}\). Pairs both in \(\mathfrak p\) have \(q\ll Y\) by a nonzero coordinate. The minimum separation in the ideal is \(\gg q^{1/b}\) by the norm. Packing gives \(O((1+T/q^{1/b})^{2b})=O(Y^2/q^2)\) pairs. Thus all remaining estimates may use pairs primitive everywhere.
If \(\mathfrak p^2\) divides a value it divides a single factor. For factors of degree \(j\le4\) the nonzero norm is \(O(Y^j)\), so only \(q\ll Y^2\) is possible. First use the range \(L<q\le CY^2\) for every factor with \(C\ge1\) large enough for all factors of degree at most four. For each of at most \(r\) simple projective roots modulo \(\mathfrak p^2\) the pairs belong to a lattice of index \(q^2\). If two are \(K\)-independent, multiplying both by an integral basis gives \(2b\) real independent lattice vectors of size \(O_K(T)\). The covering radius is \(O_K(T)\), so disjoint nearest-point cells give \(O(Y^2/q^2)\) pairs. Otherwise the primitive pairs for this root lie in one \(K\)-direction, hence differ by units. They have the same radial parameter by the norm of the unit. The patch bounds the norms of all embedded pairs above and away from zero, after removing that common radial parameter. Thus only \(O(1)\) units occur. The tail for \(q>L\), divided by \(Y^2\), is
\[
 O\left(\sum_{N\mathfrak p>L}(N\mathfrak p)^{-2}+\pi_K(CY^2)/Y^2\right).
\]
It tends to zero on taking first \(Y\), then \(L\), to infinity by the prime ideal theorem \cite{cheb}. For a quintic factor the remaining primes have \(q>CY^2\). The estimate after Lemma~\ref{five18} gives \(O_\epsilon(Y^{1+\epsilon})\) directions. As above each such direction costs \(O(1)\) primitive pairs in the cone. The lemma uses only fixed marks and is independent of the present sieve.

For nonsquares the absolute discriminant is \(c_0|NG|\), where
\[
 c_0=|\operatorname{disc}K|^2\prod_{v\in S}(Nv)^{d_v-a_v}
\]
and \(d_v\) is the local discriminant exponent. Outside \(S\) ramification is exactly order one. Equal classes have equal value ideals. Their ratio is a unit and the radial parameters agree. Shrink the patch so all such ratios lie in a neighborhood of one containing no other unit. We need only handle equal values.

On a line in the equal-value surface both projections to binary blocks have rank two, or both have rank at most one, by separability. In the latter case equality of pure powers on independent coordinates forces both values to vanish. The remaining lines are graphs of linear automorphisms of \(G\), a finite group since it permutes at least three projective zeros and the scalar kernel is finite. Choose the patch around a generic point and shrink it away from its images by every nonidentity automorphism over \(K\). A graph not defined over \(K\) has at most one \(K\)-point by conjugation.

Off the lines a quadruple has relative height \(O(Y)\). Each projective point has \(O(1)\) lifts by primitivity and the same unit argument. Lemma~\ref{offlines18} gives \(o(Y^2)\) ordered unequal collisions. Each fixed square class has a fixed ideal and bounded radius, hence only finitely many representatives in the entire unbounded cone. This handles squares, the subextensions of the avoidance field and omitted directions. Setting \(Y=(X/c_0)^{1/r}\) proves the formula with constant the displayed density times \(c_0^{-2/r}\).
\end{proof}

\begin{lemma}[Common prime divisors in two boxes]\label{shared7}
Let \(G_i\) be fixed separable binary forms of positive degree on two copies of \(K^2\), \(b=[K:\Q]\). Count integral pairs in each block primitive over \(\mathcal O_K\), in bounded sets dilated by \(Y_i^{1/b}\), \(1\le Y_1\le Y_2\), with nonzero form values. Suppose the number of primitive lifts in one direction is bounded uniformly, as in the cones of Proposition~\ref{cone18}. The proportion relative to \(Y_1^2Y_2^2\) for which the two values have a common prime ideal of norm exceeding \(L\) is
\[
 O\left(\sum_{N\mathfrak p>L}(N\mathfrak p)^{-2}+Y_1^{-1}\right)
\]
for sufficiently large \(L\).
\end{lemma}
\begin{proof}
For a good prime of norm \(q\), each of a bounded number of root lines gives a sublattice of index \(q\). If it contains two \(K\)-independent pairs in the block, multiplying by an integral basis bounds its covering radius by \(O(Y_i^{1/b})\). Counting by disjoint cells gives \(O(Y_i^2/q)\) pairs. Otherwise there are \(O(1)\) pairs by hypothesis. Thus for \(q\le Y_1\) the product is \(O(Y_1^2Y_2^2/q^2)\). For \(q>Y_1\) fix the first pair. Its norm of the value is \(O(Y_1^{\deg G_1})\), so it has \(O(1)\) such prime divisors, also when \(Y_1\) is bounded. For each, the second count is \(O(1+Y_2^2/q)=O(Y_2^2/Y_1)\). Summing proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{relative7}]
Choose a short model \(y^2=x^3+ax+b_0\) over \(K\), and the separable quartic
\[
 G(u,v)=v(u^3+auv^2+b_0v^3)
\]
multiplied by a fixed square to clear denominators. At \(v=1\) the original value is \(x^3(1+a/x^2+b_0/x^3)\). Taking \(x\) arbitrarily large locally in a prescribed square class realizes that class at each place by openness of the squares. Over \(K(\sqrt{G(u,v)})\) the point with abscissa \(u/v\) is anti-invariant. By Northcott only finitely many directions give torsion, since torsion has bounded height and these points have degree at most two over \(K\).

Enlarge \(B\) to a finite Galois extension \(B'/K\) containing every torsion point of degree at most \(2^m\) over \(K\), again by Northcott. Take a common finite set \(S\) as in the single-form sieve including the specified finite places and all primes ramified in \(B'\). Include all primes of norm at most five and fix extra local classes at \(S\). Use one cone and one congruence class per generator as in the proof of Proposition~\ref{cone18}. Impose the individual sieves and require no common prime of any two values outside \(S\). Put
\[
 z_i=\prod_{\mathfrak p\notin S,\ \mathfrak p\mid G(u_i,v_i)}N\mathfrak p
     =c_i |N_{K/\Q}G(u_i,v_i)|,\qquad c_i=\prod_{v\in S}(Nv)^{-a_{i,v}},
\]
where \(a_{i,v}\) are the fixed valuations. Keep \(1<z_1<\cdots<z_m\) and remove the exceptional directions.

Every generator has a private ramified prime away from \(S\), so every nonempty product remains nonsquare over \(B'\). This proves the degree, disjointness and torsion claims. Each point spans a copy of \(\operatorname{End}_K(A)\) modulo torsion, since each nonzero endomorphism is an isogeny, and these copies belong to distinct character spaces. This proves the rank gain. At each ramified prime outside \(S\), inertia is of order two and the discriminant exponent is \(2^{m-1}\) by tame ramification. At \(S\) the entire local algebra is fixed by the ordered classes. Consequently
\[
 |\operatorname{disc}L|=C_0\left(\prod_i z_i\right)^{2^{m-1}}
\]
for a fixed \(C_0>0\). The set of nonidentity inertia elements away from \(S\) is precisely the basis dual to the generating characters. It recovers these characters up to permutation. Ordering by the \(z_i\) removes this last ambiguity.

First count ordered blocks without sorting. In a product box with \(Z_i< z_i\le t_i Z_i\), for fixed \(t_i>1\), as \(\min Z_i\to\infty\) the count is
\[
 (\Delta+o(1))\prod_i(\sqrt{t_i Z_i}-\sqrt{Z_i}).
\]
Here the same conditions are applied to \(\widetilde z_i=c_i|NG(u_i,v_i)|\) even before sieving. The density \(\Delta\) is the product of the individual archimedean and congruence factors from Proposition~\ref{cone18}, including \(c_i^{-1/2}\), times the product outside \(S\) of the joint accepted fractions modulo \(\mathfrak p^2\). Those fractions are positive by taking no root in any block, and differ from one by \(O_m((N\mathfrak p)^{-2})\). For a fixed finite sieve this is ordinary lattice counting. The individual tails tend to zero by the single-form estimate in Proposition~\ref{cone18} with \(Y_i=(t_i Z_i/c_i)^{1/4}\), and simultaneous divisors are handled by Lemma~\ref{shared7}, in increasing order of the two scales. The unequal collisions in each block are \(o(\sqrt{Z_i})\) by that same single-form argument. Equal classes have the same \(z_i\), so removal of duplicates works independently on every box. All estimates are uniform as the smallest scale tends to infinity. The trivial lattice estimate for boxes of bounded ratio is \(O(\prod_i\sqrt{Z_i})\) for \(Z_i\ge1\).

Put \(U=(X/C_0)^{1/2^m}\), \(y_i=\sqrt{z_i}\). The region \(1<y_1<\cdots<y_m,\ \prod y_i\le U\) has volume
\[
 \frac1{m!(m-1)!}\int_0^{\log U} e^v v^{m-1}\,dv
 \sim\frac{U(\log U)^{m-1}}{m!(m-1)!}.
\]
Indeed pass to the logarithms and their sum. For precision, partition the \(y_i\) into intervals \((t^j,t^{j+1}]\), \(t>1\) fixed. Boxes meeting the product boundary lie between product cutoffs \(U/t^m\) and \(Ut^m\). For \(m\ge2\), boxes where two indices coincide or the smallest index is below a fixed integer contribute \(O_t(U(1+\log U)^{m-2})\), with constant also depending on the integer. At total index \(l\) there are \(O((1+l)^{m-2})\) such boxes, each of weight \(O_t(t^l)\). For \(m=1\) only bounded initial intervals are lost. Apply the uniform box formula to the rest with the smallest index taken sufficiently large for any prescribed error. Squeezing the two volume estimates and then letting \(t\downarrow1\) gives the asserted asymptotic with
\[
 \kappa=\frac{\Delta C_0^{-1/2^m}}{m!(m-1)!(2^m)^{m-1}} .
\]
\end{proof}

\begin{corollary}[Regular wreath products]\label{wreath7}
Suppose \(K/k\) is Galois of degree \(g\) with group \(G_0\), and \(A\) is defined over \(k\). Put \(M=mg\). There are
\[
 \gg X^{1/(g2^M)}(\log X)^{m-1}
\]
extensions \(D/k\) of absolute discriminant at most \(X\) containing \(K\), with group \((C_2^m)^{G_0}\rtimes G_0\) for the regular permutation action, such that \(D/K\) is disjoint from \(B/K\), \(A(D)_{\tor}=A(K)_{\tor}\) and \(\rk A(D)-\rk A(K)\ge M e_K\). In fact the new rational Mordell--Weil representation restricted to \(G_0\) through a complement contains \(m e_K\) copies of the regular representation.
\end{corollary}
\begin{proof}
Enlarge \(B\) to a Galois extension of \(k\) containing the coordinates of all torsion points of degree at most \(2^M\) over \(K\). Choose \(m\) different primes of \(k\) split completely in \(K\), odd and unramified in this enlargement, by Chebotarev. For generator \(i\) require odd valuation at one chosen place above prime \(i\) and local squares everywhere else over all these primes. Then the \(M\) conjugate classes are independent even over the enlargement by their private odd valuations. Apply the construction of Theorem~\ref{relative7} with these conditions. The compositum \(D\) of the conjugates of \(L\) has the asserted group. Indeed label the roots by \((i,\sigma)\) with squares \(\sigma(d_i)\) for chosen representatives \(d_i\). Independence makes the squarefree monomials a basis, so left translation of the labels with the corresponding action on \(K\) defines a complement. The \(m\) independent sets of points and their translates lie in distinct character spaces over \(K\), giving the claimed regular subrepresentations after taking a basis of each endomorphism span and transporting it by this complement.

The tensor product of the \(g\) conjugate rings of integers over \(\mathcal O_K\) is an order by linear disjointness. Computing its trace determinant locally in tensor bases yields
\[
 |\operatorname{disc}D|\ll_{K,m} |\operatorname{disc} L|^{g2^{M-m}}.
\]
Use the corresponding smaller cutoff in Theorem~\ref{relative7}. The number of possible intermediate fields of \(D/k\) is bounded in terms of the group order, proving the count.
\end{proof}

For example take \(k=\Q\), \(K=\Q(i)\), \(A:y^2=x^3-x\) and \(m=1\). The endomorphism \((x,y)\mapsto(-x,iy)\) is defined over \(K\). This gives \(\gg X^{1/8}\) dihedral extensions of degree eight with rank gain at least four over \(K\) and unchanged torsion over \(K\). In general these normal closures need not be abelian. Neither this argument nor complex multiplication over a larger field establishes gain \(2m\) for every rational curve over multiquadratic fields at the exponent in Theorem~\ref{quarticfamily}.

\subsection{Two points over a general ground field}
We give a second count, allowing a slower discriminant exponent. It does not need a squarefree sieve with a large irreducible factor.

\begin{lemma}[A count with arbitrary factors]\label{any7}
Let \(G\) be a separable binary form over \(K\) of even degree \(r\ge6\). There are
\[
 \gg_{K,G} X^{2/r}(\log X)^{-C}
\]
quadratic fields \(K(\sqrt{G(u,v)})/K\) up to absolute discriminant \(X\), for some \(C=C(K,G)>0\). The bound persists, with constants allowed to depend on the data, after prescribing independently finitely many locally represented nonzero square classes and excluding finitely many fields and directions.
\end{lemma}
\begin{proof}
Clear denominators by a square. Use the cone and congruences in the proof of Proposition~\ref{cone18}, with dilation \(Y^{1/[K:\Q]}\). Retain only global primitivity in place of the squarefree sieve. The nonprimitive tail there does not use the degree, so \(\gg Y^2\) pairs remain. Each direction has bounded multiplicity by the unit argument. Every value is nonzero of norm \(O(Y^r)\).

For a good prime ideal of norm \(q\le Y\) the argument of Lemma~\ref{shared7} bounds the pairs with divisible value by \(O(Y^2/q)\). Larger prime ideals dividing one value are bounded in number by the norm estimate. Summing reciprocal norms of prime ideals up to \(Y\) costs \(O_K(\log\log(3Y))\), by comparison with rational primes. Thus at least half the pairs have \(O_{K,G}(\log\log(3Y))\) prime ideals of odd order, allowing dependence on the imposed conditions. For each such square class the directions lift to one quadratic twist of the genus \((r-2)/2\) double cover. Lemma~\ref{five18}, with \(T_2\) the primes of odd order, bounds their number by \(C_1^{1+\#T_2}\), hence by a fixed power of \(\log(3Y)\). The implied exponent can be taken independent of fixed local data by first using the finite congruence density in each root-line estimate at all sufficiently large primes. More explicitly, for \(q\le Y^{1/(2[K:\Q])}\), in a fixed residue class the lattice count per root line is at most a constant times its volume divided by the product of the congruence index and \(q\). Indeed the lattice contains the product ideal in each coordinate, hence contains a fixed integral lattice multiplied by the rational prime below \(q\). Its cells are of radius \(o(Y^{1/[K:\Q]})\) uniformly. The primitivity density conditional on the fixed primitive residues is bounded below by \(1/\zeta_K(2)\), and primes beyond this shorter cutoff contribute \(O_{K,r}(1)\) per value.

The discriminant of a nonsquare field divides the order discriminant relatively, giving absolute discriminant \(O(Y^r)\). Divide by the multiplicity bound and omit the finitely many forbidden classes, including squares. Taking \(Y\) a sufficiently small multiple of \(X^{1/r}\) proves the result.
\end{proof}

\begin{proposition}[Two independent endomorphism spans]\label{generic7}
In the setting of Theorem~\ref{relative7} suppose \(j(A)\ne0,1728\). There are
\[
 \gg_{A,K,B,m} X^{1/(6\cdot2^{m-1})}(\log X)^{-C}
\]
degree \(2^m\) multiquadratic extensions, disjoint from \(B\), with unchanged torsion and rank gain at least \(2m e_K\). Here one may prescribe local classes represented by the degree-twelve twist form in Proposition~\ref{torsionfree}, with constants depending on the prescribed data.
\end{proposition}
\begin{proof}
Use the formulas of Proposition~\ref{torsionfree} over \(K\). Its separability and differential calculations are identities in characteristic zero. On the fixed smooth curve of \(s^2=H(t)\) the two differences give maps to \(A_c\) whose differential pullbacks are linearly independent even over \(\bar K\), by the same polynomial comparison. The endomorphisms over \(K\) of \(A_c\) identify with those of \(A\) since quadratic twisting acts by a central involution. Composing each map with a \(\Z\)-basis of that ring gives \(2e_K\) maps with no nonzero integral combination constant. Indeed a nonzero endomorphism acts by a nonzero scalar on the differential, and a zero combination of those scalars within one block forces the corresponding endomorphism to vanish.

For completeness the height argument works even for this isotrivial family. For a map \(f\) among these maps or their sums and a varying point \(P\) above \(t\), one has
\[
 \frac{\widehat h(f(P))}{h(t)}\longrightarrow\frac{\deg f}{2}
 \quad(h(t)\longrightarrow\infty).
\]
The canonical height differs by a bounded function from the height of the origin divisor, and \(t\) has degree two. By the height machine \cite{hs7} the ratio follows by bounding the degree-zero difference of normalized divisors above and below by an arbitrarily small positive rational multiple of an ample divisor, up to bounded height errors. Indeed after adding this multiple to either sign the result has positive degree. Polarization gives a rational limiting Gram matrix, positive semidefinite and positive on every nonzero integral vector by the degree formula applied to combinations. A singular rational matrix would have a nonzero integral kernel vector. Thus the limiting matrix is positive definite. Northcott leaves only finitely many exceptional \(t\in K\). Anti-invariance gives the points on the prescribed twists, and twisting back accounts for the factor \(\lambda\).

Apply Lemma~\ref{any7} with \(r=12\). Fix \(m-1\) independent classes successively avoiding the enlarged field of Theorem~\ref{relative7} and the preceding choices. For the last generator vary the field up to discriminant a sufficiently small constant times \(X^{1/2^{m-1}}\), with the same finite exclusions. The tensor order discriminant bound in Corollary~\ref{wreath7} applied to the fixed field and this last quadratic field gives the required cutoff. A compositum has only boundedly many quadratic subfields over \(K\). The independent character contributions add, proving the proposition.
\end{proof}

\section{Simultaneous specialization from Jacobians}\label{simproof8}
Hazama \cite[Theorem 0.1]{hazama8} records the relation between
the generic quadratic twist and homomorphisms from a hyperelliptic
Jacobian. The specialization argument here is the height argument
of Proposition~\ref{generic7} for arbitrary targets. The counting
problem goes back in particular to Stewart and Top \cite{sttw}.
For simultaneous twists of pairs, see Alaa and Sadek \cite{alaa8}
and the earlier work discussed there. Our assertions combine
characterwise lower bounds over a number field with asymptotic
counts for a selected family, local conditions and ramification
statistics. They do not assert a new generic twist formula or
a record generic rank.

\begin{lemma}[A common finite exceptional set]\label{gram8}
Let \(\pi:C\to\mathbf P^1_K\) be a smooth geometrically connected
double cover, with involution \(\iota\). Put
\(j(P)=[P-\iota P]\in J(C)\). For a finite list of abelian
varieties \(A/K\), outside a finite set of \(t\in\mathbf P^1(K)\)
the maps
\[
 \operatorname{Hom}_K(J(C),A)\longrightarrow
 A(K(P))/A(K(P))_{\tor},\qquad
 \phi\longmapsto\phi(j(P)),\qquad P\in\pi^{-1}(t),
\]
are simultaneously injective. On a nonsplit fibre the images
before quotient by torsion are anti-invariant.
\end{lemma}
\begin{proof}
Exclude branch values. Since \(j(\iota P)=-j(P)\), the sign
assertion follows. The construction requires no rational point on
\(C\). Over \(\overline K\), fix \(P_0\) and use linear equivalence
of fibres to get
\[
 j(P)-j(P_0)=2[P-P_0].
\]
These differences generate the Jacobian since degree-zero divisor
classes are generated by point differences and doubling is
surjective. Hence \(\phi\circ j\) is nonconstant for every
nonzero \(\phi\).

Choose a symmetric ample line bundle \(\mathcal L\) on \(A\)
and its canonical height. For a morphism \(f:C\to A\) the height
machine \cite{hs7} gives, with absolute logarithmic heights,
\[
 \lim_{h(t)\to\infty}
 \frac{\widehat h_{\mathcal L}(f(P))}{h(t)}
       =\frac{\deg f^*\mathcal L}{2}.
\]
Indeed the canonical and Weil heights differ by a bounded function.
Subtracting the indicated multiple of \(\pi^*\mathcal O(1)\)
from \(f^*\mathcal L\) leaves a rational divisor of degree zero.
Adding any positive rational multiple of \(\pi^*\mathcal O(1)\)
to either sign gives positive degree and a height bounded below.
Divide the resulting inequalities by \(h(t)\) and let the
multiple tend to zero.

The Hom group is finite free over \(\Z\), for instance by the
faithful action on integral first homology after a complex embedding.
If it is nonzero take a basis \(\phi_1,\ldots,\phi_s\). Polarizing
the formula for the basis maps and pairwise sums shows that the
height Gram matrix divided by \(h(t)\) tends to a rational positive
semidefinite matrix \(H\). For \(0\ne n\in\Z^s\),
\[
 n^{\mathsf t}H n=
 \tfrac12\deg\bigl((\textstyle\sum n_j\phi_j)\circ j\bigr)^*
 \mathcal L>0 .
\]
A singular rational matrix has a nonzero rational kernel vector,
which would give an integral one by scaling. Thus \(H\) is positive
definite, and so are the specialized matrices for sufficiently large
height. A torsion relation would have height zero. Northcott on
\(\mathbf P^1(K)\) and a finite union finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hom8}]
Enlarge \(B\) to a finite Galois extension containing every
torsion point of degree at most \(2^m\) over \(K\) on each listed
variety. Finiteness follows from Northcott and vanishing of the
canonical height. For clarity we give the underlying field
count independently of the distribution results. Use the cones
and congruences of Proposition~\ref{cone18} for all \(G_i\),
with a common \(S\) containing all finite places ramified in
the enlarged field and those of norm at most \(r\). Fix arbitrary
attainable nonzero local classes wherever none are specified.
Impose disjoint prime supports outside \(S\), and write \(z_i\)
for their individual norm products as in the proof of
Theorem~\ref{relative7}. Retain \(1<z_1<\cdots<z_m\).
The private primes prove independence and disjointness, and
inertia recovers the ordered list of quadratic fields exactly
as there. The same discriminant formula holds with the constant
\(C_0\) determined by these new data.

Put \(y_i=z_i^{2/r}\) and \(U=(X/C_0)^{2/(r2^{m-1})}\).
For each fixed product box in the \(y_i\) of fixed side ratios,
before ordering, the count of distinct tuples is
\((\Delta+o(1))\) times its volume as the smallest left endpoint
tends to infinity. Indeed the change of exponent replaces each
single archimedean factor \(c_i^{-1/2}\) by \(c_i^{-2/r}\).
The joint good fraction is positive at each prime outside \(S\)
since there are more projective directions than roots, and
is \(1-O_{r,m}((N\mathfrak p)^{-2})\) by simple lifting and
the pair condition. The individual tails and removal of repeated
classes are precisely those of Proposition~\ref{cone18},
while the common prime tails follow from Lemma~\ref{shared7}.
The lattice upper bounds are uniform on boxes of fixed ratios.
The ordered product sum in the proof of Theorem~\ref{relative7}
therefore gives
\(\Delta U(\log U)^{m-1}/(m!(m-1)!)\)
as the asymptotic count. For the additional joint distributions
on this family use \cite[Theorems A and B]{types8} with \(p=2\).
Their shared-divisor input is Lemma~\ref{shared7} and does not
use this theorem.

For each block choose its archimedean patch at the outset to
avoid the finitely many directions in Lemma~\ref{gram8} and the
point at infinity. This is possible since the nonzero local
classes impose open conditions and each forbidden direction has
empty interior. Thus no deletion from the sampled family is needed.
The degree is even, so \(G_i(u_i,v_i)\) and
\(G_i(u_i/v_i,1)\) have the same square class. The nonempty
private ramification sets give nonsplit fibres and distinct
independent characters. The lemma supplies the full Hom rank in
the negative space of each quadratic field, which identifies with
the rationalized Mordell--Weil group of the corresponding twist
by quadratic descent. In \(A(L)\otimes\Q\) these spaces and
\(A(K)\otimes\Q\) are independent by character orthogonality.
The generators whose quadratic fields lie in \(F\) contribute
to \(A(F)\otimes\Q\). Disjointness proves the torsion assertion.
The Frobenius statistics and the genus group laws
are those of the cited theorems on these patches.
\end{proof}

\begin{corollary}[Reciprocal sextics]\label{recip8}
Suppose an elliptic curve \(A/K\) has a rational point of order
two whose abscissa in a cubic model is not the midpoint of the
other two roots. In particular this holds for full rational
two-torsion, by choosing the point. In Theorem~\ref{hom8} one
can take the same sextic in every block and obtain gain at least
\(2m e_K\) over \(L\), with field count asymptotic to
\[
 c_* X^{1/(3\cdot2^{m-1})}(\log X)^{m-1},\qquad c_*>0 .
\]
Local prescriptions must be represented by that sextic.
\end{corollary}
\begin{proof}
Write \(Y^2=c_0\prod_{j=0}^2(x-b_j)\) with \(b_0\in K\) the
chosen root. Take
\[
 t=-\frac{b_1-b_0}{b_2-b_0},\qquad
 s=\frac{b_1-b_0}{1-t}=\frac{b_2-b_0}{1-t^{-1}} .
\]
Here \(t\ne0,\pm1\) by distinctness and the midpoint exclusion.
Interchanging \(b_1,b_2\) inverts \(t\) and fixes \(s\), so
\(s,t+t^{-1}\in K\). With \(x=b_0+s(X+1)\) and \(c=c_0s^3\)
the equation becomes
\[
 Y^2=c(X+t)(X+t^{-1})(X+1).
\]
Use the degree-six homogenization of the right side at \(X=z^2\).
It is separable and has a quadratic and a quartic factor over
\(K\). From the resulting curve \(y^2=c(z^2+t)(z^2+t^{-1})(z^2+1)\)
the maps
\[
 (z,y)\longmapsto(z^2,y),\qquad
 (z,y)\longmapsto(z^{-2},y/z^3)
\]
extend to morphisms to \(A\). They pull \(dX/Y\) back to
\(2z\,dz/y\) and \(-2\,dz/y\). Thus the induced maps from the
Jacobian are independent over \(\operatorname{End}_K(A)\).
Indeed a relation would give a linear dependence of these differentials,
since a nonzero endomorphism acts on the differential by a nonzero
scalar in characteristic zero. This gives \(h_i(A)\ge2e_K\).
In fact equality holds since the product map is an isogeny by
the same differential calculation in dimension two.
\end{proof}

The reciprocal model overlaps the two-section construction of
\cite{rs} and Section~\ref{sxgeneral}. The additional assertions
here concern the base field, the endomorphism multiplicity and
the joint distribution. They do not give pointwise independence
at all parameters as in the earlier congruence construction.

\begin{example}[Two different elliptic quotients]\label{pair8}
For pairwise distinct nonzero \(a,b,c\in K\) use
\[
 y^2=(z^2+a)(z^2+b)(z^2+c).
\]
The two quotients obtained by \((X,Y)=(z^2,y)\) and
\((X,V)=(z^2,zy)\) have equations
\[
 E_1:\ Y^2=(X+a)(X+b)(X+c),\qquad
 E_2:\ V^2=X(X+a)(X+b)(X+c).
\]
Use the smooth model of the second with origin \((0,0)\).
The pullbacks of \(dX/Y,dX/V\) are \(2z\,dz/y,2\,dz/y\).
Thus the Jacobian is isogenous over \(K\) to \(E_1\times E_2\).
Taking all blocks equal gives simultaneous twist ranks at least
\(\rk_{\Z}\operatorname{End}_K(E_j)\) per block on each \(E_j\),
and hence at least \(m\) new independent points on each over \(L\),
with the sextic asymptotic and joint laws above.
For \((a,b,c)=(1,2,3)\) the two \(j\)-invariants are \(1728\)
and \(35152/9\), by inversion in the second model and the Legendre
formula at parameters \(2,4/3\). The first curve has complex
multiplication and the second does not, since a CM invariant is an
algebraic integer. Thus they are not geometrically isogenous.
\end{example}

\section{Generic ranks and the role of the branch sets}\label{rigidproof9}
The identification of generic twist points by morphisms from a
double cover is classical, as recalled in Section~\ref{simproof8}.
We apply it over several different fields of coefficients to the
same character space. Our concern is which characters can contribute
at once.

\begin{lemma}[Rank from a single coordinate]\label{onecoord9}
Use the notation preceding Theorem~\ref{rigid9}, without an upper
bound on the branch sets. For \(i\in S(w)\), let \(C_{i,w}\) be
the smooth projective model over \(F_i\) of \(y^2=w(t_i)\), with
the remaining variables treated as coefficients. For every
abelian variety \(A/K\),
\[
 \rk A^{(w)}(F)=
 \rk_{\Z}\operatorname{Hom}_{F_i}(J(C_{i,w}),A).
\]
For \(A\) elliptic this rank is at most
\(e_K(|B_i(w)|-2)/2\).
\end{lemma}
\begin{proof}
There is a branch point, so the cover is geometrically connected.
The anti-invariant points of \(A(F(\sqrt w))\) correspond precisely
to maps \(f:C_{i,w}\to A\) over \(F_i\) carrying the involution
\(\iota\) to negation. A rational map extends since the source is
a smooth curve and the target proper. The induced map on degree-zero
divisor classes sends \([P-Q]\) to \(f(P)-f(Q)\). Its kernel
as a function of \(f\) consists of the constant anti-invariant
maps, killed by two. Conversely each homomorphism from the
Jacobian gives an anti-invariant map by composition with
\(P\mapsto[P-\iota P]\). The induced homomorphism is twice the
one we started with, since \(P+\iota P\) is a fibre and all fibres
are linearly equivalent. This proves the rank formula even when
the cover has no rational point.

For a purely transcendental field extension the endomorphism
ring of a constant abelian variety does not change. For example,
after embedding the ground field in \(\mathbb C\), spread a
homomorphism over a nonempty open of affine space. Its action
on integral first homology is locally constant on the connected
complex open and determines the homomorphism. Specializing at a
rational point of the open thus recovers the generic map.
This argument applies also to maps between two constant varieties.
For elliptic \(A\), each nonzero map onto \(A\) splits up to
isogeny over the field of definition. Indeed its dual composed
with polarizations gives a map back with nonzero composite on
\(A\), using a rational inverse polarization on the source.
This follows also by restricting an ample bundle to the elliptic
image of the dual map. Splitting off such factors repeatedly leaves
a factor with no map to \(A\). Thus the Hom rank is \(e_K\)
times the multiplicity of \(A\), bounded by \(e_K\) times the
genus. Riemann--Hurwitz gives the displayed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rigid9}]
A class having no support is constant modulo squares. Indeed a
nonconstant irreducible polynomial appearing to odd order in a
reduced fraction depends on some variable. By Gauss' lemma and
separability its roots in that coordinate have odd order.
Distinct such irreducibles involving that variable remain coprime
over the field of the other variables. Geometric independence thus
implies that every nonidentity class has nonempty support.

Replace the list by its product \(A_{\rm prod}\), since twisting by
inversion commutes with products. If \(w\) contributes, each
\(i\in S(w)\) has \(|B_i(w)|=4\), by Lemma~\ref{onecoord9} and
Riemann--Hurwitz, since a genus-zero curve supplies no nonzero
homomorphism. If distinct contributing classes \(w,w'\) share
a coordinate \(i\), they consequently branch at the same four
points. Their ratio is \(a\in F_i^\times\) modulo squares in
\(F_i(t_i)\), by factoring numerator and denominator in \(F_i[t_i]\).
It remains nonsquare over \(\bar K(t_j:j\ne i)\) by geometric
independence. The two elliptic Jacobians \(J,J'\) in this coordinate
are quadratic twists by \(a\), since the covering involution acts
by inversion on the Jacobian.

Put \(L=\bar K(t_j:j\ne i)\). Each Jacobian has a nonzero
map into \(A_{\rm prod}\) over \(L\). Choose \(\alpha:J\to A_{\rm prod}\) and
\(\beta:J'\to A_{\rm prod}\) of this kind. By duality and a polarization
there is a map \(\gamma:A_{\rm prod}\to J\) with
\(\gamma\alpha\ne0\). Over \(L(\sqrt a)\) the twisting isomorphism
\(\psi:J\to J'\) is negated by the nontrivial automorphism.
Consequently \(\beta\psi\gamma\) is a nonzero endomorphism
of \(A_{\rm prod}\) negated by that automorphism. This is impossible.
Indeed all geometric endomorphisms of a constant abelian variety
over an algebraically closed field are already defined over that
field. In the present case spread the map over a smooth connected
open of the double cover of affine space over \(\bar K\) defined
by \(a\), shrinking to clear denominators. The same homology
argument as above, now specializing at a \(\bar K\)-point, proves
the assertion. Endomorphisms have no additive torsion. This proves
disjointness, and any nonempty product of contributing classes
keeps an odd order at a coordinate belonging to exactly one
factor. Hence the classes are independent.

The usual rational character projectors split
\(A(F_W)\otimes\Q\) into the constant part and the twist spaces.
Here \(A(F)=A(K)\), since any map from the projective line to an
abelian variety is constant, applied one variable at a time.
For an elliptic target each contributing Jacobian in the chosen
coordinate is isogenous to the target, so its Hom rank equals
\(e_K\). This proves the formula. Equality when \(m=n\) forces
\(m\) disjoint singleton supports. The factorization argument at
the start of the proof gives a representative in \(K(t_i)\) for
each such class. The isogeny descends to \(K\) by the constant
Hom argument. Conversely every such basis gives the required
rank by Lemma~\ref{onecoord9}.
\end{proof}

\begin{corollary}[Sharp degree requirement for independent forms]\label{cost9a}
For the independent variables of Theorem~\ref{hom8}, the generic
rank gain over the compositum is exactly \(\sum_i h_i(A)\) for
any abelian target, with zero contribution from every product of
two or more generators. For elliptic \(A\), if the degrees are
allowed to differ and are denoted by \(r_i\), a generic gain
of at least \(2m e_K\) requires \(\sum_i r_i\ge6m\).
The bound is attained under the hypothesis of
Corollary~\ref{recip8}.
\end{corollary}
\begin{proof}
For a product, view it in one participating coordinate. Its
Jacobian becomes a constant Jacobian twisted by the product of
the other classes. This product stays nonsquare even after
extending the constants to \(\bar K\) by the separate branch
points. A nonzero Hom would give a nonzero map between constant
abelian varieties negated by the quadratic automorphism, excluded
by the same specialization argument. For a single generator use
Lemma~\ref{onecoord9}. The upper bound
\(e_K\sum_i(r_i-2)/2\) gives the assertion and the reciprocal
sextics attain equality by their two independent quotient maps.
\end{proof}

Thus for independent equal-degree forms in the counting theorem
the largest discriminant exponent compatible with this generic
double gain is \(1/(3\cdot2^{m-1})\). This conclusion concerns
the specific form count and the contribution of generic sections.
It gives no upper bound for the number of specializations with
additional points.

In particular, when \(e_K=1\), any specialization of the
\(m\)-variable quartic construction with gain at least \(2m\)
needs at least \(m\) independent directions modulo the specialized
generic points and constants, wherever the chosen basis sections
are defined. Indeed a specialization homomorphism cannot increase
the rank of their span. This is compatible with the obstruction
in Proposition~\ref{sparse6}, which concerns arithmetic ranks and
does not require the additional points to arise from sections.

\subsection{Shared factors and large rank in a fixed subfield}\label{gridproof10}
We build a fixed subfield using one parameter with many branch
points. Most of its new points lie in characters which are
products of generating characters. The remaining varying
generators use separate quartics.

\begin{lemma}[Simultaneous specialization of a factor set]\label{spec10}
Let \(B_0/K\) be finite Galois, \(D\subset K^\times/K^{\times2}\)
a finite-dimensional space whose multiquadratic field is disjoint
from \(B_0\). Let \(\mathcal P\) be a finite set of pairwise
coprime monic separable polynomials of positive degree over \(K\).
Suppose there are \(M\) distinct subsets \(I\subseteq\mathcal P\)
such that, for suitable representatives \(c_I\) of classes in \(D\),
\[
 c_I\prod_{f\in I}f(T)=y_I(T)^2 F(x_I(T)),
\]
where \(A\) has equation \(y^2=F(x)\) with \(F\) a separable
cubic, \(y_I\in K(T)^\times\) and \(x_I\in K(T)\) nonconstant.
Then some specialization \(T=t_0\in K\) gives a multiquadratic
field generated by the square roots of the classes in \(D\) and
the values of the factors, of degree \(2^{\dim D+|\mathcal P|}\),
disjoint from \(B_0\), with rank gain at least \(M e_K\).
\end{lemma}
\begin{proof}
Enlarge \(B_0\) temporarily by the radicals of \(D\) and splitting
fields of all polynomials. By Chebotarev select one distinct odd
prime of \(K\) splitting completely in this enlarged field for
each factor, avoiding bad reduction, denominators and pairwise
resultants. At that prime specialize to a simple root modulo the
prime but not to its unique lift modulo its square. Impose all
conditions simultaneously. Every product using a specialized
factor has odd valuation at a prime split in the enlarged field.
This gives independence over that field, hence the degree and
disjointness claimed over the original base. Exclude finitely
many poles and zeros. The given points have degree at most two
over \(K\), so Northcott leaves only finitely many parameter
values giving torsion, since all \(x_I\) are nonconstant. Each
point generates rank \(e_K\) under endomorphisms, since a nonzero
endomorphism is an isogeny. Their characters are distinct by
independence of the factors, so the contributions add.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{grid10}]
Enlarge \(B\) to a fixed finite Galois extension \(B_0/K\)
containing the torsion occurring in any multiquadratic extension.
To see finiteness choose two good primes of distinct residue
characteristics. Every residue degree in these extensions is
at most two, since the Galois group has exponent two. Reduction
injects torsion of order prime to the residue characteristic
into the curve over the quadratic residue extension. The two
bounds give a fixed exponent for all torsion. Choose a finite
set \(S\) of odd primes detecting every quadratic subfield of
\(B_0/K\), for instance one inert unramified prime per such
field. Consequently any span \(D\) of classes locally square
at every member of \(S\) gives a field disjoint from \(B_0\).
Indeed a nontrivial intersection would have a quadratic subfield.

Write \(d=[K:\Q]\). In this proof size of an element means
the maximum absolute value over its archimedean embeddings.
Integral elements of size at most \(N\) number \(O_K(N^d)\),
and a fixed nonempty congruence class supplies \(\gg N^d\)
such elements for large \(N\) by lattice counting. Fixed bounded
denominators do not change the upper bound.

First let \(F(x)=\prod_{j=1}^3(x-\alpha_j)\) split over \(K\).
Take integral translations \(a\) and nonzero integral dilations
\(s\), both of size at most \(N\), with \(s\) in a fixed
progression sufficiently close to one at \(S\). There are
\(\gg N^{2d}\) choices. Take \(D\) spanned by the \(s\), and
all distinct linear factors with roots \(a+s\alpha_j\).
There are \(O(N^d)\) generators altogether. The identity
\[
 s\prod_{j=1}^3 (T-a-s\alpha_j)
    =s^4 F((T-a)/s)
\]
gives the required subsets, with multiplicity at most six
since an ordered triple determines both \(a\) and \(s\).
This proves gain \(\gg e_K N^{2d}\) with \(O(N^d)\)
generators.

Now translate the nonsplit cubic to
\(F(x)=(x-\alpha)(x^2-\delta)\), \(\delta\) nonsquare.
For \(t\in K\) put
\[
 v_t=\frac{\alpha t+\delta}{t+\alpha},\qquad
 C_t=-(t+\alpha)(t^2-\delta).
\]
Omit \(t=-\alpha\). The change of coordinate preserving the
two conjugate roots gives
\[
 F\left(\frac{\delta-tz}{z-t}\right)
   =C_t\frac{(z-v_t)(z^2-\delta)}{(z-t)^3}.
\]
Thus with \(z=(T-a)/s\) the three factors
\[
 T-a-st,\qquad T-a-sv_t,\qquad (T-a)^2-\delta s^2
\]
have product times \(C_t\) equal to the displayed value of
\(F\) times the square of \(s^2(z-t)^2\).
We require \(C_t\) locally square at \(S\). This is possible
on fixed open sets since \(C_t/(-t)^3\) tends to one as
\(t\) tends locally to infinity. Choose \(-t\) a square
of sufficiently large absolute value at each such prime.

For clarity there are \(\gg H^{2d}\) distinct such \(t=u/v\)
with integral \(u,v\) of size at most \(H\). Take fixed
congruences realizing these local conditions with at least
one entry a unit at each prescribed prime. At infinity use
\(H/2<|\sigma(u)|,|\sigma(v)|<H\) at every embedding.
Sieve out common prime divisors. Each fixed finite sieve gives
positive density by lattice counting, uniformly bounded below
in the limit by convergence of the product of
\(1-(N\mathfrak p)^{-2}\) over the remaining primes.
For the tail, a nonzero element of \(\mathfrak p\) has size
at least \((N\mathfrak p)^{1/d}\) by its norm. Packing therefore
gives \(O_K(H^d/N\mathfrak p)\) choices for each nonzero entry
divisible by \(\mathfrak p\) when \(N\mathfrak p\le H^d\),
and none for larger norms. Summing the squared bound proves
the assertion for primitive pairs. Pairs representing the same
ratio differ by a unit of bounded size at every embedding,
so multiplicities are bounded.

Take \(H=\sqrt N\) and integral \(a,s\) of size at most \(N\),
\(s\ne0\). Choose \(\asymp N^d\) such ratios \(t\).
The quadratic factors number \(O(N^{2d})\). Both kinds of
linear roots have a numerator of size \(O(NH)\) and denominator
of size \(O(H)\) after clearing fixed denominators. Thus they
supply at most \(O((NH)^dH^d)=O(N^{2d})\) distinct factors.
The span of the \(C_t\) costs \(O(N^d)\) further generators.
All distinct monic factors are coprime since the quadratics
are irreducible. The two linear roots in each triple are distinct,
since \(t=v_t\) would imply \(t^2=\delta\). The quadratic
recovers \(a,s\) up to sign of \(s\), and choosing the first
linear factor then recovers \(t\). Hence the \(\gg N^{3d}\)
triples have multiplicity at most four. Lemma~\ref{spec10}
now gives gain \(\gg e_K N^{3d}\) with \(O(N^{2d})\) generators.

In the two cases choose \(N\) a sufficiently small constant
times \(b^{1/d}\) or \(b^{1/(2d)}\), respectively. Complete
the field to degree \(2^b\) by new independent quadratic classes
avoiding its compositum with \(B_0\), for example by odd
valuation at a new split prime at each stage. Call this fixed
field \(J\). Its rank gain is at least \(c_0 e_K b^\nu\)
for a fixed positive \(c_0\). Apply Theorem~\ref{relative7}
with \(m-b\) and avoidance field \(JB_0\). Also prescribe
trivial classes at primes ramified in \(J/K\). For each
varying field \(F'\) take \(L=JF'\). Disjointness gives the
degree, avoidance, unchanged torsion and independence of the
two rank contributions. Since ramification is disjoint the
absolute discriminant is a fixed positive constant times
\(|\operatorname{disc}F'|^{2^b}\), by the local discriminant
formula under unramified base change.

To preserve an asymptotic for distinct composita, use the
selected family from the proof of Theorem~\ref{relative7}.
Every nonidentity class of \(J\) can be detected by a fixed
additional odd prime, at which we prescribe all varying classes
trivial. In the square-class space of \(L\), the kernel of
restriction to these completions is exactly the space of \(F'\).
Thus \(L\) recovers \(F'\). The stated asymptotic follows by
the discriminant substitution. Finally choose \(b\) the ceiling
of \((2m/c_0)^{1/\nu}\), less than \(m\) for sufficiently
large \(m\).
\end{proof}

The fixed field is responsible for the superlinear contribution.
The constants are not uniform as \(m\) varies, and arbitrary
local conditions on all generators of the compositum are not
claimed. This argument uses rational two-torsion essentially
in arranging many characters from few distinct factors.

\subsection{Three prime ideals and a short vector}\label{smallproof10}
Use a monic cubic model \(y^2=f(x)\) with integral coefficients for \(A\), obtained by clearing denominators. Put \(F(u,v)=v^3 f(u/v)\). Write \(d=[K:\Q]\), and let \(\|(u,v)\|\) denote the largest absolute value of any archimedean conjugate of either entry. For an ideal \(\mathfrak a\) write \(N\mathfrak a\) for its absolute norm. For a square class its support is the set of finite primes at which its valuation is odd.

\begin{lemma}[Three prescribed prime divisors]\label{triple10}
For large \(Y\) there are \(\gg Y^2/\log Y\) distinct nontrivial classes of \(vF(u,v)\) for integral pairs of size \(O(Y^{1/d})\), each giving a nontorsion point on the corresponding twist, with support in primes of norm \(O(Y)\). For every fixed \(0<\delta<1/10\) there are \(\gg_\delta Y^{2-\delta}/\log Y\) such classes with support in primes of norm \(O(Y^{1+\delta})\) and trivial image at each of any fixed finite list of places.
\end{lemma}
\begin{proof}
For both conclusions choose \(\delta=0\) or the specified positive value and set \(D=Y^{2-\delta}\). Use ordered triples of distinct primes \(\mathfrak p_i\) of norms \(q_i\) splitting completely in the splitting field of \(f\), avoiding the fixed places and bad reduction. Require
\[
 Y^{0.61}< q_1\le Y^{0.62},\qquad
 Y^{0.64}< q_2\le Y^{0.65},\qquad
 D/(q_1q_2)< q_3\le 2D/(q_1q_2).
\]
In particular all norms lie between \(Y^{0.60}\) and \(Y^{0.80}\) for large \(Y\). By the prime ideal theorem for Chebotarev sets the last interval supplies \(\gg D/(q_1q_2\log Y)\) primes after deletion of the first two. The reciprocal prime sums over both initial ranges tend to positive constants by partial summation. Hence there are \(\gg D/\log Y\) triples. Assign the three geometric roots of \(f\) in some fixed order to the indices \(1,2,3\), reducing each at a chosen place above \(\mathfrak p_i\) to obtain \(r_i\). In particular a root in \(K\) is assigned at most once, and its reductions differ from those of all other roots. Impose the linear conditions
\[
 u\equiv r_i v\pmod{\mathfrak p_i}\qquad(1\le i\le3).
\]
They cut out a lattice of index \(q_1q_2q_3\) in \(\mathcal O_K^2\). For \(\delta=0\), Minkowski's theorem gives a nonzero pair of size \(O(Y^{1/d})\) for each triple.

We record two elementary exclusions that apply to every nonzero pair of this size satisfying the conditions. If \(v=0\), then the product of all three prime ideals divides \(u\), contradicting the norm bound \(O(Y)\). If \(F(u,v)=0\), the ratio \(u/v\) is a rational root over \(K\), and the two primes assigned to other roots divide \(v\). Their product already has norm \(>Y^{1.20}\), a contradiction. If both entries are divisible by one \(\mathfrak p_i\), then
\[
 |N_{K/\Q} F(u,v)|\ge q_i^2 q_1q_2q_3>Y^{3.20-\delta},
\]
because the cubic is homogeneous. This contradicts the upper bound \(O(Y^3)\). In particular all three primes are prime to \(v\).

For \(\delta>0\) we arrange the additional local conditions. Take \(0<\eta<\delta/(2d(2d-1))\). Discard lattices with a nonzero vector of size below \(D^{1/(2d)}Y^{-\eta}\). There are at most \(O(D Y^{-2d\eta})\) discarded triples. Indeed there are at most this many vectors in the ambient lattice, and the exclusions just proved make \(F(u,v)\ne0\). Each such value admits only boundedly many ordered triples of divisors in these norm ranges by its norm bound. This cost is \(o(D/\log Y)\). On all remaining lattices the product estimate of Minkowski's second theorem bounds the last minimum by
\[
 O(D^{1/(2d)}Y^{(2d-1)\eta})=o(Y^{1/d}).
\]
Consequently the covering radius is \(o(Y^{1/d})\), by a parallelepiped on independent short vectors. The same holds on multiplying a lattice by any fixed positive rational integer. At each prescribed finite place take \((u,v)\) close to \((1,v_0)\) for a nonzero, sufficiently small local square \(v_0\). Then \(F(1,v_0)\) is close enough to one to be a square, also above two. The resulting congruences have a simultaneous solution in the lattice by the Chinese remainder theorem. The coset of a fixed integer multiple of the lattice through this solution still obeys all the conditions. At every real place choose an open box with \(vF(u,v)>0\), away from zero, and take any bounded nonempty open box away from zero at the complex places. Dilate their product by \(Y^{1/d}\). The covering radius bound gives a point of the coset in this region. This supplies the required local choices.

We must still guarantee survival modulo squares. Choose one of the above pairs for each retained triple. The number of triples for which \(\mathfrak p_i^2\mid F(u,v)\) for some assigned prime is negligible. To prove this, for fixed \(\mathfrak p_i\) the simple root lifts uniquely and the pairs in question belong to a lattice of index \(q_i^2\), since \(v\) is a local unit. There are \(O(1+Y^2/q_i^2)\) projective directions of such pairs. If there are two \(K\)-independent pairs, multiplying them by an integral basis of \(K\) yields \(2d\) independent vectors of size \(O(Y^{1/d})\). The lattice has covering radius of this order and its nearest-point cells bound the number of points by the volume of an enlarged box divided by the covolume. Otherwise there is only one direction. For one direction, at every assigned prime both entries are not simultaneously divisible. A prime dividing the cubic at such a primitive local representative is intrinsic to the direction. Indeed any other integral representative only adds a nonnegative valuation from the common scaling at that prime. All candidates therefore divide the nonzero value at any one fixed integral representative of this direction of the stated size. There are boundedly many triples per direction. Summation over \(Y^{0.60}<q_i\le Y^{0.80}\) gives
\[
 O(Y^{0.80}+Y^{2-0.60})=o(D/\log Y).
\]
For the remaining triples all three valuations of \(vF(u,v)\) are one. Every other prime dividing \(F(u,v)\) has norm at most \(O(Y^3/D)\), and those dividing \(v\) have norm \(O(Y)\). Since the total norm is \(O(Y^4)\), a square class can account for only boundedly many triples of primes in the indicated ranges, by looking at its odd valuations. This yields the two asserted cardinalities. The point at abscissa \(u/v\) lies over the corresponding quadratic extension because \(f(u/v)=vF(u,v)/v^4\), and changes sign under its involution. Torsion points of bounded degree are finite by Northcott, so omitting their classes has bounded cost.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{allrank10}]
Let \(B_0\) be the Galois field used in the proof of Theorem~\ref{grid10}, enlarged by the ordinary Hilbert class field of \(K\), and let \(D_0\) be its space of quadratic classes. For \(Z\ge3\), the space of classes supported at primes of norm at most \(Z\) has dimension \(O_K(Z/\log Z)\). Mapping to valuation parities gives at most the number of these primes, and the kernel is an extension of \(\operatorname{Cl}(K)[2]\) by the units modulo squares. This proves the claim by the prime ideal theorem.

Take \(Y=\lambda b\log b\) in the first case, or \(Y=(\lambda b\log b)^{1/(1+\delta)}\) in the second. A sufficiently small fixed \(\lambda>0\) makes the span \(W\) of the classes in Lemma~\ref{triple10} of dimension at most \(b\). We need a subspace avoiding \(D_0\) while retaining many of the exhibited classes. Put \(D_1=W\cap D_0\). Choose a complement uniformly by taking the graph of a uniform linear map from one fixed complement to \(D_1\). Each exhibited class outside \(D_1\) lies in the graph with probability \(2^{-\dim D_1}\), since its projection is nonzero. At most \(2^{\dim D_0}\) classes are lost before this sampling, and the probability is bounded below by a fixed positive constant. Some complement therefore contains a fixed positive fraction. The corresponding quadratic points contribute in independent character spaces, each contributing at least \(e_K\) as in Lemma~\ref{spec10}. In the first case this gives the asserted order \(b^2\log b\). In the second take \(\delta\) sufficiently small that \((2-\delta)/(1+\delta)>2-\epsilon\).

Complete the chosen subspace to dimension \(b\) by adjoining independent quadratic classes, each with odd valuation at a fresh prime splitting completely in the compositum so far with \(B_0\). Weak approximation allows trivial classes at all prescribed places. The resulting field \(J\) remains disjoint from \(B_0\) and hence has no nontrivial subextension unramified at finite places and split at real places. Its finite and real inertia groups together span its group. In the local version we include the real places and those above two in the prescriptions. The field then has spanning finite inertia and tame ramification.

Put \(w=m-b\). Apply the intrinsic Theorem D of \cite{types8} with group \(\F_2^w\), spanning inertia, and all \(2^w-1\) possible lines in a fixed ordering. Allow every Frobenius class on every line. Exclude the finite ramification of \(JB_0/K\), the prescribed places and all other required exceptional primes. The varying field \(F'/K\) is unramified at these primes and split at real places. If local splitting is required at additional finite places, impose it as described below. Without those extra conditions, the theorem gives exponent \(1/2^{w-1}\) and logarithmic exponent \(2^w-2\). The intersection with \(JB_0\) is everywhere unramified and split at real places, hence trivial by spanning inertia. Thus \(JF'\) is disjoint from \(B_0\) over \(K\), so it preserves torsion. Its inertia at primes of \(J\) and at infinity spans exactly the \(J\)-factor. Taking the fixed field of that subgroup recovers \(F'\). Finally, writing \(\mathfrak d\) for the relative discriminant ideal, we have
\[
 |\operatorname{disc}(JF')|
   =(N\mathfrak d_{J/K})^{2^w}
     |\operatorname{disc} F'|^{2^b}.
\]
Indeed at each prime one of the two fields is unramified and the discriminant commutes with unramified base change, including products of local fields. This gives the count stated in the theorem.

Here are the changes when splitting at a finite set \(S_1\) is also required of \(F'\). In the idele quotient in the proof of Theorem D of \cite{types8}, kill the full local multiplicative groups at \(S_1\). The class group becomes \(C'=\operatorname{Cl}(K)/\langle[v]:v\in S_1\rangle\) and global units become \(S_1\)-units. The valuation argument now uses only places outside \(S_1\), so the new virtual space consists of classes of even valuation outside \(S_1\). Its quotient by \(S_1\)-units modulo squares is \(C'[2]\), by taking the square root of the ideal away from \(S_1\). Enlarge the auxiliary Galois extension by the square roots of this finite space. The character sum and Lemma 9.1 of that paper apply unchanged, since the color conditions are still unrestricted and a nontrivial square class is detected by some conjugacy class. The extension count per matrix uses \(|C'[2]|^w\). The positive term survives, with the same exponents and a possibly different positive constant. Spanning inertia still excludes every unramified subextension. This proves the local version. For the double gain in the first assertion take \(b\) a sufficiently large fixed multiple of \(\sqrt{m/\log m}\), rounded up.
\end{proof}

\begin{corollary}[Rank with exactly specified ramification count]\label{rankfix10}
In both versions of Theorem~\ref{allrank10} one may choose \(J\) with number \(n_0\) of ramified finite primes bounded by \(b+C\), for a constant \(C\) independent of \(m,b\). For \(m>b\) and every fixed \(n\ge n_0+m-b\), in particular for every \(n\ge m+C\), there is a family with exactly \(n\) ramified finite primes and the respective rank bound, disjointness and torsion preservation. Its count through absolute discriminant \(X\) is asymptotic to
\[
 c' X^{1/2^{m-1}}(\log\log X)^{n-n_0-1}/\log X,\qquad c'>0.
\]
In the first version \(J\) can ramify above two and at infinity. In the second the family is split at real places and unramified above two. Further specified finite places splitting in \(J\) are required only to be unramified in the compositum.
\end{corollary}
\begin{proof}
In the preceding construction let \(S_2\) consist of all primes through the support bound, including the dyadic primes, and put \(r_2=|S_2|\). Choose \(\lambda\) small enough that the entire space of classes supported there has dimension at most \(b\) for all sufficiently large \(b\). Its dimension is at least \(r_2-\dim_{\F_2}\operatorname{Cl}(K)[2]\). Indeed a parity vector on \(S_2\) can be realized precisely when the class of its product ideal lies in \(2\operatorname{Cl}(K)\), by multiplying by the square of a fractional ideal. The local square conditions in the second version cost a bounded dimension, since the local square-class groups are finite at the fixed places. Extend the selected complement within this space subject to disjointness from \(D_0\), by completing its image to a basis modulo the intersection with \(D_0\) and lifting the extra vectors. Its new dimension \(r'\) is at least \(r_2-C\), with
\[
 C=\dim_{\F_2}\operatorname{Cl}(K)[2]+\dim_{\F_2}D_0+
       \sum_{v\ {\rm prescribed}}\dim_{\F_2}K_v^\times/K_v^{\times2},
\]
the last sum being zero in the first version.

For each of the remaining \(b-r'\) generators choose a fresh prime outside \(S_2\) splitting in the compositum so far with \(B_0\) and a fixed ray class field. In the modulus include the real places and sufficiently high powers of all prescribed finite primes and all primes over two. By ray class reciprocity \cite{rayrank10} and Chebotarev we can thus choose a totally positive generator of the prime ideal congruent to one sufficiently closely at those finite places to be a local square. Its quadratic field ramifies at exactly the new prime. Independence over the preceding compositum follows by valuation. Hence \(n_0\le r_2+b-r'\le b+C\).

Take \(F'/K\) in \cite[Theorem B]{ixrank10} of degree \(2^{m-b}\), with spanning inertia and exactly \(n-n_0\) ramified primes, excluding the finite ramification of \(JB_0\), the prescribed finite places and the primes over two. Apply the same disjointness, recovery and discriminant calculation. The power of the logarithm of the logarithm comes from the number of \emph{new} primes. In the tame version the full evaluation kernel of \(JF'\) is the intersection of the fixed kernel for \(J\) with that for \(F'\), since the two sets of ramified primes are disjoint. In the limit the latter kernel is the kernel of the uniform linear map in \cite[Theorem B and its proof]{ixrank10}. Restricting this map to the fixed kernel preserves uniformity. This is consistent with the full new inertia stratum of \cite[Theorem C]{ixrank10} even though that stratum can also include fields with additional inertia components at the old primes.
\end{proof}

\subsection{Short directions with prescribed local behaviour}\label{avoidproof11}
In Lemma~\ref{triple10} the loss in the exponent comes from bounding all unusually short vectors by the volume of a box. We sieve the cofactor of the three primes and keep its actual archimedean size. Summing over all dyadic sizes without that restriction would lose a logarithm.

Keep \(F(u,v)=v^3f(u/v)\) with \(f\) monic integral separable cubic. Put \(d=[K:\Q]\), let \(k_0\) count the irreducible factors over \(K\), and write \(\rho(\mathfrak a)\) for the number of roots of \(f\) modulo the integral ideal \(\mathfrak a\), with \(\rho((1))=1\). Call a prime good here if its norm exceeds six and it does not divide the discriminant. Define
\[
 g(\mathfrak p)=\frac{\rho(\mathfrak p)(N\mathfrak p-1)}{(N\mathfrak p)^2}
 \quad(\mathfrak p\text{ good}),\qquad
 J_1(\mathfrak a)=\prod_{\substack{\mathfrak p\mid\mathfrak a\\ \mathfrak p\text{ good}}}
 (1-g(\mathfrak p))^{-1}.
\]
\begin{lemma}[Cofactor estimate]\label{cofac11}
For \(x\ge1\) we have
\[
 \sum_{N\mathfrak a\le x}\rho(\mathfrak a)J_1(\mathfrak a)
 \ll_{K,f} x(\log(2x))^{k_0-1}.
\]
\end{lemma}
\begin{proof}
At good primes all roots lift uniquely. At a fixed bad prime an integral Bezout identity for \(f,f'\) with constant right side of valuation \(e\) bounds the derivative valuation by \(e\) at roots modulo powers of exponent \(j>e\). For \(j>2e\) Hensel's lemma places each approximate root within precision \(j-e\) of one of at most three actual local roots, giving at most \(3(N\mathfrak p)^e\) residues. Thus \(a=\rho J_1\) is multiplicative and bounded on prime powers. The mean number of roots on the Galois group is \(k_0\) by counting orbits. Mertens' theorem for Chebotarev sets \cite{mert11} and \(a(\mathfrak p)=\rho(\mathfrak p)+O(1/N\mathfrak p)\) give
\[
 \sum_{N\mathfrak b\le x}\frac{a(\mathfrak b)}{N\mathfrak b}
 \le \prod_{N\mathfrak p\le x}
 \left(1+\sum_{j\ge1}\frac{a(\mathfrak p^j)}{(N\mathfrak p)^j}\right)
 \ll(\log(2x))^{k_0}.
\]
In the sum weighted by \(\log N\mathfrak a\), separate one exact prime power \(\mathfrak p^j\) and weight it by \(j\log N\mathfrak p\). For each complementary \(\mathfrak b\) the sum of these weights times \(a(\mathfrak p^j)\) is \(O(x/N\mathfrak b)\) by the prime ideal upper bound, since powers \(j\ge2\) cost \(O(\sqrt t\log^2(2t))\) through \(t=x/N\mathfrak b\). Thus the weighted sum is \(O(x(\log(2x))^{k_0})\). Divide by \(\tfrac12\log x\) above \(\sqrt x\) and bound the shorter part by \(\sqrt x\) times the reciprocal sum. Enlargement of the constant covers bounded \(x\).
\end{proof}

\begin{lemma}[Control of the shortest vector]\label{thin11}
Use the triples and congruence lattices of Lemma~\ref{triple10} at \(\delta=0\). For each fixed \(0<\xi\le1\) the number of triples with a nonzero vector of size at most \((\xi Y)^{1/d}\) is
\[
 \ll_{K,f}\xi^2Y^2/\log Y+o_{\xi,K,f}(Y^2/\log Y).
\]
\end{lemma}
\begin{proof}
Put \(H=\xi Y\). For each offending triple choose a short vector. We may require its content ideal \(\mathfrak g=(u,v)\) to be in a fixed finite list, increasing its size bound to \(C_KH^{1/d}\). Indeed if the original content is \(\mathfrak c\), Minkowski's theorem gives a nonzero multiplier in \(\mathfrak c^{-1}\) with every conjugate bounded by \(C_K(N\mathfrak c)^{-1/d}\). The new integral content has bounded norm. The multiplier is a unit at each assigned prime for large \(Y\), since the original vector was primitive there by the exclusions in Lemma~\ref{triple10}. All three assigned valuations of \(F\) are one except for \(O_{K,f}(Y^{1.40})\) triples by the direction count in that proof, applied with the enlarged fixed box. Discard these exceptional triples. Define
\[
 \mathfrak a=\frac{(F(u,v))}{\mathfrak g^3\mathfrak p_1\mathfrak p_2\mathfrak p_3},
 \qquad X_0=H^3/Y^2 .
\]
This integral ideal is coprime to the three assigned primes and \(N\mathfrak a\le C X_0\). Every pair accounts for boundedly many triples, since the three norms are large powers of \(Y\).

\smallskip\noindent\emph{Lattice shape.}
After division by a local generator of \(\mathfrak g\) at primes of \(\mathfrak a\), the second entry is a unit there by monicity and primitivity. There is a root \(r_{\mathfrak a}\bmod\mathfrak a\) with
\[
 (u,v)\in\Lambda=\{(x,y)\in\mathfrak g\times\mathfrak g:x-r_{\mathfrak a}y\in\mathfrak a\mathfrak g\}.
\]
Its covolume in real dimension \(2d\) is \(c_K(N\mathfrak g)^2 N\mathfrak a\). Only retain root lattices containing at least one witnessing pair. The next bound uses this pair to handle rational linear factors.

Let \(\lambda_1,\ldots,\lambda_{2d}\) be the successive minima for the conjugate box. If a shortest nonzero \((x,y)\) has \(F(x,y)\ne0\), divisibility gives \(\lambda_1^d\gg (N\mathfrak a)^{1/3}\). Otherwise \(x=\alpha y\) for an integral root \(\alpha\in K\). Taking a determinant gives \(\mathfrak a\mid (y(u-\alpha v))\). The root \(\alpha\) occupies exactly one of the three distinct geometric root positions by construction. The nonzero \(u-\alpha v\) is divisible by its assigned prime of norm \(>Y^{0.60}\), coprime to \(\mathfrak a\). Thus
\(N\mathfrak a\ll\lambda_1^d H/Y^{0.60}\).
Among the first \(d+1\) independent vectors two are independent over \(K\). Multiplying these by a fixed integral basis gives \(\lambda_{2d}\ll\lambda_{d+1}\). Minkowski's second theorem implies
\[
 \lambda_{2d}^{d}\ll N\mathfrak a/\lambda_1^d
 \ll\max\{(N\mathfrak a)^{2/3},H/Y^{0.60}\}\ll Y^{2/3}.
\]
A sublattice obtained by imposing homogeneous congruences modulo \(\mathfrak e\) contains \(N\mathfrak e\) times \(\Lambda\). Its covering radius is \(O((N\mathfrak e)Y^{2/(3d)})\), using a parallelepiped on independent vectors at the last minimum.

\smallskip\noindent\emph{The archimedean saving.}
In real coordinates scaled by \(H^{1/d}\), write \(P\) for the polynomial giving the product of the conjugates of \(F\). Complex conjugate pairs contribute squared absolute values. It has degree \(3d\) and leading coefficient one in the direction adding the same real variable to the first entry at every embedding. On a fixed bounded box the measure of \(|P|\le t\) is \(O(t^{1/(3d)})\) for \(0<t\le1\). On each parallel line a point must be within \(t^{1/(3d)}\) of one of the complex roots in that variable. Integrating proves the bound.

Let \(\theta=1/(1000d)\), \(Z=Y^\theta\). In a dyadic interval \(x/2<N\mathfrak a\le x\) every witness has \(|P|\le C_1x/X_0\) in scaled coordinates. If \(x<X_0Y^{-\theta}\), surround each point by its nearest-point cell in \(\Lambda\). The scaled diameter is \(O_\xi(Y^{-1/(3d)})\), so the cells lie in \(|P|\ll Y^{-\theta}\) on a fixed larger box by Lipschitz continuity. Their total count per root is
\[
 \ll H^2Y^{-\theta/(3d)}/N\mathfrak a .
\]
Summation using Lemma~\ref{cofac11} is negligible even after \(O(\log Y)\) intervals.

For larger \(x\) take a nonnegative Lipschitz majorant equal to one on the witness region, supported on a fixed enlarged box with \(|P|\le 2C_1x/X_0\). Use a fixed box cutoff times a piecewise linear cutoff in \(|P|\). Its integral \(I_x\) is \(O((x/X_0)^{1/(3d)})\) and its Lipschitz constant is \(O(Y^\theta)\). For any extra congruences of the above kind with \(N\mathfrak e\le Z^2\), the majorant summed over the resulting lattice of index \(i\) in \(\Lambda\) equals
\[
 \frac{H^2}{i\,\operatorname{covol}(\Lambda)}
 \left(I_x+O_\xi(Y^{-1/(3d)+3\theta})\right).
\]
Indeed integrate over its scaled nearest-point cells, using the diameter estimate and a fixed enlarged support. Use the same measure for the integral and covolume.

\smallskip\noindent\emph{Upper bound sieve.}
For good primes \(\mathfrak p\) of norm at most \(Z\), coprime to \(\mathfrak a\mathfrak g\), omit the event that the second coordinate is a unit and the ratio reduces to a root. Witnesses avoid every event, since the quotient by \(\mathfrak a\mathfrak g^3\) has only the three large prime factors. Leave out primes with \(\rho=0\). By the Chinese remainder theorem the local proportion is \(g(\mathfrak p)\). Intersections for squarefree \(\mathfrak e\) have multiplicative proportion \(g(\mathfrak e)\). For the error, each event is the sum over the roots of the line indicator minus the origin indicator for each root. Thus there are at most \(6^{\omega(\mathfrak e)}\) terms in absolute multiplicity, where \(\omega\) counts distinct prime ideal factors.

For completeness use Selberg's square majorant with squarefree products \(\mathfrak d\) of sieve primes having \(N\mathfrak d\le Z\), including the unit ideal. Put \(h(\mathfrak p)=g(\mathfrak p)/(1-g(\mathfrak p))\), extend multiplicatively on squarefree products, and set \(G_Z=\sum_{\mathfrak d}h(\mathfrak d)\). Write \(\mu\) for the ideal M\"obius function. Choose weights by
\[
 y_{\mathfrak l}=\sum_{\mathfrak l\mid\mathfrak d}\lambda_{\mathfrak d}g(\mathfrak d)
 =\mu(\mathfrak l)h(\mathfrak l)/G_Z .
\]
Inversion gives \(\lambda_{(1)}=1\) and \(|\lambda_{\mathfrak d}|\le h(\mathfrak d)/g(\mathfrak d)\le N\mathfrak d\). Squaring the sum of weights over products of occurring events majorizes the survivor indicator. The main quadratic form is
\[
 \sum_{\mathfrak d,\mathfrak e}\lambda_{\mathfrak d}\lambda_{\mathfrak e}
 g(\operatorname{lcm}(\mathfrak d,\mathfrak e))
 =\sum_{\mathfrak l} y_{\mathfrak l}^2/h(\mathfrak l)=1/G_Z ,
\]
by expanding the reciprocal of \(g\) of the gcd. There are \(O_K(Z^2)\) pairs of weights. Their products cost at most \(Z^2\), and the intersection multiplicity is at most \(Z^2\) since the prime norms exceed six. The combined error per root is \(O_\xi((H^2/N\mathfrak a)Y^{-1/(3d)+9\theta})\).

To bound \(G_Z\) below restrict first to the Euler product for primes of norm at most \(Z^\gamma\), with \(\gamma>0\) fixed and small. Under its normalized weights the mean logarithmic norm of the product selected is
\(\sum g(\mathfrak p)\log N\mathfrak p\ll\gamma\log Z+O(1)\).
For small enough \(\gamma\) at least half its mass has norm at most \(Z\), by Markov's inequality. Mertens' theorem as above, with factors at \(\mathfrak a\mathfrak g\) removed, gives
\(G_Z\gg(\log Y)^{k_0}/J_1(\mathfrak a)\).
By Lemma~\ref{cofac11} the main bound in each large dyadic interval is therefore
\[
 \ll H^2 (x/X_0)^{1/(3d)}/\log Y.
\]
The sum of these powers is bounded independently of \(\xi\). The errors summed over roots and ideals are \(o_\xi(Y^2/\log Y)\), since only fixed powers of \(\log Y\) are lost. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fresh11}]
At each prescribed finite place \(\mathfrak q\) choose a nonempty congruence box in \(\mathcal O_{K_{\mathfrak q}}^2\) on which \(vF(u,v)\) is a nonzero square as in Lemma~\ref{triple10}. At archimedean places take bounded open boxes disjoint from the zero set with \(vF(u,v)>0\) at real places. Choose \(\xi>0\) so small that Lemma~\ref{thin11} removes less than half of the \(\gg Y^2/\log Y\) triples, fixing the implied lower constant first. Minkowski's second theorem now bounds the last minimum of every retained triple lattice by
\[
 O_{K,\xi}\big(Y^2/Y^{(2d-1)/d}\big)=O_{K,\xi}(Y^{1/d}).
\]
The same estimate holds for a fixed integer multiple of each lattice. Choose the simultaneous prescribed residue coset as in Lemma~\ref{triple10}. Dilate the archimedean boxes by \(C Y^{1/d}\) with \(C\) large enough to contain a ball of radius exceeding the covering radius. The dilation is common and positive. In particular the real signs are preserved. The resulting pair has size \(O(Y^{1/d})\), with constants independent of \(Y\). The exclusions, the estimate \(O(Y^{1.40})\) for repeated valuations, the bounded multiplicity per class and the torsion exclusion in Lemma~\ref{triple10} still apply with this enlarged constant. Thus each curve supplies \(\gg Y^2/\log Y\) distinct contributing classes supported at norms \(O(Y)\), locally trivial on the prescribed splitting set. Each has an odd valuation at a prime of norm \(>Y^{0.60}\).

Take the joint auxiliary field \(B_0\) of Theorem~\ref{allrank10}, including the ordinary Hilbert class field and all torsion points occurring over multiquadratic extensions of the base for each curve, a finite set by the two reductions in the proof of Theorem~\ref{grid10}. Add finitely many detecting places to \(S\), one inert unramified prime for each quadratic subfield of \(B_0\), and all real and dyadic places. This fixed modification makes every locally trivial class space disjoint from the quadratic space \(D_0\) of \(B_0\). Put \(Y=\lambda b\log b\). For small fixed \(\lambda\) the span of the union has dimension at most \(b/2\), by the support bound. Complete to \(b\) as in Theorem~\ref{allrank10}, and apply its counting argument. For the exact prime count, after selecting these classes impose only the originally required local conditions in completing their span modulo \(D_0\) as in Corollary~\ref{rankfix10}. In particular the auxiliary detecting places need not increase its constant. In its expression for \(C\), take the joint \(D_0\) and include all real and dyadic places in the local cost. At the additional finite places in \(S\) the fixed-count compositum is only required to be unramified. This proves the two counting assertions.

For the tower, suppose a field with character space \(U\) has already been chosen, maintaining triviality at the enlarged set. Choose \(b\) so large that \(\dim U<b/4\) and every prime in the finite support of \(U\) has norm below \(Y^{0.60}\). Form the preceding span together with \(U\) and complete to a space \(W\) of dimension \(b\) satisfying all the splitting conditions. For any curve let \(D\) be the set of its freshly obtained distinct classes, \(M=|D|\gg b^2\log b\). Every member projects nontrivially to \(W/U\). To control collisions in this projection, for a fixed projected value the three assigned primes must all belong to the same outside support, since no such prime occurs in \(U\). That support, restricted to norms \(>Y^{0.60}\), has bounded cardinality by the norm bound \(O(Y^4)\) for any representative produced by the construction. For large \(Y\) this support has at most six primes, since \(7\cdot 0.60>4\), so at most \(6\cdot5\cdot4=120\) ordered triples can be drawn from it. We selected just one pair per triple. Thus the multiplicity is bounded independently of \(U\) and \(b\). Retain one class per projected value for each curve, still leaving \(M'\gg b^2\log b\) for each.

Let \(c>0\) be a common lower constant for the retained cardinalities \(M'\ge cb^2\log b\) and let \(n_A\) be the number of curves. Fix \(0<\kappa<c/(32n_A)\) and put \(s=\lfloor\log_2(\kappa b^2\log b)\rfloor\). Choose a uniform linear map \(W/U\to G=\mathbb F_2^s\). Distinct nonzero arguments are pairwise independent under evaluation. For each curve the count in a given fiber has mean \(M'/2^s\) and variance at most its mean. Call a value bad if at least one curve has less than half its own mean there. By Chebyshev's inequality the expected fraction of bad values is at most \(4n_A\kappa/c<1/8\). Fix a map with at most that fraction bad, and write \(\chi\) for their indicator. In particular the map is onto since its image contains more than half of \(G\).

For a subspace \(H\le G\) write \(\chi_H(x)=\sum_{u\in H} \chi(x+u)\) and \(\Phi(H)=|G|^{-1}\sum_{x\in G}4^{\chi_H(x)}\). Initially \(\Phi(0)\le11/8\). While \(H\ne G\), average
\[
 |G|^{-1}\sum_{x\in G}4^{\chi_H(x)+\chi_H(x+a)}
\]
over uniform \(a\in G\). The result is \(\Phi(H)^2\), and for each \(a\in H\) the expression is at least this by the mean square inequality. Hence some \(a\notin H\) gives \(\Phi(H+\langle a\rangle)\le\Phi(H)^2\). After \(k=\lceil\log_2(4s)\rceil\) steps, possible for large \(b\), the resulting \(H\) of dimension \(k\) satisfies
\[
 \#\{x:\chi_H(x)\ge 2^{k-1}\}
 \le 2^s(11/16)^{2^k}<1 .
\]
Every coset of \(H\) consequently has more than half its values good. For every curve its preimage contains at least \(M'/2^{s-k+2}\) retained arguments. Since \(s-k=2\log_2 b+O(1)\), choose a fixed integer \(C_{\rm pr}\ge0\) with \(r=\lfloor2\log_2 b\rfloor-C_{\rm pr}\le s-k\) eventually. Composing with the quotient and any surjection \(G/H\to\mathbb F_2^r\) preserves the bound \(M'/2^{r+2}\) in every fiber.

Take the preimage of its kernel in \(W\) at level \(b-r\), and lift a complete flag of the target for the last \(r\) levels. Complete the flag between \(U\) and that preimage. Half the target values lie outside the penultimate hyperplane. Their contributing classes supply the last-step bound by independence of character spaces and the endomorphism argument of Lemma~\ref{spec10}. Decreasing \(c_*\) once makes both assertions simultaneous. Iterating constructs the claimed tower.
\end{proof}

\subsection{A new prime at every step}\label{stepsproof12}
The ordering of primes lets us reserve more primes for the cubic when the new prime has to divide the denominator. Write \(g\) for the largest degree of an irreducible factor of the monic integral cubic \(f\) in Section~\ref{smallproof10}. Write \(L_i=u-\alpha_i v\) for the linear factors of \(F\), using \(L\) when there is only one, and \(G\) for the irreducible nonlinear factor if present. These are integral by monicity and normality.

Use the enlarged splitting set of Theorem~\ref{fresh11}, including also the bad primes of the cubic. For \(g>1\) call a prime outside this set of the first kind when \(G(t,1)\) has a residual root, and of the second kind otherwise. For \(g=1\) use a single kind. For large real \(T\) put
\[
 \delta=12\log\log T/\log T,\qquad
 \alpha=\begin{cases}
 1&g=1,\\
 1/2+\delta&g=2,\\
 1/2-\delta&g=3.
 \end{cases}
\]
Give a prime of norm \(P\) parameter \(T=P\) if \(g=1\) or it is of the first kind. Otherwise give it parameter \(T\) determined by \(P=T^\alpha\), using eventual strict increase of \(T^{1/2}(\log T)^{\pm12}\). Order by increasing parameter, with arbitrary tie breaking and finite initial exceptions placed first. Thus all eligible primes of norm below \(T^\alpha\) and all first-kind primes of norm below \(T\) precede the prime under consideration. We may take \(\delta<1/200\).

\begin{lemma}[A prescribed last prime]\label{prime12}
For every sufficiently late prime \(\mathfrak p\) there are
\[
 \gg T^{\gamma_g}(\log T)^{-124},\qquad
 (\gamma_1,\gamma_2,\gamma_3)=(3,1,1/2),
\]
distinct contributing classes, trivial at the fixed splitting set, supported at \(\mathfrak p\) and earlier primes, and odd at \(\mathfrak p\).
\end{lemma}
\begin{proof}
Write \(P=T^\tau\). Use pairs \((u,v)\) with all conjugates \(O(T^{x/d})\), \(d=[K:\Q]\). The table specifies one factor vanishing at the primary prime \(\mathfrak p\) and further auxiliary assignments. An entry \(D:a\) means a prime \(\mathfrak l\) of norm in \([T^a,2T^a]\) dividing \(D\). The labels I and II indicate the kinds above.
\[
\begin{array}{c|c|c|l}
g,\text{kind}&x&\text{primary}&\text{auxiliary assignments}\\ \hline
1&2-4\delta&v& L_i:1-3\delta\ (1\le i\le3)\\
2,\mathrm{I}&1-\delta&G&v,L:1/2-3\delta/2\\
2,\mathrm{II}&1-4\delta&v& L:1/2-4\delta,\ G:1-7\delta\\
3,\mathrm{I}&3/4-3\delta&G&
 v:1/4-3\delta/2,\ G:1/4-17\delta/2\\
3,\mathrm{II}&1/2&v&G:1/2+\delta/2
\end{array}
\]
Use distinct auxiliary primes different from \(\mathfrak p\), outside the fixed set, splitting completely in the splitting field of \(f\). An assignment to \(G\) imposes \(u\equiv r v\) at the prime for a chosen simple residual root \(r\). At the primary prime this uses only the first-kind condition. The other assignments are linear as written. If the auxiliary exponents sum to \(\sigma\) and their number is \(k\), there are \(\gg T^\sigma/(\log T)^k\) ordered assignments by the prime ideal theorem for a fixed Chebotarev set. The homogeneous lattice for each has index comparable to \(T^{\tau+\sigma}\) by the Chinese remainder theorem. Direct addition gives
\[
\begin{array}{c|ccccc}
 &1&2,\mathrm I&2,\mathrm {II}&3,\mathrm I&3,\mathrm {II}\\ \hline
 \sigma&3-9\delta&1-3\delta&3/2-11\delta&1/2-10\delta&1/2+\delta/2\\
 2x-\tau-\sigma&\delta&\delta&2\delta&4\delta&\delta/2 .
\end{array}
\]

\smallskip\noindent\emph{Short directions.}
Put \(z=(\tau+\sigma)/2-3\delta/16\). Discard lattices containing a nonzero vector of size at most \(T^{z/d}\). We first exclude zero factors even in the larger box of size \(O(T^{x/d})\). With primary factor \(G\), the equality \(v=0\) or any \(L_i=0\) would force a nonzero coordinate divisible by \(\mathfrak p\), impossible since \(x<1=\tau\) and the roots are distinct. With primary factor \(v\), the equality \(v=0\) forces the product of the auxiliary primes to divide \(u\), and \(\sigma>x\) in these rows. If \(L_i=0\), every assignment except that to \(L_i\) forces divisibility of \(v\). In rows one and three the corresponding product has norm at least \(T^{3-6\delta}\) and \(T^{3/2-6\delta}\), respectively, both too large. The irreducible \(G\) cannot vanish in a nonzero direction. Thus each short vector accounts for boundedly many assignments by the norms of its nonzero factors, since every auxiliary norm is at least \(T^{1/6}\) eventually.

Count short vectors satisfying just the primary congruence. When \(\mathfrak p\mid v\), the bound is \(O(T^{2z-\tau})\), since \(z>\tau\) in those rows. Indeed any nonzero point of an ideal of norm \(P\) has conjugate maximum at least \(P^{1/d}\), so packing gives \(O(1+T^z/P)\) choices for \(v\). For a primary congruence on \(G\), if there are two \(K\)-independent short vectors, their multiples by an integral basis bound the covering radius by \(O(T^{z/d})\). Nearest-point cells and the index give the same \(O(T^{2z-\tau})\) bound. Otherwise all vectors lie on one \(K\)-line of real dimension \(d\) after extension to the archimedean algebra. Their nonzero differences have size \(\gg T^{1/(gd)}\) by divisibility of the nonzero value of \(G\). Packing gives \(O(1+T^{z-1/g})\). In the first-kind rows \(z-1/g\le\sigma-3\delta/8\), and always \(2z-\tau=\sigma-3\delta/8\). The discarded proportion tends to zero since \(T^{3\delta/8}=(\log T)^{9/2}\) and \(k\le3\).

For a retained lattice, two of its first \(d+1\) independent vectors are \(K\)-independent. Multiplying by an integral basis gives \(\lambda_{2d}\ll\lambda_{d+1}\) for the successive minima. Hence Minkowski's product bound gives
\[
 \lambda_{2d}^d\ll T^{\tau+\sigma}/\lambda_1^d
 \ll T^{\tau+\sigma-z}=o(T^x)
\]
by the exponent table. This persists for any fixed positive integer multiple of the lattice.

\smallskip\noindent\emph{Exact valuations.}
Impose the local square boxes of Theorem~\ref{fresh11} by a coset of a fixed integer multiple of the lattice, using a multiplier coprime to all assigned primes. By the covering radius estimate choose a point inside the prescribed dilated archimedean box with margin of order \(T^{x/d}\). At each assigned prime exclude vanishing of both coordinates modulo that prime and vanishing of the assigned factor modulo its square. Inside the imposed line the first exclusion is one further proper linear condition. For the second on \(G\), outside the first, use the unique root lift modulo the prime square. For a linear factor use its divisibility by the prime square. The exclusions are therefore covered by two sublattices per prime, each of index equal to that prime norm in the original lattice. This index follows by varying the free coordinate on the line or the transverse coordinate one further digit, independently by the Chinese remainder theorem.

Take \(2d\) independent vectors of the multiple at its successive minima. Their determinant is at most a fixed constant times its covolume by Minkowski's second theorem, so they generate a subgroup of bounded index in the original lattice. For each of at most eight forbidden sublattices choose such a vector outside it, possible since the indices tend to infinity. Translate the chosen point by the sum of these vectors with independent integer coefficients from zero to eight. For each exclusion, fixing the other coefficients leaves at most one forbidden value for its own coefficient, since the residue characteristic tends to infinity. The forbidden fraction is at most \(8/9\). All translations stay inside the margin. Each assigned valuation of \(vF\) is now one, since the remaining factors are units by the distinct-root condition.

\smallskip\noindent\emph{Support.}
Subtract the assigned exponent from \(x\) for each linear factor, including \(v\). Reading the table gives at most \(\alpha-\delta/2\) in each instance. The norm of the remaining ideal factor is thus \(o(T^\alpha)\). For \(G\), subtracting the sum of its assigned exponents from \(gx\) leaves at most \(1-\delta/2\). Every prime of \(G\) outside the fixed set either has a residual root or divides \(v\), by monicity. In the latter case the prime is already controlled by the bound for \(v\) or is the primary prime. This proves the support requirement, since the auxiliary primes are all earlier and local squareness removes the fixed set from the odd support.

As \(|N_{K/\Q}(vF)|\ll T^{4x}\), its square class contains only boundedly many primes of norm at least \(T^{1/6}\) in its odd support. All auxiliary primes occur there. The multiplicity per class is bounded, and torsion costs only finitely many classes as in Lemma~\ref{triple10}. Thus \(T^\sigma/(\log T)^k\) gives the asserted lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{steps12}]
Take the full space of square classes locally trivial at the enlarged set and supported on each successive initial segment of the order above. Include the kernel of all valuation parities from the outset, subject to local triviality, and fill in its flag arbitrarily. Each new prime adds at most one dimension by valuation, and every sufficiently late prime adds exactly one by Lemma~\ref{prime12}. All its exhibited classes lie outside the preceding space. The degree exponent \(b\) at parameter \(T\) is \(\asymp T/\log T\) by the prime ideal theorem and Chebotarev, since completely split primes are admitted through \(T\) and no norms above \(T\) are needed. Ties have bounded multiplicity. The endomorphism contributions of the new classes add as in Theorem~\ref{allrank10}. The detecting places ensure disjointness and unchanged torsion as in Theorem~\ref{fresh11}. For lists with a common ordering, include the bad and detecting places of the whole list and use every construction inside the same full spaces.

A \(K\)-isogeny induces an isomorphism of the rational point spaces tensored with \(\Q\) over every extension, equivariantly over the base, and identifies the rational endomorphism algebras by conjugation. Thus one can use an isogenous model, retaining the torsion exclusions of the original curves. This proves Theorem~\ref{steps12}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{rational12}]
First take split curves over \(\Q\) with integral roots. For a single curve the four pairwise nonproportional forms \(v,u-\alpha_i v\) give the product \(vF\). Take a fixed residue class of \((u,v)\) making the product a nonzero local square at every prescribed finite prime, including the detecting primes. Write the pair as that residue plus a fixed common modulus times a variable integer pair. On a small fixed rectangle of positive area dilated by \(N\) in the variable pair, all four affine forms have values between \(cN\) and \(N\) for large \(N\), for some \(c>0\). Indeed take \(v\) positive and \(u/v\) larger than all roots and shrink both scaled coordinates. Keep the rectangle inside \([-N,N]^2\).

For every fixed integer \(a>1\), Lachand's theorem \cite[Theorem 1.1]{lach12} gives \(\gg_a N^2\) pairs for which every prime divisor of the four values is at most \(N^{1/a}\). Its hypotheses hold because all linear coefficients are fixed, each two linear parts are independent and the region is convex. The four Dickman factors are strictly positive at fixed \(a\).

Here is the required control of square-class collisions. Fix \(0<\eta<1/8\). Discard pairs with \(\gcd(u,v)>N^\eta\), costing \(O(N^{2-\eta})\) by summing over common divisors. Discard also any form value divisible by \(h^2\) with \(h>N^\eta\). For a fixed form and \(h\) there are at most \(N/h^2\) possible values and \(O(N)\) pairs for each by fixing one coordinate, giving the same cost after summation. The gcd of any two values divides their fixed nonzero determinant times \(\gcd(u,v)\). Write the product as \(d_0 s^2\) with \(d_0\) squarefree. Removing squares in each value contributes at most \(N^{4\eta}\) to \(s\). The remaining squarefree parts contribute at most the product of their six pairwise gcds, since a prime occurring \(j\) times contributes exponent \(\lfloor j/2\rfloor\le\binom j2\). Thus \(s\ll N^{10\eta}\). Given \(d_0,s\), the four positive values can be ordered in at most \(O_\eta(N^\eta)\) ways by the divisor bound, and two of them determine the pair. There are consequently \(\gg_a N^{2-11\eta}\) classes, taking for instance \(\eta=1/20\). Only finitely many classes need be removed for torsion.

With \(N=\lfloor Y^a\rfloor\) all these classes occur by the time primes through \(Y\) have been admitted. This is the same tower for every fixed \(a\). Taking \(a\) arbitrarily large proves the simultaneous assertion on total rank, since all primes strictly below a given prime have been admitted at the preceding stage. If the base is enlarged to \(K\), use the rational tower disjoint from a finite Galois extension of \(\Q\) containing \(K\), \(B\), and the coordinates of the relevant torsion over multiquadratic extensions of \(K\). Impose splitting below the prescribed places. Base change preserves the degrees and the distinct character contributions. Each rational point in a nontrivial character space supplies a copy of the endomorphism ring over \(K\) as before. The same argument with isogenies proves Corollary~\ref{rational12}.
\end{proof}

\subsection{Varying the characters responsible for growth}\label{movingproof12}
\begin{proof}[Proof of Theorem~\ref{escape12}]
Let \(B'\) be a finite Galois extension containing \(B\) and the relevant torsion fields for the listed curves as in Theorem~\ref{fresh11}. Call this the auxiliary field. If the variable complement field is disjoint from \(JB'\), the degree formula gives \(L\cap JB'=J\). This proves the required intersection and torsion statements for both constructions.

Add one inert detecting prime for each quadratic subfield of \(J/K\), available by Chebotarev. Enlarge \(S_0\) for the construction to include these primes and all places above two and those ramified in \(J\) or in the auxiliary field. An escape bound for this larger exclusion set implies the original one. Write \(\theta<\theta'<1/w\). Use one quartic for each \(A_i\) in the proof of Theorem~\ref{relative7}, with any local data at the additional places. Apply that proof to the compositum of \(J\) and the auxiliary field as avoidance field. It works for different curves because the only common conditions away from the fixed places are those of Lemma~\ref{shared7}. Each of the \(w\) basis elements has a private ramification set outside the enlarged set, of norm product \(z_i\), with \(1<z_1<\cdots<z_w\). This gives a complement as claimed. The absolute discriminant of the compositum \(L\) with \(J\) is
\[
 C\left(\prod_i z_i\right)^{2^{m-1}},\qquad C>0,
\]
because the local algebras are fixed at the enlarged places and inertia elsewhere is tame of order two whenever nontrivial. We recover the complement field from \(L\) as follows.

In the dual description, the set of nonzero inertia vectors outside the enlarged places is exactly the basis of \(\Gal(L/J)\) dual to the ordered complement modulo \(W_J\). Their norm products order them intrinsically. Hence two tuples giving the same \(L\) differ, slot by slot, by elements of \(W_J\). In the construction choose the local classes at all enlarged places identically for every tuple in a given slot, including the real signs. A difference in \(W_J\) is then locally trivial at all those places including the detecting primes. Thus each difference is trivial. This recovers the complement in the selected family even for ramified prescriptions.

Impose \(z_i\ge(\prod_j z_j)^{\theta'}\) on every block. Each class outside \(W_J\) contains the full private ramification of at least one block, giving the escape bound for large fields. To see the effect on the count, put \(y_i=\sqrt{z_i}\) as in Theorem~\ref{relative7}. At fixed sum \(s=\sum_i\log y_i>0\), the simplex of logarithms is replaced by the translate of its dilation by \(1-w\theta'\), with ordering preserved. Thus the volume is multiplied by \((1-w\theta')^{w-1}\). In the geometric partition of that proof a box crossing one of these new boundaries has an index \(j_i=\theta'\sum j_h+O_w(1)\). At a given total index \(l\) this gives \(O_w((1+l)^{w-2})\) boxes for \(w\ge2\), hence a lower-order contribution by the same box bound. For \(w=1\) no extra boundary occurs. The uniform product-box estimate therefore gives the asserted positive asymptotic. A basis element missing from any intermediate field contributes its entire eigenspace to the gain over that field. If the field contains \(J\), at least as many of the basis elements are missing as its codimension.

\smallskip\noindent\emph{The rational estimate.}
For each \(A_i/\Q\) choose a fixed quadratic twist \(E_i\) of sign \(+1\). If necessary twist by a negative fundamental discriminant congruent to one modulo eight and at all odd primes of the conductor, using a negative prime discriminant by Dirichlet's theorem. The coprime sign formula in Theorem~\ref{quarticfamily} changes the sign. The modularity theorem for rational elliptic curves applies to \(E_i\). With \(N_i\) its conductor, Pomyka{\l}a's Theorem 1 \cite{pom12}, following Perelli and Pomyka{\l}a \cite{pp12}, gives for each \(\eta>0\) at least \(\gg_\eta Z^{1-\eta}\) squarefree integers
\[
 0<d\le Z,\qquad d\equiv-\nu^2\bmod 4N_i,\qquad
 (\nu,4N_i)=1,\qquad L'(E_i^{(-d)},1)\ne0 .
\]
Here one uses derivative order one. The discriminant \(-d\) is fundamental and coprime to \(N_i\), with character \(+1\) at each prime of \(N_i\), including two when it divides \(N_i\) by the congruence modulo eight. Its sign at infinity is negative. Thus the twist has sign \(-1\), and the nonzero derivative gives analytic rank exactly one. Gross--Zagier and Kolyvagin \cite[Introduction]{gzk12} give algebraic rank one. Multiplying \(-d\) by the fixed twisting class for \(E_i\) yields distinct candidates \(d_i\) for \(A_i\), with squarefree representatives of absolute value \(O(Z)\). In particular the condition on a derivative has been used only in a sign where it certifies a simple zero.

Set \(Z=c_0'Y^{1/w}\) with \(c_0'>0\) small and fixed. Whenever the classes are independent over the compositum of the auxiliary field and \(J\), the resulting degree-\(2^m\) field has absolute discriminant \(\ll Z^{w2^{m-1}}\), by the tame inertia exponent at odd primes outside the fixed set and the finite number of local square classes at the fixed places. Thus it has discriminant at most \(X\) for this choice of \(c_0'\). Require every nonempty product of the candidates to have \(R_{S_0}\) greater than \(Y^{\theta'}\), using the enlarged set. This implies independence since every quadratic subfield of the fixed compositum is unramified outside the set. It also implies escape even after multiplying by classes in \(W_J\).

There are \(O(Y^{\theta'})\) rational square classes violating the threshold by unique squarefree representation, since signs and factors in the enlarged set give bounded multiplicity. For a given nonempty product, fix all entries but one participating slot. Multiplication by the fixed entries is bijective on square classes, so the rejected proportion is \(O_\eta(Y^{\theta'}Z^{-1+\eta})=o(1)\) for \(0<\eta<1-w\theta'\). Sum over the finitely many products. A resulting \(L\) determines all the candidates up to bounded multiplicity, since it contains just \(2^m-1\) quadratic subfields. We obtain \(\gg_\eta Y^{1-\eta}\) fields, and may choose \(\eta<\epsilon\). To take one family for every \(\epsilon\), take all fields with the stated structural and escape properties, which do not involve \(\eta\). This completes the proof of Theorem~\ref{escape12}.
\end{proof}

\subsection{Dense configurations and the prescribed large primes}\label{fastproof13}
Write \([H]=\{1,\ldots,H\}\) and identify \(\mathcal O_K\)
with \(\Z^l\) through an integral basis, where \(l=[K:\Q]\).
Use the maximum norm on coordinates, equivalent to the maximum
of conjugate absolute values.

\begin{lemma}[Small multipliers and local squares]\label{difference13}
Fix distinct \(a_1=0,a_2,\ldots,a_k\in\mathcal O_K\), \(k\ge2\),
a density \(\delta_0>0\) and a finite set \(\Sigma\) of rational
primes. There are constants \(\gamma>0\) and \(J_0\ge1\)
with the following property. Take any
\(\mathcal A\subseteq[H]^l\) of size at least \(\delta_0H^l\).
For each nonzero \(\lambda\in\mathcal O_K\) of maximum norm at
most \(\gamma H\), there are \(\gg H^l\) pairs \((y,j')\) with
\[
 y+\lambda j'a_i\in\mathcal A\quad (1\le i\le k),\qquad
 1\le j'\le J_0,\qquad j'\in\Q_\ell^{\times2}\quad(\ell\in\Sigma),
\]
where \(j'\) is an integer. All constants are independent of
\(\lambda,H,\mathcal A\).
\end{lemma}
\begin{proof}
Choose a finite set \(\mathcal M\) of positive integers representing
the product of the local square-class groups at \(\Sigma\).
Such representatives exist by approximation followed by clearing
denominators by a square. Include 1. Put
\(\mathcal V=\{m a_i:m\in\mathcal M,\ i\le k\}\).
By the finite multidimensional Szemer\'edi theorem
\cite{fk13}, choose \(L\) so that any subset of \([L]^l\)
of density at least \(\delta_0/(2\cdot 3^l)\) contains
\(z+j\mathcal V\) for some \(z\in\Z^l\), \(j\ge1\).
One may use the finite form directly. It also follows from the
commuting recurrence theorem by putting the uniform measure on
translates of each counterexample extended by zero outside its box
and taking a weak limit on the binary shift. The boundary for
each fixed translation has relative size tending to zero, so the
limit is invariant with positive mass at the origin. Recurrence
along the finitely many shifts in \(\mathcal V\) gives a fixed
positive dilation with a cylinder of positive measure, impossible
in the counterexamples. Since \(0\) and a nonzero vector occur,
necessarily \(j\le L\).

Choose \(\gamma\) so small that \(\lambda[L]^l\subseteq[-H,H]^l\),
possible by bilinearity of multiplication in the fixed basis.
Average \(\#(\mathcal A\cap(x+\lambda[L]^l))\) over
\(x\in[-H+1,2H]^l\cap\Z^l\). Multiplication by \(\lambda\)
is injective. Each point of \(\mathcal A\) is counted exactly
\(L^l\) times, so a positive proportion of these translates reach
the required density in the small grid. In each such translate
select \(z,j\) as above. Choose \(m\in\mathcal M\) making
\(j'=jm\) a square at each prime in \(\Sigma\), and put
\(y=x+\lambda z\). This gives the assertion with
\(J_0=L\max\mathcal M\), since \(z\in[L]^l\) and hence
\((y,j')\) determines \(x\) up to bounded multiplicity.
\end{proof}

\begin{lemma}[Dense sets of elements with small prime support]\label{dense13}
Let \(l=[K:\Q]\), fix any integer \(a\ge2\), and set \(X=Y^a\).
Fix an integral congruence class modulo a nonzero ideal and
any real signs. There are \(\gg X\) nonzero algebraic integers
in that class with those signs, all conjugate absolute values
\(\asymp X^{1/l}\), and all prime ideal divisors of norm below
\(Y\). Moreover each element has at least \(s=2a-1\) prime ideal
factors, counted with multiplicities, of norm greater than
\(Y^{1/2-\epsilon}\) for any given \(\epsilon>0\).
\end{lemma}
\begin{proof}
Take \(s=2a-1\), decreasing \(\epsilon>0\) if necessary so that
\(s(1/2+\epsilon)<a-1/4\) and
\(s(1/2-\epsilon)>a-3/4\).
Use prime ideals in the trivial narrow ray class for the given
modulus with norms between \(Y^{1/2-\epsilon}\) and
\(Y^{1/2+\epsilon}\). The sum of the reciprocal norms tends to a
positive constant by partial summation of the prime ideal theorem
in this fixed ray class. For each prime choose one totally positive
generator congruent to one at the modulus. The logarithmic unit
lattice for units with these same restrictions has full rank in
the norm hyperplane by finite index and Dirichlet's unit theorem.
Thus we can and do make all conjugate sizes comparable with the
\(l\)-th root of the ideal norm, by uniform constants.

For an ordered tuple of \(s\) such primes write \(\xi\) for the
product of their chosen generators and \(U=X/|N_{K/\Q}\xi|\).
Then \(Y^{1/4}<U<Y^{3/4}\). Choose \(\beta\) in the given class
with the given signs and all conjugate sizes between
\(U^{1/l}\) and \(2U^{1/l}\). There are \(\gg U\) choices
uniformly, by counting a fixed coset of the ideal lattice in
a dilated box inside these inequalities. Every prime of
\(\beta\) has norm at most \(2^l U<Y\) for large \(Y\).
The elements \(\xi\beta\) satisfy all requirements. Summing the
lower bound gives \(\gg X\) pairs of tuple and element. Each
output has boundedly many prime divisors in the indicated interval,
even counting multiplicity, by its norm bound. The chosen generators
are fixed, so the tuple determines \(\beta\) from the output.
This proves the claim after removing multiplicities.
\end{proof}

\begin{proposition}[A height bound with the large primes fixed]\label{height13}
Fix \(A\) and one of its maximizing covers as in
Theorem~\ref{fast13}, with \(k+1\) geometric branch points.
Prescribe arbitrary fixed local square classes at the places
of \(S\). Fix an integer \(a\ge2\) and put \(X=Y^a\).
There are constants \(0<c_*<1\) and \(C_{\rm ht}>0\) such that, uniformly
for large \(Y\) and squarefree ideals \(\mathfrak P\) of norm
at most \(c_*X\) supported on primes of norm at least \(Y\),
including the unit ideal, the number of classes \(d\) satisfying
all the following conditions is
\[
 \asymp X^2/N\mathfrak P .
\]
The class has the prescribed local data, its odd support at norms
at least \(Y\) consists exactly of the primes of \(\mathfrak P\),
and \(\rk A^{(d)}(K)\ge h(A)\). It occurs as the class of a
nonbranch fibre of the chosen cover at a parameter of relative
multiplicative height \(H_K\le C_{\rm ht} X\). Here \(H_K\) is the absolute
multiplicative Weil height raised to the power \([K:\Q]\).
All these classes satisfy \(R_\varnothing(d)\ll X^{k+1}\).
\end{proposition}

\begin{proof}
Write \(l=[K:\Q]\). Fix one cover attaining the maximum for the
specified \(A\). Move two branch points to infinity and zero.
By scaling the affine coordinate and absorbing constants we can use
\[
 C:\quad z^2=c\prod_{i=1}^k(x-\alpha_i),
 \qquad c\in\mathcal O_K\setminus\{0\},\quad
 \alpha_1=0,\quad\alpha_i\in\mathcal O_K ,
\]
where the \(\alpha_i\) are distinct and \(k\ge3\) is odd.
Enlarge \(S\) by all archimedean and
dyadic places and all divisors of \(c\), prescribing the trivial class at new
places. Write \(d_{\mathfrak q}\) for each prescribed class, including
the classes at infinity. All prime factors of \(\mathfrak P\) are
outside this enlargement for sufficiently large \(Y\).

Choose integral representatives of
the finitely many ideal classes coprime to the finite places of
\(S\). Take one, \(\mathfrak c\), making
\(\mathfrak c\mathfrak P=(\zeta)\). As in Lemma~\ref{dense13},
choose \(\zeta\) with conjugate sizes \(\asymp (N\mathfrak P)^{1/l}\).
In particular \(\zeta\) is a unit at the prescribed finite places
of \(S\).

Choose an integer square \(M_0>0\) highly divisible at all rational
primes below the finite places of \(S\). We will set
\[
 v=M_0\zeta t,\qquad L_i=u-\alpha_i v,\qquad
 d=\left[c v\prod_i L_i\right]\in K^\times/K^{\times2},
\]
where \(u,t\) are nonzero algebraic integers and brackets denote
the square class. This is the class of the right hand side of the
cover equation at \(x=u/v\) because \(k+1\) is even.
At each finite place of \(S\) require \(u\) to have local
square class \(d_{\mathfrak q}c\zeta\) and valuation zero or one. These conditions
can be ensured by choosing one of finitely many congruence classes
modulo a fixed ideal. At the real places require the sign of
\(d_{\mathfrak q}c\zeta\) at each such place. Choose \(M_0\) once so that for every nonzero integral
\(t\), all \(L_i/u\) are squares at the indicated finite places.
Indeed \(v\) can be made to have valuation exceeding
\(1+2\operatorname{ord}_{\mathfrak q}(2)\) at each such place.
If each \(L_i\) has the required real signs and \(t\) is totally
positive and a local square at \(S\), then \(d\) realizes all
local prescriptions since \(k\) is odd.

Choose \(\epsilon>0\) small enough that
\[
 k(2a-1)(1/2-\epsilon)>2a ,
\]
possible even for \(k=3,\ a=2\). Use Lemma~\ref{dense13} at
scale \(X\) with this \(\epsilon\) to obtain a set
\(\mathcal U\) of \(\gg X\) possible \(u\). The constants can
be uniform over the finitely many choices of residue data and signs.
After translation, this set lies in a box \([H]^l\) with
\(H\asymp X^{1/l}\), at density bounded below. Apply
Lemma~\ref{difference13} with \(a_i=-\alpha_i\) and the rational
primes below the finite places of \(S\), fixing \(\gamma,J_0\).

Write \(T=X/N\mathfrak P\). Choose a small fixed \(\kappa\in(0,1)\).
At scale \(Z=\kappa T\) apply Lemma~\ref{dense13} with cutoff
\(Z^{1/a}\) and a fixed congruence ensuring local squares at
the finite places of \(S\). We obtain \(\gg Z\) totally positive
elements \(\beta\) with all conjugate sizes \(\asymp Z^{1/l}\).
Thus \(\lambda=M_0\zeta\beta\) has maximum norm
\(O((\kappa X)^{1/l})\) with a constant independent of \(\kappa\).
First choose \(\kappa\) small enough to give the bound \(\gamma H\),
then \(c_*\) small enough that \(Z\ge\kappa/c_*\) exceeds the
fixed threshold of the lemma.

For each \(\beta\), Lemma~\ref{difference13} supplies \(\gg X\)
pairs \(u,j'\) with \(L_i\in\mathcal U\) for \(t=\beta j'\),
undoing the translation of the box. Such \(t\) has the desired
local properties and all prime ideal divisors of norm below \(Y\)
since \(Z<X\) and \(j'\le J_0\). Each \(t\) recovers \(\beta\)
up to \(J_0\) choices. Hence we have \(\gg XT\) distinct
pairs \((u,t)\) with all conjugates of \(t\) of size
\(O(T^{1/l})\).
Every conjugate of \(u,v\) is \(O(X^{1/l})\), giving the claimed
relative height bound for \(u/v\), also after any fixed change of
coordinate. Taking norms of \(cv\prod_i L_i\) gives the claimed
total support bound. At all primes
of norm at least \(Y\), the only contributions to \(d\) are the
valuation-one primes of \(\mathfrak P\), since \(\mathfrak c,M_0,c\)
have bounded support and the \(L_i\) belong to \(\mathcal U\).

\smallskip\noindent\emph{Removing collisions.}
For an integral ideal \(\mathfrak a\), in a box of conjugate sizes
\(O(X^{1/l})\) there are \(O(1+X/N\mathfrak a)\) elements of
a given coset. This follows by packing since distinct elements
have maximum conjugate separation at least \((N\mathfrak a)^{1/l}\).
Fix a large constant \(D_0\). Discard pairs for which
\(N((u)+(t))>D_0\). The gcd ideal has norm at most \(O(T)\).
For any common ideal divisor \(\mathfrak a\) of norm in this
range the packing bound gives
\(O(XT/(N\mathfrak a)^2)\) pairs, since \(T\le X\).
Using \(O_K(U)\) integral ideals of norm at most \(U\) and
summing by dyadic ranges, we discard \(O(XT/D_0)\) pairs.
Since \((u)\) is coprime to \(\mathfrak P\) and
\((\zeta)=\mathfrak c\mathfrak P\), this leaves
\(N((u)+(v))\ll D_0\). Discard also pairs with
\(\mathfrak a^2\mid(L_i)\) and \(N\mathfrak a>D_0\) for
some \(i\). Here \(N\mathfrak a\ll X^{1/2}\), and for each
of \(O(T)\) choices of \(t\) the packing bound in the indicated
cosets costs \(O(X^{1/2}+X/D_0)\) summed over \(\mathfrak a,i\).
Taking \(D_0\) sufficiently large leaves \(\gg XT\) pairs.
Each pairwise gcd ideal of the \(L_i\) has bounded norm
since it divides \((\alpha_i-\alpha_j)((u)+(v))\) by linear
combinations, and \((v)+(L_i)=(v)+(u)\).

For a class \(d\) represented among the remaining pairs fix one
such pair. Mark \(2a-1\) prime ideal factors of norm greater than
\(Y^{1/2-\epsilon}\) from each \(L_i\), available by
Lemma~\ref{dense13}. For large \(Y\) the exclusions just made
ensure that these primes are distinct and each occurs to exponent
one in \(cv\prod_i L_i\). Their product has norm
greater than \(Y^{k(2a-1)(1/2-\epsilon)}\), exceeding any fixed
multiple of \(X^2\) eventually. For every other pair giving
\(d\), each marked prime divides one of \(v,L_1,\dots,L_k\)
for that pair by parity. There are at most
\((k+1)^{k(2a-1)}\) assignments of the marked primes to factors.
For two pairs with the same assignment every marked prime divides
\[
 u'v''-u''v',
\]
since the two vectors satisfy the same linear equation modulo
that prime. The absolute norm of the determinant is \(O(X^2)\)
by the conjugate bounds, forcing the determinant to vanish.

Consequently the ratio \(u/v\) is fixed within each assignment.
Relative to one vector in that assignment the others are scalar
multiples by elements of the inverse of its gcd ideal. There are
only finitely many such ideals by the gcd bound. Each scalar
has bounded conjugates by the two-sided bounds on \(u\), so
only boundedly many scalars occur by discreteness. Finally \(v\)
determines \(t\). This proves bounded multiplicity. Apply
Lemma~\ref{gram8} after removing the trivial class and the classes
of the finitely many exceptional parameters to obtain the lower
bound.

\smallskip\noindent\emph{Upper bound.}
Represent an arbitrary parameter of the stated height, after the
fixed coordinate change, by integral coordinates \((u,v)\) whose
gcd ideal belongs to a fixed list of ideal class representatives,
by simultaneous scaling. The product of the archimedean maxima
of the two coordinates with local multiplicities is \(O(X)\)
by the height formula. Balancing these maxima by a common unit
gives all conjugate sizes \(O(X^{1/l})\). This proves the total
support bound for all nonbranch parameters. Every prime of
\(\mathfrak P\) must divide one of \(v,L_1,\ldots,L_k\) since
\(c\) is fixed. There are at most \(a\) such primes, hence
boundedly many assignments. For each, write
\(\mathfrak P=\mathfrak A\mathfrak B\), with \(\mathfrak A\)
the product assigned to \(v\). There are \(O(X/N\mathfrak A)\)
choices of \(v\), then \(O(X/N\mathfrak B)\) choices of \(u\)
by the Chinese remainder theorem and packing, since both ideal
norms are at most \(X\). This proves the matching upper bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fast13}]
Apply Proposition~\ref{height13} with the product of the given primes,
trivial prescriptions and an integer \(a\)
greater than \(\max(R,2D+2)\). This proves the support assertion.

\smallskip\noindent\emph{The flag.}
Enlarge the splitting set by one detecting place per quadratic
subfield of a fixed finite Galois extension containing \(B\) and
the coordinates of all torsion points over multiquadratic extensions
for each \(A\). The two good reductions of distinct residual
characteristics used for Theorem~\ref{grid10} apply to any abelian
variety, since residue degrees are at most two and torsion of
order prime to the residue characteristic injects under reduction.
Order all remaining primes by norm and take the complete spaces
of locally trivial square classes supported in each initial segment,
as in Theorem~\ref{steps12}. The kernel of the parity map has
finite dimension by the unit theorem and finiteness of the class
group. At a prime of norm \(Y\), use the assertion just proved
with \(R=1\) and the singleton consisting of that prime. Every
other prime of odd support has strictly smaller norm, so ties
cause no difficulty. This step increases dimension by exactly one
eventually and supplies at least \(Y^{D+1}\) new characters for
each variety for any fixed \(D>0\). The degree exponent at that
step is \(O_K(Y)\). Distinct character spaces add and arbitrary
initial gaps can be filled as in Theorem~\ref{steps12}. The flag
itself is independent of \(D\), proving the limit.
\end{proof}

\subsection{A family with every character contributing}\label{everyproof13}
First we give a sufficient criterion for the rational twist input
to Theorem~\ref{every13}. For a rational elliptic curve \(E'\)
of rank one, conductor \(N'\) and \(E'(\Q)[2]=0\), take an
imaginary quadratic field \(H'\) in which every prime dividing
\(2N'\) splits. Write \(P'\) for its Heegner point and
\(\omega'\) for the differential normalized by pullback to the
newform, as in \cite[Theorem 4.3]{kl13}. Suppose at a place
above two that
\[
 \frac{\#\widetilde E'_{\mathrm{ns}}(\F_2)}2
             \log_{\omega'}(P')\in\Z_2^\times ,
\]
where the subscript denotes the nonsingular points of the reduced
cubic of a minimal model. Kriz and Li's theorem applies to
squarefree products \(d\equiv1\bmod4\) of primes outside \(2N'\)
split in \(H'\) whose Frobenius has order three on \(E'[2]\).
The theorem gives the original rational rank if the quadratic
character associated with \(d\) takes value one at \(-N'\).
This last condition holds for positive \(d\) locally square at
every prime dividing \(2N'\). Thus, for a list satisfying these
hypotheses, take \(M\) divisible by eight and all the conductors,
and use the intersection of the indicated prime sets if it has
positive density. This density is a finite Galois group proportion.
For a single curve the proportion is positive because a lift of
an order-three element on \(E'[2]\) can be squared to fix \(H'\)
and still have order three on the torsion. No hypothesis on the
distribution of ranks in arbitrary twist families is needed.

\begin{proof}[Proof of Theorem~\ref{every13}]
Choose a finite Galois extension \(B'/K\) containing \(BJ\) and
the torsion coordinates used in Theorem~\ref{fast13}. Delete from
\(\mathcal P\) all rational primes dividing \(2M\), below \(S\),
or ramified in the normal closure of \(B'\) over \(\Q\).
For clarity keep the same notation for the resulting set.
Let \(\Sigma\) consist of the primes of \(M\) and the rational
primes below the finite places of \(S\). For the construction
we can force square classes trivial at \(\Sigma\)
using bounded correction factors, so the primes in the variable
blocks retain density \(\delta\).

Indeed map the remaining primes into
\(\prod_{\ell\in\Sigma}\Q_\ell^\times/\Q_\ell^{\times2}\).
Each value occurring away from finitely many ramified primes
occurs with positive density by Chebotarev in the compositum
with a fixed cyclotomic field. This follows by taking residues
of units modulo eight and the odd primes in \(\Sigma\).
For each of \(\nu\) labels reserve a disjoint finite set of primes
representing a basis of the image span. Denote the unreserved
set by \(\mathcal P_0\). Any product of distinct primes from
\(\mathcal P_0\) can be multiplied by a squarefree divisor of
the reserved product for its label to become locally square
at \(\Sigma\). All these correction factors are bounded.

\smallskip\noindent\emph{Choice of characters.}
Index the labels by nonzero linear forms \(\lambda\) on
\(V=\F_2^w\). For each take a squarefree \(n_\lambda>1\) on
\(\mathcal P_0\), pairwise coprime across labels. Write
\(z_\lambda\) for its corrected product, and put
\[
 d_x=\prod_{\lambda(x)=1} z_\lambda\quad(x\in V),\qquad
 L=J(\sqrt{d_x}:x\in V).
\]
Each nonzero \(x\) is detected by exactly \(2^{w-1}\) forms.
The classes form a homomorphic image of \(V\), since square factors
cancel. For \(x\ne0\), take a form \(\lambda\) with
\(\lambda(x)=1\) and a prime \(q\mid n_\lambda\). The corrected
blocks have disjoint supports and \(q\) is unramified in \(B'\).
Thus \(\operatorname{ord}_{\mathfrak q}(d_x)=1\) at every prime
\(\mathfrak q\) of \(B'\) above \(q\). More generally the product
indexed by \(x_1,\ldots,x_t\) has square class \(d_{x_1+\cdots+x_t}\),
which is nontrivial precisely when the sum is nonzero.
Thus \(V\) injects even over \(B'\), and the complement
is linearly disjoint from \(B'\) over \(K\). Its generators split
at \(S\), and \(L\cap B'=J\) proves both torsion and intersection
assertions.

For \(c\in W_J\), choose \(E_i\) mapping nontrivially to
\(A^{(c)}\) over \(K\). Twist the map by \(d_x\). A rational
point of infinite order on \(E_i^{(d_x)}\) remains of infinite
order over \(K\) and under the twisted homomorphism, whose kernel
is finite. In fact for a fixed \(i\), evaluation on one such
point injects the entire twisted Hom group into the quotient by
torsion. Indeed a nonzero integral linear combination of independent
homomorphisms still has finite kernel. Hence
\[
 \rk A^{(cd_x)}(K)\ge
 \max_i \rk_\Z\operatorname{Hom}_K((E_i)_K,A^{(c)})\ge1 .
\]
Summing dimensions of the corresponding character
spaces proves the intermediate-field inequality. For the tower
take infinitely many mutually disjoint corrected products,
one per generator. A separate reserve for each is unnecessary.
At each step choose two unused primes of the same local image,
whose product has trivial image. The argument applies to every
finite sublist.

\smallskip\noindent\emph{Discriminant and balanced blocks.}
Set \(n=\prod_\lambda n_\lambda\). At a rational prime dividing
\(\prod_\lambda z_\lambda\), every prime of \(K\) above it has
inertia group of order two in \(L/K\), by tame ramification and
exponent two. The local discriminant exponent is \(2^{m-1}\).
The product of the norms above that rational prime is its
\(d_K\)-th power by unramifiedness. All other contributions are
bounded by fixed constants. Only the primes already ramified in
\(J\) and the dyadic primes can contribute, and the local
quadratic class groups are finite. Thus
\[
 |\operatorname{disc} L|\asymp n^{d_K2^{m-1}} .
\]
For \(x\ne0\) all the primes above every \(n_\lambda\) with
\(\lambda(x)=1\) contribute to the odd support of \(cd_x\)
outside \(S\), for every \(c\). Fix
\(\theta/2^{w-1}<\beta<1/\nu\). It suffices to take
\(n\le c_0'Y\) for a sufficiently small fixed \(c_0'>0\)
and \(n_\lambda\ge Y^\beta\) for all \(\lambda\).

\smallskip\noindent\emph{Lower bound.}
Take dyadic boxes \(Z_\lambda\le n_\lambda<2Z_\lambda\)
with \(Z_\lambda\ge Y^\beta\) and
\[
 2^{-\nu-1}c_0'Y<\prod_\lambda Z_\lambda\le2^{-\nu}c_0'Y.
\]
There are \(\gg(\log Y)^{\nu-1}\) choices. In fact the sum of
the dyadic indices is fixed, and after subtracting the common
lower bound on each index the remaining sum is
\((1-\nu\beta)\log_2 Y+O(1)\). Count compositions into \(\nu\)
nonnegative parts, also for \(\nu=1\).

Fix a small \(\epsilon>0\). Give each prime of \(\mathcal P_0\)
up to \(Y^\epsilon\) to at most one of the labels. For the
resulting products \(s_\lambda\), the total weight
\(\prod_\lambda s_\lambda^{-1}\) summed over assignments is
\[
 \prod_{\substack{q\in\mathcal P_0\\q\le Y^\epsilon}}
 (1+\nu/q)\asymp_{\epsilon}(\log Y)^{\delta\nu}
\]
by Mertens' theorem for Frobenius sets \cite{mert11}.
After normalizing these weights the expected logarithm of
\(\prod_\lambda s_\lambda\) is at most
\(\nu\sum_{q\le Y^\epsilon}(\log q)/q\ll\nu\epsilon\log Y\),
where the sum is over primes. Choose \(\epsilon<\beta/4\)
sufficiently small that at least half the weight has
\(\prod_\lambda s_\lambda\le Y^{\beta/3}\), by Markov's inequality.

For each retained assignment complete every label by one prime
\(q_\lambda\in\mathcal P_0\) in
\([Z_\lambda/s_\lambda,2 Z_\lambda/s_\lambda)\).
The lower endpoints exceed \(Y^\epsilon\) and are at least
\(Y^{2\beta/3}\). The prime ideal theorem for Frobenius classes
gives \(\gg Z_\lambda/(s_\lambda\log Y)\) choices for each,
even after excluding the bounded number of preceding completion
primes. The products \(n_\lambda=s_\lambda q_\lambda\) recover
the completion primes uniquely. Summing the products of these
bounds gives \(\gg Y(\log Y)^{\delta\nu-\nu}\) choices per box.
A given \(L\) has bounded multiplicity. There are boundedly
many ordered \(w\)-tuples of classes in \(W_L\), and from the
tuple at the standard basis of \(V\) one reads the label of each
unreserved rational prime by its vector of valuation parities
at a place above it. Thus the tuple recovers all \(n_\lambda\).
The boxes are disjoint and give the claimed order after summation.

In fact this is also an upper bound for the family constructed by
this rule, even omitting the balance condition. The number of
labelled unreserved products with given \(n\) is bounded by
\(a(n)=\nu^{\omega(n)}\) on squarefree integers supported on
\(\mathcal P_0\), and set \(a(n)=0\) elsewhere. For \(Z\ge3\),
\[
 \sum_{n\le Z}a(n)\log n
 \le \nu\sum_{s\le Z}a(s)\sum_{q\le Z/s}\log q
 \ll_\nu Z\sum_{s\le Z}a(s)/s
 \ll Z(\log Z)^{\delta\nu},
\]
where \(q\) runs over primes. Divide by \((\log Z)/2\) above
\(\sqrt Z\), and below use the reciprocal sum times \(\sqrt Z\).

\smallskip\noindent\emph{Optimality of the power.}
For arbitrary such extensions containing fixed \(J\), ignore
the fixed set consisting of dyadic places and those ramified in \(J\)
in the parity count, at bounded cost. Each remaining ramified
prime gives a nonzero linear functional on \(W_L\) vanishing
on \(W_J\). Exactly \(2^{m-1}\) exterior classes have odd valuation
there. Summing \(\log R_S(d)\) over all \(2^m-2^b\) exterior
classes therefore gives at most
\(\log|\operatorname{disc}L|+O(1)\), by the tame discriminant
exponents. A lower bound of the asserted form on each class forces
\[
 (2^m-2^b)\theta/2^{m-1}\le1
\]
along any infinite family, by Hermite's theorem. This proves
optimality as a supremum, without asserting the endpoint itself.
\end{proof}

The argument also works with a direct rank input over \(K\).
For every \(A,c\) as above assume \(\rk A^{(cd)}(K)\ge r_{A,c}\)
for every admissible \(d>1\), with fixed nonnegative integers
\(r_{A,c}\). Here admissible means positive squarefree, supported
on \(\mathcal P\) and locally square at all primes dividing \(M\).
The same field counts, escape, splitting and torsion conclusions
then hold, with the intermediate-field estimate replaced by
\[
 \rk A(F')-\rk A(F)\ \ge\
 \sum_{\substack{x\in V\setminus\{0\},\ c\in W_J\\
                   cd_x\in W_{F'}\setminus W_F}} r_{A,c}.
\]
Indeed each indicated class has a unique such representation
and all \(d_x\) for \(x\ne0\) satisfy the direct input. The sum
requires no information on the old ranks. When every \(r_{A,c}=1\)
the right hand side is
\([F':K]-[F:K]-[F'\cap J:K]+[F\cap J:K]\), since the old
classes visible in \(F\) are exactly \(W_{F\cap J}\), and
likewise for \(F'\).

\begin{proof}[Proof of Corollary~\ref{curve13}]
Use \(H'=\Q(\sqrt{-7})\) and the verification of the logarithm
and the rank for \(37\mathrm{a}1\) in \cite[Example 6.1]{kl13}.
Its two-division group is \(S_3\) with quadratic subfield
\(\Q(\sqrt{37})\), distinct from \(H'\). Thus the split and
order-three condition has density \((1/2)(2/6)=1/6\).
Take \(M=8\cdot37\). For every product in the construction the
rational twist has rank exactly one. This remains true after
multiplying by any fixed old product from the tower and removing
squares, since the support stays in the same prime set and local
squareness is preserved. Equivalently take the input list of
curves to consist of all twists by the old classes. The rank
decomposition is then a sum of one-dimensional spaces for every
intermediate field, proving equality.
\end{proof}

\subsection{An equality criterion over a finite prime power extension}\label{regularproof13}
All modules at finite precision below use the indicated Galois
action. In particular, the rank alone will not be used to deduce
integral freeness. For related questions concerning Selmer groups
after quadratic base change see Morgan and Paterson \cite{mp13}.
Paterson \cite[Lemma 4.9]{pat13} treats transported local conditions.
Compare the projectivity criteria of Burns, Macias Castillo
and Wuthrich \cite[Corollary 2.5]{bmw13} and the cyclic case
of Vavasour and Wuthrich \cite[Proposition 36]{vw13}. Freeness
under control hypotheses has important precedents. Here we
give the residual argument including a point-trace test,
without assuming a vanishing theorem for the base obstruction.

\begin{proposition}[Equality at the Selmer dimension bound]\label{psel13}
Let \(L/K\) be a finite Galois extension with \(p\)-group \(G\),
and \(A/K\) an abelian variety with \(A(K)[p]=0\). Assume that
at every place \(v\) of \(K\) the inverse image of the local
Kummer condition under restriction to \(L_w\), \(w\mid v\),
equals the Kummer condition at \(v\).
Put \(s=\dim_{\F_p}\Sel_p(A/K)\). Then
\[
 \rk A(L)\le\dim_{\F_p}\Sel_p(A/L)\le s|G|.
\]
More generally \(t\) points with independent traces in \(A(K)/pA(K)\)
generate a free direct summand of rank \(t\) over \(\Z_p[G]\)
in the completed point group. Equality of the outer bounds
is equivalent to the existence of such points with \(t=s\).
In the equality case
\[
 A(L)\otimes\Z_p\simeq\Z_p[G]^s,\qquad
 \Sel_p(A/L)\simeq\F_p[G]^s .
\]
For each subgroup \(H\) one has \(\rk A(L^H)=s[G:H]\) and
\(\Sha(A/L^H)[p^\infty]=0\). The trace maps on points between
nested intermediate fields are onto.

It suffices that all places above \(p\), all bad places and
all archimedean places split completely, and that
\(\widetilde A(k_v)[p]=0\) at each remaining ramified place.
Here \(k_v\) is the residue field and \(\widetilde A\) denotes
the reduction.
\end{proposition}
\begin{proof}
A nonzero finite module in characteristic \(p\) over a finite
\(p\)-group has nonzero invariants, by counting orbits. Thus
\(A(L)[p]=0\), and inflation--restriction is an isomorphism
from \(H^1(K,A[p])\) onto \(H^1(L,A[p])^G\). By the local
hypothesis it identifies the base Selmer group with the
invariants of \(M=\Sel_p(A/L)\). Indeed base Kummer classes
always restrict to local Kummer classes, and the converse
condition can be checked at any one place above each \(v\).

Extend a basis of the dual of \(M^G\) to linear functionals
\(f_1,\ldots,f_s\) on \(M\). The map
\[
 x\longmapsto
 \left(\sum_{g\in G} f_i(g^{-1}x)g\right)_{i=1}^s
 \quad\text{into }\F_p[G]^s
\]
is equivariant and injective on invariants. Its kernel must
vanish by the orbit observation. Kummer theory gives the other
bound, since \(A(L)/p\) has dimension \(\rk A(L)\) and embeds
in \(M\). Equality makes both injections isomorphisms. Lifting
the \(s\) free generators from the reduction of \(A(L)\otimes\Z_p\)
gives a matrix between free \(\Z_p\)-modules of equal rank
invertible modulo \(p\), hence an isomorphism.

For \(H\le G\), taking \(H\)-invariants of the lattice commutes
with flat base change to \(\Z_p\), by the kernel description.
The invariants have basis the left \(H\)-orbit sums in the
regular basis, also after reduction modulo \(p\). The Selmer
group over \(L^H\) injects by restriction into \(M^H\) because
\(A(L)[p]=0\). The dimensions of \(M^H\) and the Kummer image
over \(L^H\) are both \(s[G:H]\). Hence \(\Sha(A/L^H)[p]=0\)
and the whole \(p\)-primary subgroup vanishes. For \(H'\le H\)
the sum over representatives of \(H/H'\) takes each \(H'\)-orbit
sum to the containing \(H\)-orbit sum. Thus the trace on the
completed groups is onto. Its integral cokernel is killed by
\([H:H']\) since the trace of a point already downstairs is
that multiple of the point. It therefore vanishes integrally.

To see the trace test, the map \(A(K)/p\to A(L)/p\) is
injective. A \(p\)-division point in \(A(L)\) of a base point
is fixed by \(G\) by the absence of \(p\)-torsion. The map
from \(\F_p[G]^t\) sending the generators to the given points
modulo \(p\) is therefore injective on invariants, by the hypothesis
on the traces. This makes the entire map injective. Its lift
over \(\Z_p\) has a unit maximal minor and splits over \(\Z_p\).
To split equivariantly, on the resulting copy of \(\Z_p[G]^t\)
take the coefficient of the identity in each component. Extend
these functionals to the full lattice using the integral splitting,
and apply the same sum over \(g\) as above. It restricts to
the identity on this copy. In particular \(t=s\) forces equality.
Conversely, under equality the traces of a regular basis give
a basis of the invariant lattice. Choose actual points lifting
the basis modulo \(p\). Their traces are independent as required.

To verify the sufficient conditions, only good places away from
\(p\) need discussion. There the Kummer image is the unramified
subgroup. Indeed multiplication by \(p\) is finite \'etale on
the good model, so division points of a local integral section
are unramified. The formal kernel is uniquely \(p\)-divisible.
The image has order \(\#\widetilde A(k_v)[p]\), equal to the
order of the cokernel of Frobenius minus one on \(A[p]\), which
computes unramified cohomology. At unramified places restriction
retains the inertia group, proving the assertion. At a ramified
place as in the statement \(A(L_w)[p]=0\) by the same invariant
argument applied to the decomposition group and good reduction.
The Kummer image upstairs is zero. Local restriction is injective
by inflation--restriction, giving the claim.
\end{proof}

\begin{lemma}[The base descent for conductor 37]\label{base37}
For \(E=E_*\), one has \(E(\Q)[2]=0\) and
\(\dim_{\F_2}\Sel_2(E/\Q)=1\).
\end{lemma}
\begin{proof}
Completing the square gives \(Y^2=x^3-x+1/4\).
Put \(f(Z)=Z^3-4Z+2\), and \(B=\Q(\vartheta)\) for a root of
\(f\). The polynomial is Eisenstein at two and its discriminant
is \(148\). Thus the three nonzero two-torsion points form a
single orbit. The order \(\Z[\vartheta]\) is maximal away from
two by the discriminant and at two by Eisenstein. The field is
totally real. Its Minkowski bound is \(6\sqrt{148}/27<3\).
The unique prime above two is generated by \(\vartheta\),
of norm of absolute value two. Thus the class number is one.

The two-descent map takes values in the kernel of the norm from
\(B^\times/B^{\times2}\) to \(\Q^\times/\Q^{\times2}\). Indeed
\(E[2]\) identifies by the Weil pairing with the norm-one sign
vectors on the three roots. The product map on signs splits by
the diagonal, giving the asserted cohomology description. The
Kummer map on a point away from these roots and infinity is
\(x-\vartheta/2\) by the usual descent pairing, since the
function for a root has divisor twice its point minus twice
infinity and leading coefficient one at infinity. This also
follows by pairing the cocycle of a half point against the
three root points. For local images one can avoid the excluded
finite set by continuity, since multiplication by two has open
image locally.

At every odd prime a nonintegral \(x\) has even valuation by
the equation, and all three differences have that valuation
in the base normalization. For integral \(x\) away from 37
the roots are distinct in reduction. A positive valuation is
possible only at a root in the residue field of the base and
is even by the product formula for \(Y^2\), since the other
factors are units. At 37 there is one simple and one double
root in reduction. The simple root lifts over the base and
the other two roots form a ramified quadratic pair, since
the discriminant has valuation one. For a lift of the double
root the quadratic factor has valuation exactly one, by
completing the square in the monic quadratic whose discriminant
has valuation one. This cannot occur for a point on the curve.
The simple root is handled as before. At two the norm-square
condition forces even valuation since there is only one prime
of residue degree one. Hence every Selmer class is represented
by a unit.

The norm-positive unit square classes have dimension two by
Dirichlet's theorem and the negative norm of \(-1\). At the real
place the signs of the differences in increasing order of the
roots are \(+++\) or \(+--\). The unit \(\vartheta-1\) has
norm one and signs \(--+\), since precisely two roots of \(f\)
are less than one. This cuts the dimension to at most one.
The point \(P=(0,0)\) has signs \(+--\) and hence a nonzero
Kummer image, giving the reverse bound.
\end{proof}

\begin{example}[One generator from its trace]\label{witness13}
Take \(D=\Q(\sqrt{337})\), \(P=(0,0)\), and
\[
 Q=\left(\frac{9+\sqrt{337}}{32},\frac{-101+3\sqrt{337}}{128}\right).
\]
Then \(Q\) is a regular generator of \(E(D)\otimes\Z_2\).
\end{example}
\begin{proof}
The prime 337 is one modulo eight and four modulo 37, so the
required places split. It is also one modulo seven. In
\(\F_{337}[Z]\), put \(r=16Z^2-158Z-155\) and use the polynomial
\(f\) of Lemma~\ref{base37}. Repeated squaring and multiplication give
\[
 Z^{337}-Z\equiv r\pmod f,\qquad
 (-46Z^2+27Z+5)r+(62Z+51)f=1.
\]
Thus \(f\) has no root modulo 337. The line \(y=3x/4-1\)
contains \(-P\) and its other intersections have
\(x^2-9x/16-1/4=0\). They are \(Q\) and its conjugate, so
the trace is \(P\). Apply Proposition~\ref{psel13} with \(s=t=1\).
This example needs no external twist-rank input. The polynomial,
point and character matrix computations through degree 128
are checked in \texttt{checks/bounds13.py}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{regular13}]
Every character of \(D\) corresponds to a positive squarefree
\(d\) supported on the chosen good odd primes and locally square
at two and 37. The primality and Frobenius conditions are those
of \cite[Theorem 4.3 and Example 6.1]{kl13}. The rational twists
have both ranks one. By the Artin factorization
\(L(E/D,s)=\prod_{d\in W_D}L(E^{(d)}/\Q,s)\), including the
local factors, the analytic rank is \(N\). The algebraic rank
was computed in Corollary~\ref{curve13}.

All bad places, two and infinity split. At any remaining ramified
prime the element of order three on \(E[2]\) fixes no nonzero
vector. Thus Proposition~\ref{psel13} applies by Lemma~\ref{base37},
and equality holds. This proves the two module assertions, the
trace assertion and the vanishing of the 2-primary part of
\(\Sha(E/D)\). In fact every rational twist in this product
has trivial 2-primary part as well. Its two-torsion is the same
as that of \(E\), so restriction on cohomology with coefficients
in the two-torsion is injective. A class in its \(\Sha[2]\)
lifts to a Selmer class that restricts to the invariants of
\(\Sel_2(E/D)\) under the twisting identification, since signs
act trivially modulo two. These invariants have dimension one,
which is already accounted for by the rank-one Kummer image
downstairs.

For each rational twist, finiteness of \(\Sha\) follows from the
analytic rank-one theorem of Gross--Zagier and Kolyvagin
\cite{gzk12}. To see finiteness upstairs directly, map a class
over \(D\) to each rational twist by identifying over \(D\)
and corestricting. These maps respect local triviality. On
restricting back and summing over the twists one obtains
multiplication by \(N\), by character orthogonality. On
\(\Sha(E/D)\) this is injective by the 2-primary vanishing.
The group therefore embeds into a finite product of finite groups.
Conversely restrict and add the twisted classes. The composite
in the other order is diagonal multiplication by \(N\). To see
this after restricting to \(D\), project a character class by
each signed orbit sum. Only the matching character survives.
Restriction is injective on the odd-order groups over \(\Q\)
since corestriction after restriction multiplies by \(N\).
Thus the direct sum description follows.

For \(h\ge1\) the Kummer sequence at \(2^h\) gives the stated
regular Selmer module, since the 2-primary obstruction vanishes.
Write \(D_j\) for the nested levels and \(G_j=\Gal(D_j/\Q)\).
A generator of the regular lattice at level \(j+1\) traces
to a generator at level \(j\) by the orbit-sum description.
Any chosen generator below has a preimage which is a generator.
Indeed the trace is surjective and, in regular bases obtained
from one upper generator and its trace, it is the group-ring
projection. Any preimage of a unit has odd augmentation and
is a unit. Modulo two the augmentation ideal is nilpotent,
being generated by the commuting square-zero elements \(g-1\)
for generators \(g\) of \(G_{j+1}\). A unit modulo two lifts
to a unit by completeness. Choose compatible generators
successively. This identifies the inverse limit with
\(\varprojlim_j\Z_2[G_j]\), the asserted completed group ring.

\smallskip\noindent\emph{The integral index.}
For the character \(\chi_d\) of \(G\) corresponding to \(d\),
rational twisted points identify with the \(\chi_d\)-eigenpoints
over \(D\), by descent. Taking these eigenspaces commutes with
tensoring by \(\Z_2\), again by flatness and the kernel
description. There is no 2-primary torsion. In \(\Z_2[G]\) the
eigenlattice has generator \(\sum_g\chi_d(g)g\). Thus the sum
map on completed lattices has matrix the character table, up to
basis changes. With compatible ordering, this is the \(m\)-fold
Kronecker power of
\(\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)\),
which has Smith form \(\operatorname{diag}(1,2)\).
At odd primes the sum is already the full lattice, since
summing the signed orbit sums of a point over all characters
gives \(N\) times that point. The claimed invariant factors
follow, with integral index \(I\) satisfying \(I^2=N^N\),
also for \(N=1\).

\smallskip\noindent\emph{The leading coefficient at two.}
We detail the normalization to avoid losing a power of two in
passing to high rank. The regulator over \(D\) uses the field
height (the absolute N\'eron--Tate height multiplied by \(N\)).
Distinct eigenspaces are orthogonal by Galois invariance, and
each rational generator retains its absolute height under the
twist isomorphism. Hence
\[
 \operatorname{Reg}_{D}(E)
 =N^N I^{-2}\prod_{d\in W_D}\operatorname{Reg}_{\Q}(E^{(d)})
 =\prod_{d\in W_D}\operatorname{Reg}_{\Q}(E^{(d)}).
\]
Let \(\Omega\) be the integral of the absolute minimal differential
on all of \(E(\R)\). The differential of the given equation remains
minimal over \(D\) since it has good reduction away from 37 and
37 splits. All embeddings are real. For each twist the equation
\[
 Y^2=X^3-d^2 X+d^3/4
\]
has differential \(dX/(2Y)\) and discriminant \(37d^6\).
It is minimal at all odd primes by the discriminant valuation.
At two the differential is minimal by the local square condition,
since scaling by the local square root of \(d\) changes the
minimal differential by a unit. The substitution
\(X=dx,\ Y=d^{3/2}(y+1/2)\) over the reals gives
\(\Omega_d=\Omega/\sqrt d\). The quadratic discriminants are \(d\)
since \(d\equiv1\bmod4\). The conductor-discriminant formula gives
\[
 \frac{\Omega^N}{\sqrt{|\operatorname{disc}D|}}
       =\prod_{d\in W_D}\Omega_d .
\]
At 37 the reduction is of type \(I_1\) and the Tamagawa numbers
are one. At a prime dividing \(d\) the rational twist has no
local point of order two, since its two-torsion representation
is unchanged. Its Tamagawa number is odd. Indeed the formal kernel
is pro-odd, and a point of even order in the finite quotient would
give a point of order two by unique divisibility by two in the
kernel. All other finite factors are units. The torsion orders
are odd on both sides.

Consequently the quotient of the analytic leading coefficient
by the BSD expression over \(D\) differs from the product of
the corresponding rational quotients by a rational 2-adic unit.
Here leading coefficient means the Taylor coefficient, including
division by the rank factorial. Each rational quotient is a
2-adic unit by \cite[Theorem 5.1 and Example 6.1(4)]{kl13},
including the base case discussed there. This last step uses
the two base cases for \(E\) and \(E^{(-7)}\). Their conductors
are 37 and \(37\cdot7^2=1813\), since the twisting fundamental
discriminant is prime to 37. Their analytic ranks are one and
zero by \cite[Example 6.1]{kl13}, and Miller's computer-assisted
theorem \cite[Theorems 1.2 and 7.1]{mill13} covers the 2-part
for both. We have not repeated Miller's computation.
It does not determine the odd part of the leading formula.
\end{proof}

\subsection{Translating linear factors by a quadratic field}\label{pairproof14}
Make one fixed rational projective change of variables sending
the conjugate pair to the roots of the minimal polynomial of
an integral generator \(\theta\) of \(\mathcal O_H\).
Such a change exists since each nonrational element of \(H\)
is a rational affine function of \(\theta\). Write \(z=u+v\theta\).
With a sign change of the affine variable if needed the class is
\[
 \left[c\,N_{H/\Q}(z)\prod_{i=1}^r L_i(u,v)\right]
\]
for a nonzero integer \(c\) and pairwise nonproportional integral
linear forms \(L_i\), with \(r\ge2\) even. This convention includes
a branch at infinity. Multiplication of \(z\) by a rational scalar
changes the displayed product by a square.

Choose a rectangle \(\mathcal R\) of positive area in the real
coordinate plane where the quadratic and all linear factors
are nonzero and the real sign has the required value. One can
take directions near a simple rational branch. Choose also
a fixed congruence class of \((u,v)\) modulo an integer \(m_0\)
realizing all finite local classes. Indeed approach that simple
branch at each place, choose the parameter difference of the
desired class divided by the remaining local unit or nonzero
constant, and increase its valuation by an even integer.
Continuity at the resulting nonbranch points and the Chinese
remainder theorem give the congruence after clearing denominators.
We use a closed rectangle and can shrink it throughout.

\begin{lemma}[Many norm values with one prime in the upper window]\label{norm14}
Let \(X=Y^a,\ Z=Y^\alpha\) as in Theorem~\ref{pair14}.
For every split \(p\in(Z,Y]\), at least \(c_0 X^2/p\) points
in \(X\mathcal R\) satisfy the congruence, have norm divisible
exactly once by \(p\), and have every other norm prime at most
\(Z\). The constant \(c_0>0\) is independent of \(p,Y\).
\end{lemma}
\begin{proof}
Choose one prime ideal above \(p\). Put
\(T=\log(X^2/p)/\log Z\). Its range is a compact subinterval
of \((1,\infty)\). Choose a fixed integer \(s\) so large that
\[
 0<\lambda=(T-3/4)/s<\mu=(T-1/4)/s<1
\]
uniformly with a positive margin. Multiply the chosen ideal
by \(s\) prime ideals above distinct split rational primes
in \((Z^\lambda,Z^\mu]\), using just one choice above each.
The sum of reciprocal products of the \(s\) rational primes
over these ordered tuples is bounded below uniformly.
Indeed the prime number theorem for the fixed quadratic field
gives reciprocal sum
\(\tfrac12\log(\mu/\lambda)+o(1)\) by partial summation,
uniformly since \(\lambda\) is bounded below, and repetitions
cost \(o(1)\) by the sum of the reciprocal squares.

The product ideal \(\mathfrak a\) has norm \(n\) between
\(X^2 Z^{-3/4}\) and \(X^2 Z^{-1/4}\). Its intersection with
the congruence is a coset of \(m_0\mathfrak a\), since the
chosen primes avoid \(m_0\) eventually. The lattice of this
ideal has covolume \(m_0^2n\) in the integral basis. A nonzero
vector has length \(\gg\sqrt n\) by divisibility of its norm.
The two successive minima are therefore \(\asymp\sqrt n\)
by Minkowski's second theorem. Independent vectors of these
sizes span a parallelogram of diameter \(O(\sqrt n)\) and area
\(O(n)\), giving \(\gg X^2/n\) points of any translate in the
rectangle since \(\sqrt n=o(X)\).
The remaining norm after division by \(n\) is at most
\(O(Z^{3/4})<Z\) in absolute value. In particular \(p\) occurs
just once. Each norm has only boundedly many prime factors
larger than \(Z^\lambda\) by its size, so multiplicity in the
tuple sum is bounded. Summing proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pair14}]
For any fixed integer \(J_0>0\) take nonzero
\(x_1,\ldots,x_{J_0}\in\mathcal O_H\) congruent to one modulo
\(m_0\) and lying in a narrow cone around the positive scalar
direction. Use \(x_j z\) to denote the integral coordinate vector
of the product. The \(rJ_0\) forms \(L_i(x_j z)\) can be made
pairwise nonproportional. For a nonzero functional \(L_i\) the
map from \(x\) to \(L_i(x\,\cdot)\) is a rational isomorphism
to the dual space, by invertibility of every nonzero field
multiplier. Consequently a forbidden proportionality excludes
only a line at each choice. A lattice coset in the cone escapes
finitely many lines. By continuity choose the cone so that the
real signs on \(\mathcal R\) are preserved. Denote the multiplied
vectors by \(z_j\).

Count on the full rectangle \(X\mathcal R\) without congruence.
Let \(B_j(z)\) indicate that all the \(|L_i(z_j)|\) have prime
factors at most \(Z\). Write \(\rho\) for the Dickman function
and \(\beta=\rho(a/\alpha)^r>0\). With uniform measure on the
integral points, Lachand's theorem \cite[Theorem 1.1]{lach12}
gives
\[
 \mathbb E B_j=\beta+o(1),\qquad
 \mathbb E B_j B_k=\beta^2+o(1)\quad(j\ne k).
\]
Indeed change signs to make the forms positive and take the
ambient size \(N=\lceil C X\rceil\) with fixed \(C\) covering
all variables and values. Its smoothness parameter
\(\log N/\log Z\) tends to \(a/\alpha\), so the uniform version
of that theorem and continuity give the claims. The forms are
fixed before \(X\) varies. Chebyshev's inequality bounds the
number of points where all tests fail by
\[
              (C_1/J_0+o_{J_0}(1))X^2
\]
with \(C_1\) independent of \(J_0\). This estimate holds also
for the failures in any subset, without assuming independence
from the norm.

Apply Lemma~\ref{norm14} for each split \(p\) in the window.
The sets obtained are disjoint by uniqueness of the upper
prime. Multiplication by any \(x_j\) changes the norm by a
fixed nonzero factor and preserves the congruence. Thus a
passing vector yields the required local data and odd support
above \(Z\). We verify that enough distinct classes survive.

For fixed \(J_0\) we may discard \(o(X^2)\) vectors and then
an arbitrarily small fixed fraction of \(X^2\) so as to ensure
bounded class multiplicity. Here are details. All multiplied
vectors lie in a fixed box of side \(O_{J_0}(X)\), with
\(|L_1(z_j)|\asymp_{J_0} X\). Discard those with coordinate gcd
exceeding a fixed \(D_0\). Summing over common divisors costs
\(O_{J_0}(X^2/D_0)\) by the box count. For a number
\(0<\kappa<1/4\), the sum of logarithms of prime factors at
most \(X^\kappa\), with multiplicities, of
\(\left|N(z_j)L_1(z_j)\right|\), summed on the box away from
zeros, is
\[
             O_{J_0}(\kappa X^2\log X+X^2+X^{1+\kappa}\log X).
\]
For a primitive linear factor each prime power \(q^e\) costs
\(O_{J_0}(X^2/q^e+X)\) points by solving for one coordinate.
The content costs \(O_{J_0}(X^2)\) in total. For norms count
membership in the powers of either prime ideal over \(q\).
An ideal of norm \(n\ll_{J_0} X^2\) contributes
\(O_{J_0}(1+X^2/n)\) by separation, and larger norms need
not be considered. Weight the terms by the logarithm of the
prime ideal norm. The bound follows by geometric summation
and \(\sum_{q\le U}(\log q)/q\ll 1+\log U\) over primes.
Consequently the small-prime part exceeds \(X^{1/2}\) on at
most \(O_{J_0}(\kappa X^2)+o_{J_0}(X^2)\) vectors.

No prime \(q>X^\kappa\) can divide two different factors once
the gcd is bounded and \(X\) is large, by the fixed nonzero
resultants. We discard the vectors with \(q^2\) dividing
a linear factor at cost \(O_{J_0}(X^{2-\kappa}+X^{3/2})\) by
the preceding congruence count with \(q\ll_{J_0}\sqrt X\).
For the norm, an inert prime would divide both coordinates
and the ramified primes are fixed. At a split prime the two
ideals cannot both divide the vector, so membership in a squared
ideal is necessary. Summing \(O_{J_0}(1+X^2/q^2)\) for
\(q\ll_{J_0}X\) costs \(o(X^2)\).

For each remaining class choose one multiplied representative.
Mark all prime factors exceeding \(X^\kappa\) of its norm and
first linear factor. There are boundedly many, their product
is \(\gg_{J_0} X^{5/2}\), and each occurs to odd order in
the full product. For every other representative of the same
class each marked prime specifies one of at most \(r+2\)
projective roots modulo that prime. Two representatives with
the same assignments have determinant divisible by the marked
product, hence zero since the determinant is \(O_{J_0}(X^2)\).
The coordinate gcd bound leaves at most \(2D_0\) vectors on
each rational line. Each multiplied vector has at most \(J_0\)
preimages with a selected multiplier. This proves bounded
multiplicity, and the finitely many exceptional directions in
Lemma~\ref{gram8} cost only boundedly many more vectors.

Given \(\eta>0\), take \(J_0\) large, then \(D_0\) large and
\(\kappa\) small. The combined losses above are less than
\(\eta c_0 X^2/2\) for all large \(X\). Thus except on a set
of \(p\) of reciprocal sum at most \(\eta\), at least
\(c_0 X^2/(2p)\) vectors survive for each \(p\).
The final parameter height is bounded by \(C_2 X\) for a
fixed \(C_2\) depending on these choices and the coordinate
change. To achieve the stated height \(X\), start instead
with rectangle \((X/C_2)\mathcal R\), enlarging \(C_2\) if
necessary. All estimates then have \(X/C_2\) as scale.
The norm lemma is unchanged in its lower constant, since
\(T\) shifts by \(o(1)\) and the original compact interval
can be slightly enlarged in advance. The Dickman parameter
has the same limit. This proves the \(c_\eta\) assertion.
As \(X^{-\epsilon}<c_\eta\) eventually, let \(\eta\) decrease
after taking the upper limit to get the little-oh assertion.

For the upper bound a primitive representative of height \(O(X)\)
reduces to one of the fixed number of roots modulo \(p\), costing
\(O(X^2/p+X)=O(X^2/p)\) pairs by congruences. Finally the total
reciprocal mass of split primes in the window tends to
\(\tfrac12\log(1/\alpha)\). Choose \(\eta\) below this and
sum the lower bound over the disjoint classes. Taking
\(a\ge\max(2,1/\delta)\) proves the first claim, since
\(Y\le X^\delta\) and the total number of parameters is
\(O(X^2)\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{jumps14}]
Choose a finite Galois extension of \(\Q\) containing \(B\),
\(K\) and the coordinates of all torsion over multiquadratic
extensions of \(K\) for all targets, as in the proof of
Theorem~\ref{fast13}. Place in a rational splitting set all
places below those specified and one detecting prime per
quadratic subfield of this Galois extension. The rational
multiquadratic compositum split at this set is linearly
disjoint from the auxiliary extension since a nontrivial
intersection would contain a quadratic field.
Use the flag of rational square classes supported on successive
prime prefixes and trivial at those places, then compose with
\(K\). The degrees, disjointness, splitting and torsion
assertions follow. Each sufficiently late rational prime
adds exactly one dimension. Indeed the local tests impose
finitely many linear conditions, so among the first \(n\)
primes the dimension is \(n+O(1)\), increasing by at most one
per prime. Fill any initial gap.

At any step ending at \(p\), the classes counted by \(M_p\)
are new. They remain distinct over \(K\) by disjointness.
The rational rank lower bounds persist by base change. For
fixed \(D\) choose \(2a-1>D+1\) and \(\epsilon>0\) small
enough that \(a(2-\epsilon)-1>D\). Since \(b(p)\le p+1\),
the second conclusion of Theorem~\ref{pair14} gives the
assertion after taking the finite union of exceptional sets.
For total growth, by the step ending at \(p\) the first
conclusion with \(X=p^a\) and \(\delta=1/a\) already gives
\(\gg_a p^{2a}\) distinct contributing characters for any
fixed \(a\ge2\). Summing their ranks and choosing \(2a>D\)
finishes the proof.
\end{proof}

\subsection{An exact product and two compatible examples}\label{twinproof14}
Here the integral argument of Theorem~\ref{regular13} is useful
even at odd primes. We state the comparison for general rank.
The normalization of the leading coefficient includes division
by the factorial of the analytic rank.

\begin{proposition}[Products of leading coefficient quotients]\label{prod14}
Let \(A/\Q\) be an elliptic curve with \(A(\Q)[2]=0\). Let
\(D/\Q\) be multiquadratic, \(G=\Gal(D/\Q)\), \(N=2^m=[D:\Q]\).
Assume that infinity, two, three and all bad primes split
completely and \(\widetilde A(\F_q)[2]=0\) at every ramified
prime \(q\). Suppose that every rational twist indexed by
\(W_D\) has both ranks equal to
\(s=\dim_{\F_2}\Sel_2(A/\Q)\) and finite Tate--Shafarevich
group. Then
\[
 \mathcal B(A/D)=\prod_{d\in W_D}\mathcal B(A^{(d)}/\Q),
 \qquad
 \Sha(A/D)\simeq\bigoplus_{d\in W_D}\Sha(A^{(d)}/\Q)
\]
and the latter groups have odd order. All the point, integral
index and Selmer conclusions of Theorem~\ref{regular13} hold
with free rank \(s\) over the indicated group rings and with
each binomial multiplicity multiplied by \(s\). These assertions
also hold on all subfields. The full leading coefficient
formula over every subfield is equivalent to its validity on
all the rational twists. The same equivalence holds prime by
prime whenever the quotients are rational.
\end{proposition}
\begin{proof}
The character decomposition and Artin formalism give both
ranks \(sN\). Proposition~\ref{psel13} is an equality and
applies on every subfield. It gives the regular lattice with
\(s\) copies, the trace assertion and vanishing of the 2-primary
obstruction. For each rational twist restriction of its residual
Selmer group into the invariants upstairs is injective as in
Theorem~\ref{regular13}, and the dimension \(s\) is exhausted by
the point image. Hence the 2-primary obstruction vanishes there
as well. The two signed restriction and corestriction maps in
that proof compose to multiplication by \(N\) in both directions,
giving the displayed isomorphism. Applying the same signed sums
to torsion points gives
\[
 \# A(D)_{\tor}=\prod_{d\in W_D}\# A^{(d)}(\Q)_{\tor},
\]
since the torsion orders are odd. Kummer theory now gives all
finite-precision Selmer groups. Along a nested tower one can
lift compatible regular bases by the argument of
Theorem~\ref{regular13}, applied to the determinant of the
change of basis over the commutative group rings.

The signed lattice inclusion after completion at two is the
direct sum of \(s\) copies of the character matrix. At odd primes
the signed projections split the lattice integrally. Thus its
index has square \(N^{sN}\). Orthogonality of the character spaces
and normalization of heights contribute exactly the same factor
to the determinant of the height pairing before division by
the index squared. This gives equality of the regulator upstairs
and the product of the rational regulators, including rank zero.

Represent each class by a positive squarefree \(d\). Then
\(d\equiv1\bmod8\) and its prime factors are ramified in \(D\)
and at least five. A global minimal invariant differential for
\(A\) stays minimal over \(D\) by good reduction or complete
splitting. For its twist the differential scaled by \(1/\sqrt d\)
under the real identification is minimal. Indeed, away from two
and three use a minimal short equation and the change of variables
of weights two and three with factor \(\sqrt d\). Its discriminant
is multiplied by \(d^6\). At a prime of \(d\) the new discriminant
valuation is six and therefore minimal. Elsewhere at good primes
it is zero, and at bad places the local twist is trivial by a
unit square. At two and three use this last argument directly
on a minimal equation. As a result, the real period of the twist
is \(\Omega_A/\sqrt d\), integrating over all components. The
product of the \(d\)'s is \(|\operatorname{disc}D|\) by the
conductor-discriminant formula, giving precisely the period
factor \(\Omega_A^N/\sqrt{|\operatorname{disc}D|}\).

Each originally bad place contributes the \(N\)-th power of
its Tamagawa number on both sides. At a prime \(q\mid d\)
write the good short equation as \(y^2=x^3+a_4x+a_6\) and
\(d=q u\). The twisted cubic has coefficients
\(q^2u^2a_4,q^3u^3a_6\). The cubic in the \(I_0^*\) step of
Tate's algorithm \cite{tate14} is
\(X^3+\bar u^2\bar a_4 X+\bar u^3\bar a_6\). It is separable
with no rational root by the reduction hypothesis. Thus its
Tamagawa number is one, since it is one plus the number of
residual roots. This establishes equality of every factor
in the product. The leading Taylor coefficients multiply by the
factorization of the \(L\)-functions. Conversely use first the
rational base and then each quadratic subfield to recover the
individual twist quotients by division. This proves both
equivalences.
\end{proof}

\begin{lemma}[The base descent for conductor 243]\label{base24314}
The curve \(E_\diamond\) has no rational point of order two
and \(\dim_{\F_2}\Sel_2(E_\diamond/\Q)=1\).
\end{lemma}
\begin{proof}
Complete the square to get \(Y^2=x^3-3/4\).
The two-torsion abscissae are the halves of the roots of
\(X^3-6\), an irreducible cubic. For a root \(\xi\), the
field \(M=\Q(\xi)\) has ring of integers \(\Z[\xi]\), since
the polynomial discriminant is \(-972\) and it is Eisenstein
at both two and three. The Minkowski bound is
\(8\sqrt{972}/(9\pi)<9\). The unique primes above two and
three are principal, by the norms \(-2\) and \(6\) of
\(\xi-2\) and \(\xi\). The only root modulo five is one
and the norm of \(\xi-1\) is five. Modulo seven the three
roots are \(3,5,6\), with the prime at six generated by
\(\xi+1\) and that at three principal by
\(N(\xi-3)=-21\) and principality above three. The third is
then principal by the product relation. This accounts for
every prime ideal of norm below nine, so the class number is one.

As in Lemma~\ref{base37}, the Kummer image is represented by
\(x-\xi/2\) with square norm. The unique prime above each of
two and three has residue degree one, so the square norm
forces even valuation at both. At any other prime, negative
valuation of \(x\) is even by the equation, and for integral
\(x\) a positive order of the difference can occur only at the
single degree-one prime corresponding to the simple root
\(2x\) in the residue field. It is again even by the norm
condition. Thus the Selmer classes are represented by units.
There is one real embedding and one complex pair. Dirichlet's
theorem gives dimension two for units modulo squares, and the
norm of \(-1\) is negative. This leaves dimension at most one.
For the lower bound, \((1,0)\) has infinite order. Indeed at
five the group has order six by the bijectivity of cubing,
and at seven it has order twelve by direct evaluation.
Reduction bounds the torsion order by six (the residual
characteristics are distinct and each is prime to the other
order). The cubic excludes two-torsion and the tangent at
\((1,0)\) has slope three, giving doubling abscissa seven,
so the point does not have order three. The Kummer sequence
now gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{twin14}]
The model of conductor 243 is the first curve in the
indicated class \cite{crem14}. Use the verification of the
Heegner logarithm condition in \cite[Example 6.2, Table 1,
Remark 6.3]{kl13} for \(243\mathrm a1\) with the auxiliary
field \(\Q(\sqrt{-23})\). This is an external computation.
In particular both two and three split in that field.
Theorem 4.3 there gives both ranks one for every positive
squarefree product of good odd primes split in the auxiliary
field, of Frobenius order three on the two-torsion, and locally
square at two and three. Indeed this is a product congruent
to one modulo four whose character is trivial on \(-243\).
The base rank is one by the preceding lemma.
For \(37\mathrm a1\) use the same verification as in
Corollary~\ref{curve13}. In either construction discard
\(2,3,37\) and enforce local squareness there. These are
among the allowed fixed local conditions.

The two-division field for \(E_\diamond\) has group \(S_3\)
and quadratic subfield \(\Q(\sqrt{-3})\), by the irreducible
cubic and its discriminant. It is disjoint from
\(\Q(\sqrt{-23})\). This gives density \(1/6\) for its prime
set. For the pair the two \(S_3\) fields are linearly disjoint.
A nontrivial common Galois quotient would give the same
quadratic subfield, whereas the other discriminant class is
37. Their compositum has maximal abelian subfield generated
by these two square roots, by abelianization. The classes of
\(-7,-23\) are independent modulo those of \(37,-3\), so
the two additional splitting conditions are independent as
well. Chebotarev gives joint density
\((2/6)^2(1/2)^2=1/36\).

Apply Theorem~\ref{every13} with this prime set, starting
with \(J=\Q\). For a prescribed old field generated by a
finite subset of tower generators, multiply by any old
character and remove squares. The support and the local
square conditions persist, so the same input applies to the
finite list of old twists. Every ramified prime acts on the
original two-torsion with order three, hence fixes no nonzero
vector. Each rational twist has finite Tate--Shafarevich group
by \cite{gzk12}. Apply Lemmas~\ref{base37} and \ref{base24314}
and Proposition~\ref{prod14} with \(s=1\). This proves the
theorem, retaining the count and strict support threshold of
Theorem~\ref{every13} for the counted families.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cm14}]
All the rational twists of \(E_\diamond\) have geometric
\(j\)-invariant zero and thus complex multiplication. The
preceding proof verifies analytic rank one for each twist.
Under the stated rational input each factor of the product
in Theorem~\ref{twin14} is one. No assertion about analytic
rank greater than one over \(\Q\) is needed.
\end{proof}

\subsection{A dyadic criterion for integral normal bases}\label{normalproof15}
We first give the group-ring calculation. If \(G\) is elementary
abelian of order \(N=2^m\), choose a basis \(g_1,\ldots,g_m\).
Identify a character with the subset \(T\) of indices on which
it takes the value \(-1\). Write \(\chi_T\) for this character
and \(e_T=\sum_{g\in G}\chi_T(g)g\) for the integral character
sum. Thus \(e_T^2=N e_T\). The map that evaluates elements of
\(\Z_2[G]\) at all characters is injective by orthogonality.

\begin{lemma}[Dyadic gluing]\label{glue15}
Let \(L\) be a free abelian group of rank \(N\) with \(G\)-action
and a specified \(\Z_2[G]\)-isomorphism
\(L\otimes\Z_2\simeq\Z_2[G]\). For each \(T\) choose a generator
\(P_T\) of the integral \(\chi_T\)-eigenlattice. Its image is
\(u_T e_T\) with \(u_T\in\Z_2^\times\). Choose the sign of \(P_T\)
making \(u_T\equiv1\bmod4\). There exists an integral normal basis
precisely when, for every subset \(U\subseteq\{1,\ldots,m\}\)
of size at least three,
\[
 \prod_{T\subseteq U}u_T^{(-1)^{|U|-|T|}}\equiv1\bmod 2^{|U|}.
\]
When the conditions hold, the class \(N^{-1}\sum_T P_T\) generates
one. In particular the test is automatic for \(m\le2\), or whenever
all the \(u_T\) agree modulo \(2^m\).
\end{lemma}
\begin{proof}
Commutation of kernels with flat base change identifies each
completed eigenlattice with \(\Z_2 e_T\), giving the claimed
unit. A normal generator \(Q\) must satisfy \(e_T Q=\pm P_T\)
since that equality holds for the corresponding eigenlattices
in the regular module. As \(\sum_T e_T=N\), every candidate
is consequently \(N^{-1}\sum_T\varepsilon_T P_T\), with
\(\varepsilon_T=\pm1\). Such a candidate generates after localization
at each odd prime because the \(e_T/N\) are then integral orthogonal
idempotents summing to one. At two its evaluations in the chosen
coordinates are \(\varepsilon_T u_T\). These evaluations give
a generator precisely if they come from a unit of \(\Z_2[G]\).
An integral element with odd augmentation is automatically a unit,
by the nilpotence of the augmentation ideal modulo two and
completeness. Membership in \(L\) and equality of the generated
lattice with \(L\) can both be tested at all primes, by taking
coordinates and the determinant in an integral basis.

For arbitrary units \(v_T\), put
\(b_U=\prod_{T\subseteq U}v_T^{(-1)^{|U|-|T|}}\).
Multiplicative inclusion-exclusion gives \(v_T=\prod_{U\subseteq T}b_U\).
The tuple \((v_T)_T\) occurs as evaluations of a unit precisely if
\(b_U\equiv1\bmod2^{|U|}\) for all nonempty \(U\).
Indeed, set \(y_U=\prod_{i\in U}(1-g_i)\). It evaluates to
\(2^{|U|}\) on supersets of \(U\) and zero elsewhere. Sufficiency
follows by multiplying the scalar \(b_\varnothing\) and the units
\[
             1+\frac{b_U-1}{2^{|U|}}y_U.
\]
For necessity divide by the scalar and then remove these factors
in order of increasing size. At \(U\) all evaluations on proper
subsets have become one and the current evaluation at \(U\)
is \(b_U\). The \(y_V\), including \(y_\varnothing=1\), form
an integral basis by triangular expansion in the group basis.
In that basis the current unit has constant coefficient one
and coefficients zero on all nonempty proper subsets of \(U\),
successively by evaluation on these subsets. Thus \(b_U-1\) is
divisible by \(2^{|U|}\), and the factor can be removed.

Changing the signs of the \(u_T\) changes each \(b_U\) by a sign
only. With the prescribed orientation each \(b_U\) already equals
one modulo four. Consequently if any signing works, the prescribed
one works in every degree, since minus one is distinct from one
modulo four. The last assertions follow by cancellation in the
product for \(b_U\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{normal15}]
We give the details of the simultaneous selection. Choose successively
distinct primes \(q_i\) of good reduction for both original curves,
outside \(S\) and unramified in the normal closure of \(B\), with
the following properties.
\begin{itemize}
\item Frobenius has order three on the two-torsion of each curve.
\item Each \(q_i\) is one modulo eight, \(3,7,23,37\), every
odd finite prime in \(S\), and every \(q_j\) with \(j<i\).
\end{itemize}
Indeed the Galois group of the compositum of the two division
fields at two is \(S_3\times S_3\) by Theorem~\ref{twin14} and
its proof. A pair of three-cycles lies in its commutator subgroup,
hence fixes the intersection with any cyclotomic field. It extends
acting trivially on the cyclotomic field of the required modulus.
Chebotarev applies at each finite stage. In particular every chosen
prime splits in the two auxiliary quadratic fields of Kriz and Li.
By quadratic reciprocity the \(q_i\) are pairwise local squares
at one another.

Let \(E'\) denote either original curve. Every squarefree product
\(e\) of these primes, including one, yields a rational twist
of both ranks one, by the proof of Theorem~\ref{twin14}.
Every finite field cut out by their square classes satisfies the
hypotheses of Proposition~\ref{prod14} for \(E'\) with \(s=1\),
by the two base descents. In particular \(\Sha(E'^{(e)}/\Q)\)
is finite of odd order. Fix an embedding of the resulting infinite
extension in \(\Q_2\), possible by complete splitting, and use it
for all local twist identifications. The pro-two completion
\(\widehat{E'(\Q_2)}=\varprojlim_n E'(\Q_2)/2^n E'(\Q_2)\)
is free of rank one over \(\Z_2\). Indeed the two-torsion cubics
in Lemmas~\ref{base37} and~\ref{base24314} are Eisenstein at two.
An open formal subgroup is isomorphic to \(\Z_2\), and the inverse
image of the two-primary part of its finite quotient is a torsion-free
finitely generated pro-two group of rank one. Its odd index does
not affect the completion.

For any such finite field \(L\), localization at all dyadic places
induces an isomorphism
\[
 E'(L)\otimes\Z_2\longrightarrow
                  \prod_{v\mid2}\widehat{E'(L_v)} .
\]
Both sides are free of rank one over \(\Z_2[\Gal(L/\Q)]\),
the first by Proposition~\ref{prod14} and the second by splitting.
A map between these regular modules is invertible if it is nonzero
on invariants modulo two. Indeed multiplication by a group-ring element
acts on the constant orbit sum by its augmentation. The invariant
lattice on the left is the base completion, and reduction of its
generator spans the invariants modulo two, as is seen in the
regular basis. The respective points \((0,0)\) and \((1,0)\)
have nonzero dyadic image modulo two. The duplication formula
after completing the square would otherwise give a root in
\(\Q_2\) of \(X^4+2X^2-2X+1\) or \(X^4-4X^3+6X+3\),
respectively. Such a root is integral by monicity. At even arguments
each polynomial is odd, and at odd arguments it is two modulo four.
This proves the localization assertion directly, in agreement
with the strict Selmer calculation of \cite[Corollary 9.4]{selmer}.

Choose one generator of the dyadic completion of \(E'(\Q_2)\).
The image of a rational generator of \(E'^{(e)}(\Q)_{\rm fr}\)
in this coordinate has scalar \(u_{E',e}\in\Z_2^\times\).
To see this, take \(L=\Q(\sqrt e)\) in the isomorphism just proved
and restrict to the signed eigenspace. Its integral points descend
to the twist, and flatness gives the same assertion upon completion.
Each local component of a generator of a signed eigenlattice of
the regular module has unit coordinate. Choose the rational sign
so that this scalar is one modulo four.

Color the finite nonempty subsets \(I\) of the positive integers
by the pair of residues of \(u_{E',\prod_{i\in I}q_i}\) modulo
\(2^{\max(h,2)}\). By \cite[Theorem 2]{baum15} there are infinitely
many pairwise disjoint nonempty finite blocks all of whose nonempty
finite unions have the same color. Divide these blocks into two
infinite lists. The first gives the products whose square roots
generate \(D_\infty\). The second gives the set \(\mathcal C\) of
all nonempty finite products of its block products. The private
prime supports give independence over the normal closure of \(B\).
The prescribed congruences give the splitting at \(S\).

Fix \(c\in\mathcal C\) and a finite \(D\subset D_\infty\).
For \(A=E'^{(c)}\), every twist indexed by \(W_D\) has both
ranks one and finite odd Tate--Shafarevich group, since its
parameter is a product of the original primes. In particular
\(\dim_{\F_2}\Sel_2(A/\Q)=1\) by Kummer theory, with no rational
two-torsion. The new bad primes dividing \(c\) split in \(D\)
by the pairwise square conditions. At primes ramifying in \(D\)
the two-torsion action is unchanged by twisting. Thus
Proposition~\ref{prod14} gives the product and all stated rank
and finiteness assertions for \(A\).

The dyadic localization isomorphism for \(A/D\) also follows by
taking the negative eigenspace for \(D(\sqrt c)/D\) in the one
for \(E'/D(\sqrt c)\). Indeed the negative points identify with
the twisted points by descent, and on the split dyadic factors
one takes pairs \((x,-x)\). No division by two is needed.
Thus the dyadic coordinates of the primitive eigenvectors \(P_d\)
in \(A(D)_{\rm fr}\) for \(d\in W_D\) are \(u_{E',cd}\), up to
the signs fixed by orientation. Identify the local regular module
by the chosen dyadic place and its translates, so the evaluation
of a signed orbit sum has the prescribed component at this place.
Here the class \(d\) is represented by the corresponding product
of blocks and is coprime to \(c\). For the identification of
primitive generators modulo torsion, the possible index is
a power of two by the signed orbit sum, and completion at two
gives equality by descent and the absence of two-primary torsion.
All \(cd\), including \(c\), correspond to nonempty unions of
blocks. Their colors agree. Lemma~\ref{glue15} now applies when
\([D:\Q]\le2^h\), and gives
\(Q_D=[D:\Q]^{-1}\sum_{d\in W_D}P_d\).
The orientations use the same embedding and generator for all
\(D\). Consequently trace kills the summands outside \(W_F\)
and multiplies the others by \([D:F]\), proving compatibility.

Finally if two different parameters \(c,c'\) gave isogenous curves
over \(D_\infty\), over \(D_\infty(\sqrt{cc'})\) a nonzero
endomorphism of \(E'\) would transform by the nontrivial sign
of this quadratic extension. It is quadratic by disjoint support
of the two lists. All endomorphisms defined over a real field are
integer multiplications. On complex uniformization they act by
a scalar preserving the period lattice, and a real scalar has
a scalar matrix in a real basis of periods, hence is integral.
Here the extension is totally real, so the required sign is
impossible.
\end{proof}

\subsection{Transferring a density-one set to all characters}\label{transferproof15}
Here a change of weights removes the excess multiplicity of one
character without any uniformity hypothesis on exceptional twists.

\begin{proof}[Proof of Theorem~\ref{transfer15}]
Let \(V=\F_2^w\). Use a positive squarefree integer \(n_\lambda\)
for each nonzero linear functional \(\lambda\) on \(V\), with
all these integers pairwise coprime. Put
\[
 n=\prod_{\lambda\ne0}n_\lambda,\qquad
 d_x=\prod_{\lambda(x)=1}n_\lambda\quad(x\in V).
\]
We allow each \(n_\lambda\) to lie in a prescribed unit class
\(a_\lambda\bmod M\) with \(a_\lambda\equiv1\bmod4\).
Taking all classes one gives the theorem. Let \(\omega(n)\) be
the number of prime factors and \(H=\log\log Y\). Weight a tuple
by \(k^{-\omega(n)}\). For a fixed \(x\ne0\) write \(n=d_x e\).
Each prime of \(d_x\) can be assigned to \(k\) labels and each
prime of \(e\) to \(\nu-k\) labels. Ignoring the congruences,
the total weight for fixed coprime squarefree \(d_x,e\) is therefore
\[
                   (z-1)^{\omega(e)}.
\]
We use \(0^0=1\). Uniformly when \(d_x>Y^\theta\), the weight
with \(n\le Y\) and \(d_x\in\mathcal E\) is bounded by
\[
 \sup_{t\ge Y^\theta}\frac{\#(\mathcal E\cap[1,t])}t
 \cdot Y\prod_{p\le Y}\left(1+\frac{z-1}{p}\right)
       =o\!\left(Y(\log Y)^{z-1}\right)
\]
by Mertens' theorem. We may sum this over the fixed \(\nu\)
choices of \(x\). The same proof permits distinct exceptional
sets for different \(x\).

We next construct tuples of total weight
\(\gg Y(\log Y)^{z-1}\), with \(Y/2<n\le Y\), \(d_x>Y^\theta\)
for every nonzero \(x\), and \(\omega(n)=zH+O(H^{2/3})\).
Choose \(\theta/k<\gamma<1/\nu\). For each of the first
\(\nu-1\) labels take a dyadic interval \([Z_\lambda,2Z_\lambda)\)
with \(Z_\lambda\ge Y^\gamma\), subject to
\(\prod_{\lambda\ {\rm first}}2Z_\lambda\le Y^{1-\gamma}/2\).
There are \(\gg(\log Y)^{\nu-1}\) choices by taking each exponent
in a sufficiently short fixed interval above \(\gamma\) on the
logarithmic scale. For \(\nu=1\) the empty choice suffices.
After the first \(\nu-1\) integers have been chosen let \(P\) be
their product. Use the interval \((Y/(2P),Y/P]\) for the last.
Every lower endpoint is at least \(Y^\gamma\).

For a sufficiently small fixed \(\epsilon>0\) assign each prime
\(p\le Y^\epsilon\), \(p\nmid M\), either to no label or to a
single label. Denote the resulting products by \(s_\lambda\)
and their product by \(s\). The sum of the weights
\(k^{-\omega(s)}/s\) is
\[
 \prod_{\substack{p\le Y^\epsilon\\p\nmid M}}(1+z/p)
                   \asymp(\log Y)^z.
\]
After normalization, prime selections are independent with
probabilities \(z/(p+z)\). Therefore \(\omega(s)\) has mean
\(zH+O(1)\) and variance \(O(H)\), and the mean of \(\log s\)
is \(O(z\epsilon\log Y)\) by the usual prime sum estimate.
Chebyshev's and Markov's inequalities retain a fixed positive
fraction of the weight with
\(s\le Y^{\gamma/3}\) and \(|\omega(s)-zH|\le H^{2/3}\).
Here we first choose \(\epsilon<\gamma/3\) small enough for
the logarithmic bound and then take \(Y\) large.

Complete \(n_\lambda=s_\lambda q_\lambda\) by a distinct prime
\(q_\lambda\equiv a_\lambda s_\lambda^{-1}\bmod M\).
The prime number theorem in fixed progressions gives
\(\gg Z_\lambda/(s_\lambda\log Y)\) choices for each of
the first labels and \(\gg Y/(P s_\lambda\log Y)\) for the
last. The scaled lower endpoints are at least \(Y^{2\gamma/3}\),
so any fixed finite exclusions and the earlier completion primes
are harmless. Since \(P\le\prod_{\lambda\ {\rm first}}2Z_\lambda\),
we obtain \(\gg Y/(s(\log Y)^\nu)\) tuples per choice of intervals
and assignment. Each completion prime is recovered as the sole
prime exceeding \(Y^\epsilon\) in its label. The intervals for
the first labels are disjoint across dyadic choices. Thus the
weighted count, including the constant factor \(k^{-\nu}\)
for the completions, is at least a constant times
\[
           (\log Y)^{\nu-1}\frac{Y}{(\log Y)^\nu}(\log Y)^z .
\]
Every \(d_x\) for \(x\ne0\) uses \(k\) labels and exceeds
\(Y^\theta\). Removing the exceptional tuples leaves this order
as a lower bound. Each remaining tuple contributes at most
\(k^{-zH+O(H^{2/3})}\) in weight. Removing the weights gives
the asserted exponent.

The classes \(d_x\) define a linear injection of \(V\) into the
square classes by the nonempty coprime supports. Their square roots
generate \(D\). The discriminants of the quadratic subfields are
the \(d_x\) for \(x\ne0\), because each is one modulo four.
Their product equals \(n^k\), proving the discriminant formula.
The map \(x\mapsto d_x\) is determined by a choice of ordered
basis in \(W_D\), and each ramified prime recovers its label by
its valuation parities on that basis. Thus the multiplicity from
a field is bounded solely in terms of \(w\).

For sharpness take
\[
 \mathcal E=\{d\ge16:\ \omega(d)>\log\log d+(\log\log d)^{2/3}\}.
\]
Here and below \(d\) is an integer. For completeness, on the
integers through \(U\), the mean of \(\omega\) is
\(\log\log U+O(1)\) by summing \(\lfloor U/p\rfloor/U\).
Its second moment is at most this mean plus
\((\sum_{p\le U}1/p)^2\), by counting multiples of \(pq\)
for distinct primes. The variance is \(O(\log\log U)\).
Ignore \(d\le\sqrt U\) and apply Chebyshev's inequality on the
full interval with threshold differing from the mean by at
least \(\tfrac12(\log\log U)^{2/3}\). This proves density zero.

Any field in the assertion has such a description with labels
possibly empty, by taking its ordered basis and valuation parities.
Indeed the positive representatives prime to two are determined
by those parities. In the shell each \(d_x\le n\le Y\).
Consequently \(k\omega(n)=\sum_{x\ne0}\omega(d_x)
\le\nu(H+O(H^{2/3}))\). There are at most
\(\nu^{\omega(n)}\) assignments at each squarefree \(n\).
Writing \(\mu\) for the M\"obius function, the count is therefore
\[
 \le k^{zH+O(H^{2/3})}
           \sum_{n\le Y}\mu^2(n)z^{\omega(n)}
 \ll k^{zH+O(H^{2/3})}Y(\log Y)^{z-1}.
\]
Indeed insert \(\log n=\sum_{p\mid n}\log p\) on squarefree
integers. The resulting sum is bounded by
\(O_z(Y\sum_{s\le Y}\mu^2(s)z^{\omega(s)}/s)
=O_z(Y(\log Y)^z)\) by Chebyshev's prime bound and Mertens'
theorem. Divide by \(\tfrac12\log Y\) above \(\sqrt Y\) and
use the reciprocal sum below. This proves sharpness.
\end{proof}

\begin{corollary}[Simultaneous exterior profiles]\label{profile15}
Fix a multiquadratic \(J/\Q\), a finite list of rational elliptic
curves \(A\), and \(B/\Q\) finite. In Theorem~\ref{transfer15}
one may enlarge \(M\) by any fixed multiple, requiring that it
contain the conductors of all \(A^{(c)}\), \(c\in W_J\), as
divisors. For nonzero \(x\in V=\F_2^w\), use the character labels
\(d_x\) of the proof, with any of its prescribed unit classes
\(a_\lambda\equiv1\bmod4\). The congruence of \(d_x\) is then
\(\prod_{\lambda(x)=1} a_\lambda\bmod M\).
For a rational elliptic curve \(T\), denote its root number by
\(\varepsilon(T)\) and its conductor by \(N_T\). Write \(\chi_d\)
for the quadratic Dirichlet character of discriminant \(d\).
With the same lower bound one can achieve
\[
 [JD:J]=2^w,\quad JD\cap B=J\cap B,\quad
 A(JD)_{\tor}=A(J)_{\tor},
\]
and simultaneously for all \(A,c\) and all \(x\ne0\),
\[
 s_2(A^{(c d_x)}/\Q)
       =\frac{1-\varepsilon(A^{(c)})\chi_{d_x}(-N_{A^{(c)}})}2.
\]
For any subfield \(F\)
of \(JD\), the new corank over \(F\cap J\) is the sum of these
values over \(c d_x\in W_F,\ x\ne0\). In particular for all
residues one, \(J=\Q\), and a curve of sign \(+1\) the rational
points are unchanged over every \(F\).
\end{corollary}
\begin{proof}
Enlarge the fixed avoidance field to a finite Galois field containing
\(BJ\) and all torsion coordinates on the listed curves of degree
at most \(2^w[J:\Q]\). These coordinates form a finite set by
the bounded height of torsion and Northcott's theorem.
Include all ramified primes of this field in the modulus, extending
the unit classes compatibly. Every nonzero \(x\) has a prime
divisor of \(d_x\) unramified in the enlargement. Thus the classes
remain independent there. This gives the degree and intersection
and prevents torsion growth. At primes where \(d_x\) is locally
square the corresponding quadratic field splits, so extra splitting
conditions are allowed whenever compatible with the prescribed
residues.

Apply Theorem~\ref{transfer15} with \(\mathcal E\) enlarged by
the finite union over \(A,c\) of the positive integers \(d\) for
which the full \(2^\infty\)-Selmer corank of \((A^{(c)})^{(d)}\)
exceeds one. This union has density zero by \cite[Theorem 1.1]{smith},
adding the two half-density conclusions over signed integers.
The quadratic twist root number formula of \cite{rad} applies since
\(d_x\) is a positive fundamental discriminant prime to the conductor.
Parity \cite{monsky} then gives the indicated value. The rationalized
restriction and transfer argument of Theorem~\ref{growth} computes
the corank sum, and \(W_F\cap W_J=W_{F\cap J}\) accounts for
all old terms. When all new coranks vanish, the rank stays fixed.
In the final assertion, to ensure equality of the groups as well,
include the coordinates of halves of a finite set of representatives
of \(A(\Q)/2A(\Q)\) in the avoidance field. If an element of
\(A(F)\) doubles to a rational point, subtract a rational point
to obtain such a half, which must then be rational. Every point
multiplied by \([F:\Q]\) is rational: its trace agrees with this
multiple modulo rational torsion since the rank does not grow
and the torsion is unchanged. Repeated halving proves equality.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{lc15}]
The rational factors in Theorems~\ref{twin14} and~\ref{normal15}
all have rank one and finite Tate--Shafarevich group, hence
\(s_2=1\) by the Kummer sequence. Under \textup{(LC)} each factor
in the exact product is one. The convention is the pairing with
diagonal \(\lim_{n\to\infty}4^{-n}h_x([2^n]P)\) over \(\Q\),
with \(h_x\) the logarithmic height of the abscissa, and its
field-degree multiple upstairs. This agrees with \cite[(1.1)--(1.2)]{low}.

For the general list take \(J=\Q\) in Corollary~\ref{profile15}
with all unit classes one, enlarging the modulus for the desired
splitting. By parity each corank, including the trivial one,
equals the given \(s_2(A/\Q)\). Now \textup{(LC)} gives both
ranks and the leading coefficient formula for every rational
twist. Character decomposition and Artin formalism give the
two ranks over each \(F\). To transfer the full formula, induct
on \([F:\Q]\). At a quadratic step the base curve and its
quadratic twist over the preceding field satisfy the formula
by induction, since their rational twist lists together exhaust
the characters of \(F\). Apply the forward implication for
quadratic base change in \cite[Proposition 6]{bommel15}, from
multiplicativity on products, isogeny invariance and restriction
of scalars. Only this implication from both factors is needed.

For the infinite construction include the finite multiquadratic
torsion field of the listed curves in the avoidance field, as
in Theorem~\ref{every13}. Equivalently, use the finiteness of
torsion over the compositum of all quadratic fields proved by the
bounded local degree argument earlier in this paper. At each stage
take the old field for \(J\), use \(w=1\), and impose all unit
classes one. Include the desired splitting primes and old conductors
at that stage. Every new twist then has the same corank as its
old parent, by the profile formula and parity. The construction
can continue indefinitely since only a finite list is used at
each step. The preceding finite character argument applies to
every finite subfield. This proves the assertion without any
uniform density estimate as the list grows.
\end{proof}

\subsection{Several branch orbits of maximal size}
The next variant permits unrelated splitting fields and requires
no rational branch point. For two quadratic orbits it reaches
linear support, weaker than the arbitrarily small exponents of
Theorem~\ref{pair14} for a single quadratic orbit.

\begin{proposition}[Several marked factors]\label{orbits15}
Keep the notation of Theorem~\ref{pair14} but replace the
branch assumption as follows. The largest Galois orbit of
branches has size \(g\ge2\), and there are \(j\ge2\) such
orbits. Assume each prescribed local class occurs on a nonbranch
local fibre. With parameter height at most \(X\) and all primes
of odd valuation at most \(X^{g-2/j}\), the number of distinct
classes satisfying the prescriptions and the rank bound is
\[
                      \gg X^2/(\log X)^{2j}.
\]
More precisely, there is \(c>0\) such that for
\(P=cX^{2/j}/\log X\) and every prime \(p_1\in[P,2P]\)
at which the first maximal orbit has a rational reduction
(i.e. its factor has a projective root modulo \(p_1\)),
\(\gg (P/\log P)^{j-1}\) such classes contain \(p_1\) and
distinct further primes \(p_2,\ldots,p_j\) in that interval,
one from each other maximal factor, for all large \(X\).
Without local prescriptions the total bound improves to
\(\gg X^2/(\log X)^j\).
\end{proposition}
\begin{proof}
Write the binary form defining the square class as
\(F=b F_1\cdots F_j H\) with nonzero integral constant \(b\),
primitive irreducible degree-\(g\) forms \(F_i\) and remaining
primitive factors of degrees at most \(g-1\) in \(H\).
All factors are projectively distinct. Its degree is even,
so arbitrary nonzero integral representatives are allowed.
As in the proof of Theorem~\ref{pair14}, fix a residue vector
modulo \(m\) and a closed real rectangle \(\mathcal R\) with
interior, disjoint from the zero set, giving the local classes.
Take small neighborhoods of the assumed local parameters.
Positive dilation preserves the real sign.

For each \(i\) choose \(p_i\in[P,2P]\) with a projective root
of \(F_i\), distinct from the other primes. There are
\(\gg P/\log P\) choices by complete splitting in a fixed
splitting field. Fix one root per eligible prime per factor.
The primes avoid \(bm\), leading coefficients and all relevant
discriminants and resultants once \(P\) is large.
The vectors reducing into the chosen lines form a lattice
\(\Lambda\subset\Z^2\) of determinant \(\prod_i p_i\)
by the Chinese remainder theorem. Write \(\lambda_1,\lambda_2\)
for its Euclidean successive minima.

A planar lattice of determinant \(d\) and minimum \(\ell\)
contains \(O(1+R/\ell+R^2/d)\) vectors of length at most \(R\).
Indeed a shortest vector is primitive in the lattice. Parallel
rows have spacing \(d/\ell\), and if \(R\ge\ell\) multiplication
of the row and point counts gives the claim. For fixed \(p_1\)
the first line alone defines a lattice of minimum
\(\gg P^{1/g}\), since for nonzero vectors \(v\) one has
\(0\ne F_1(v)\equiv0\bmod p_1\) and \(|F_1(v)|\ll\|v\|^g\).
Take \(R=a P^{j/2}/(\log P)^{(j-1)/2}\) with \(a>0\) small.
At most
\[
                O(1+R/P^{1/g}+R^2/P)
\]
tuples above \(p_1\) have \(\lambda_1<R\). Each nonzero short
vector accounts for boundedly many tuples since each \(F_i(v)\)
is nonzero of polynomial size in \(P\). The middle term is
\(o((P/\log P)^{j-1})\), also for \(j=2\). Hence for small
enough fixed \(a\), \(\gg(P/\log P)^{j-1}\) tuples remain,
uniformly in \(p_1\).

Put \(T=P^{j/2}(\log P)^{(j-1)/2}\). By Minkowski's second
theorem \(\lambda_2\ll P^j/R\ll T\). There is a basis \(v_1,v_2\)
of lengths \(O(T)\). Extend a shortest vector to a basis and
reduce the parallel component of the second vector modulo the
first. Its perpendicular component is \(\det(\Lambda)/\lambda_1\ll T\).

Since \(m\) is coprime to the index, the chosen congruence gives
a coset of \(m\Lambda\) in \(\Lambda\). For large fixed \(C\)
there is a vector \(v\) in this coset for which all vectors
\[
            v+m(r v_1+s v_2),\qquad 0\le r,s\le 2j,
\]
belong to \(CT\mathcal R\). Round the center in the coset
basis and use the basis bound. For each \(p_i\) exclude vectors
zero modulo \(p_i\) and those on the lifted root line modulo
\(p_i^2\). Each exclusion is a sublattice of index \(p_i\)
in \(\Lambda\), by simplicity of the root and independence
at the other primes. For a nonzero reduction, divisibility of
\(F_i\) by \(p_i^2\) is equivalent to the lifted line condition
by Hensel's lemma. In the grid each exclusion costs at most
\(2j+1\) points, since it is one nonconstant affine linear
condition modulo \(p_i\) on \(r,s\). There are only \(2j\)
exclusions, so choose one surviving point \(v'\). By the
resultants, every \(p_i\) occurs exactly once in \(F(v')\).

We have \(|F_i(v')|/p_i\ll T^g/P\) and lower-degree factors
of size \(O(T^{g-1})\). For \(P=cX^{2/j}/\log X\) we have
\(T\ll c^{j/2}X/\sqrt{\log X}\) for \(0<c\le1\), whence
\[ T^g/P\ll c^{gj/2-1}X^{g-2/j}(\log X)^{1-g/2}. \]
Thus small fixed \(c\) works. Lemma~\ref{gram8} excludes
only finitely many directions, whose fixed nonzero classes
cannot contain the growing marked primes. Each class accounts
for \(O(1)\) ordered tuples, since its squarefree representative
has size \(P^{O(1)}\) and all marked primes are at least \(P\).
Sum over \(p_1\) for the total.

Without local data take \(P=cX^{2/j}\) and one shortest vector
per tuple, of length \(O(P^{j/2})\). For each fixed \(i,p_i\),
the lifted line modulo \(p_i^2\) has minimum \(\gg P^{2/g}\)
by the form estimate. The lattice of vectors zero modulo \(p_i\)
has at least this order of minimum as well. Both have index
\(p_i^2\) in \(\Z^2\). By the row count they contain in total
\[
        O(1+P^{j/2-2/g}+P^{j-2})=o((P/\log P)^{j-1})
\]
possible nonzero vectors. Each determines boundedly many
tuples as before. Summing over \(i,p_i\) leaves
\(\gg(P/\log P)^j\) tuples with all marked valuations one.
The cofactors are \(O(P^{gj/2-1})\) and the lower-degree
factors are \(O(P^{j(g-1)/2})\). Decrease \(c\) and conclude
as before.
\end{proof}

\subsection{Traces over infinite intermediate fields}\label{infbasisproof16}
We give two arguments for integral bases. The first uses enlargement
of the base and applies to arbitrary countably based profinite
groups. The second keeps the original base and measures the
obstruction over the integers by the levels visible after inverting
one odd prime. Both arguments keep all finite subfields at once.

For a profinite group \(H\) and a discrete ring \(R\), write
\(\mathcal L(H,R)\) for the module of locally constant functions
\(H\to R\) with left translations
\((h f)(x)=f(h^{-1}x)\). Each function factors through a finite
quotient, by compactness. For an open normal subgroup \(U\),
the fixed module \(\mathcal L(H,R)^U\) identifies with \(R[H/U]\)
by the indicator basis. Under this identification inclusion is
pullback of functions. For \(U'\subseteq U\) the sum over
\(U/U'\), called trace, sends an indicator of a single coset of
\(U'\) to the indicator of the containing coset of \(U\).
Thus an isomorphism from a direct sum of copies of
\(\mathcal L(H,R)\) yields bases at all finite quotients compatible
under trace. This is the locally constant model familiar from
Lenstra's normal basis theorem for fields \cite{lenstra16}.
Here the coefficients are integral and the modules come from
groups of points.

We first explain the change of basis needed to synchronize
infinitely generated free modules. All free modules in the next
lemma are algebraic direct sums. The lemma applies to noncommutative
group rings as well.

\begin{lemma}[Compatible lifts of two countable bases]\label{lift16}
Let \(R\to S\) be a surjection of unital rings and let \(P,Q\)
be countably infinite free left \(R\)-modules. Any isomorphism
\(\varphi:S\otimes_R P\to S\otimes_R Q\) lifts to an isomorphism
\(P\to Q\).
\end{lemma}
\begin{proof}
First consider a finite ordered list in \(S^{(\mathbb N)}\)
that extends to a basis. Use a finite coordinate block containing
its support. The list gives a map \(A:S^t\to S^b\) with a left
inverse \(B\), by restricting a coordinate retraction for the
extended basis. Lift both maps to arbitrary \(R\)-linear maps
\(\widetilde A,\widetilde B\) on the corresponding finite free
modules. In the original block and \(t\) spare coordinates take
\[
 x\longmapsto
 \big(\widetilde A x,\,x-\widetilde B\widetilde A x\big).
\]
It reduces to the original list and zero on the spare coordinates.
It extends to a basis since this map is the inclusion into the
second block followed by the two invertible operations
\((y,x)\mapsto(y+\widetilde A x,x)\) and
\((y,x)\mapsto(y,x-\widetilde B y)\).

Construct paired finite lists in \(P,Q\), each extendible to a
basis, such that \(\varphi\) matches their reductions. To include
one more prescribed vector in the span on the first side, extend
the first list to a basis and append the finitely many additional
basis vectors needed. In an extension of the second list to a
basis, project the required images modulo the old span. They
extend to a basis of the remaining reduced module because
\(\varphi\) is an isomorphism taking the old span onto the old
span. Use the finite construction in those remaining coordinates
and add arbitrary lifts of the components along the old list.
This last operation preserves extendibility. Now reverse the
roles using \(\varphi^{-1}\). Alternately include all members
of fixed countable bases of \(P\) and \(Q\). The resulting lists
span and are independent since every finite relation occurs at
a finite stage. Pairing them gives the required lift.
\end{proof}

\begin{theorem}[Restriction to a subgroup of infinite index]\label{restrict16}
Let \(G\) be a profinite group with a countable basis of open
normal subgroups at the identity. Let \(M\) be a discrete abelian
group with continuous \(G\)-action. Suppose that for a fixed
integer \(s\ge1\) and a decreasing cofinal chain of open normal
subgroups \(N_i\), the groups \(M^{N_i}\) are finitely generated
free abelian and satisfy
\[
 M^{N_i}\otimes\Z_\ell \simeq \Z_\ell[G/N_i]^s
 \quad\text{as modules for every prime }\ell.
\]
For every closed subgroup \(H\) of infinite index there is an
isomorphism of discrete \(H\)-modules
\[
                    M\simeq\mathcal L(H,\Z)^{(\mathbb N)} .
\]
It suffices to assume the displayed local assertion for the primes
dividing \([G:N_i]\), together with abelian rank \(s[G:N_i]\).
\end{theorem}
\begin{proof}
We give the freeness argument explicitly. Compare Bass's
criterion for large projective modules \cite{bass16}.
Fix an open normal subgroup \(U\) of \(H\), put \(\Gamma=H/U\)
and \(R=\Z[\Gamma]\), and discard finitely many indices so that
\(H\cap N_i\subseteq U\). This is possible since \(H\setminus U\)
is compact and disjoint from the identity. Put
\(P_i=(M^{N_i})^U\) and \(r_i=s[G:HN_i]\). The products \(HN_i\)
are open subgroups of \(G\). On each left \(H\)-orbit in
\(G/N_i\) the stabilizer is \(H\cap N_i\). Invariants under \(U\)
in the corresponding permutation module have as basis the sums
over \(U\)-orbits, permuted regularly by \(\Gamma\) on that
\(H\)-orbit. Thus
\[
                  P_i\otimes\Z_\ell\simeq\Z_\ell[\Gamma]^{r_i}.
\]
Here taking invariants commutes with flat base change since
the action at a finite stage factors through a finite group.
The integers \(r_i\) tend to infinity. Indeed the nested
subgroups \(HN_i\) have intersection \(H\) by closedness, and
bounded indices would force them to stabilize.

The inclusion \(P_i\to P_{i+1}\) has locally free cokernel of
rank \(r_{i+1}-r_i\) over \(R\). To see this use the given
regular bases at the single stage \(i+1\) after completion at
each prime. The index set of the \(U\)-orbit sums there maps onto
the set of \(U\)-orbits in \(G/N_i\). The invariant vectors from stage \(i\)
are exactly those with constant coefficients over each fiber,
because \(M^{N_i}=(M^{N_{i+1}})^{N_i/N_{i+1}}\). Both sets of
orbits are free \(\Gamma\)-sets. Choose a representative over
the identity in each orbit downstairs and all its lifts upstairs.
In the resulting coordinates the inclusion on each summand is
a diagonal map from one regular module to several. Its cokernel
is free by subtracting one coordinate from the others.

Each \(P_i\) and each such cokernel is projective over \(R\).
Indeed these modules are finitely presented as \(R\) is finite
free over \(\Z\) and left Noetherian. For a finite free
surjection onto such a module \(P\), the obstruction to splitting
is the class of the identity in the cokernel of the induced map
on \(\operatorname{Hom}_R(P,-)\). This finitely generated abelian
cokernel commutes with every flat completion by finite presentation.
The class vanishes at every prime and hence over \(\Z\).
The inclusions therefore split, and \(M^U=\bigcup_i P_i\)
is a countable direct sum of finite projective modules of the
indicated local ranks. The union equality uses continuity of
the discrete action. Passing to a subsequence we can assume all
rank increments are positive.

We record why this particular direct sum is free. Pair the
positive-rank summands. In a pair \(P,Q\) choose \(x\in P\)
and an \(R\)-linear map \(f:P\to R\) with
\(f(x)=d\cdot1_R\), \(d\) a positive integer. Indeed \(P\)
is free after tensoring with \(\Q\). An isomorphism over
\(\Q_\ell\) makes the determinant polynomial on the space
of module maps from a free module nonzero, hence it is nonzero
at some rational point since \(\Q\) is infinite. Clear denominators
in a generator and a retraction. Since \(Q\) has positive free
rank over every \(\Z_\ell[\Gamma]\), there are \(y\in Q\)
and \(g:Q\to R\) with \(g(y)=1_R+d b\), \(b\in R\).
Use the Chinese remainder theorem at primes dividing \(d\)
for the vector and the map, again using finite presentation.
The map \((v,w)\mapsto g(w)-f(v)b\) splits off the free summand
generated by \((x,y)\). We are left with a module
\(R^{(\mathbb N)}\oplus C\) for a countably generated projective
\(C\). Choose \(C'\) with \(C\oplus C'\simeq R^{(\mathbb N)}\),
by splitting a free surjection. Replace the free part by
countably many copies of \(C\oplus C'\). The extra copy of
\(C\) is absorbed by reindexing. This proves freeness.

Take a decreasing cofinal chain \(U_j\) of open normal subgroups
of \(H\) starting at \(H\). The trace from \(M^{U_{j+1}}\)
to \(M^{U_j}\) induces an isomorphism on coinvariants for
\(U_j/U_{j+1}\). This is true on each free summand by the
orbit-sum description. Given a basis at \(j\), an arbitrary
basis at \(j+1\) therefore has traces differing from the
prescribed basis by a change of basis over \(\Z[H/U_j]\).
Lift that change of basis by Lemma~\ref{lift16}. This gives
compatible bases by induction. In these bases the inclusions are
pullback of indicator functions. Taking the union gives the
claimed isomorphism. Consequently every open normal subgroup,
even one outside the chosen chain, has the asserted basis
and trace rule.

Finally, under the weaker hypothesis, put \(\Pi=G/N_i\).
When \(\Pi\ne1\), freeness over \(\Q\) follows from any prime
dividing its order by the determinant argument above. For
\(\Pi=1\) use the abelian rank directly. For \(\ell\nmid|\Pi|\),
compare the given completed lattice \(L\) and a free lattice
\(L'\) in this rational representation over \(\Q_\ell\).
After scaling, \(L'\subseteq L\) with finite quotient \(T\).
Reduction modulo \(\ell\) gives an exact sequence
\[
 0\to T[\ell]\to L'/\ell L'\to L/\ell L\to T/\ell T\to0.
\]
The two outer modules have the same composition factors by
the kernel and cokernel of multiplication by \(\ell\) on \(T\).
Hence the two middle modules have the same composition factors
and are isomorphic by semisimplicity. Lifting a free basis now
gives an isomorphism over \(\Z_\ell\) since its determinant
is a unit. This verifies the full local hypothesis.
\end{proof}

\subsection{A bounded-degree criterion after one localization}\label{repairproof16}
Now let \(G\) be any profinite elementary abelian two-group.
In this subsection no countability assumption is needed. Write \(W\) for its vector space of continuous
characters to \(\{1,-1\}\), written additively, with zero for
the trivial character. For a finite dimensional subspace \(V\)
put \(G_V=G/V^\perp\), where \(V^\perp\) is the common kernel.
Let \(M\) be a discrete abelian group with continuous \(G\)-action
such that \(M_V=M^{V^\perp}\) is finite free over \(\Z\) and
\[
                 M_V\otimes\Z_2 \simeq \Z_2[G_V]^s
\]
for the same \(s\ge1\) and every \(V\). A basis at \(V\)
will mean \(s\) generators of a free module over the group ring.
For \(V'\subseteq V\) the trace is summation over the kernel
of \(G_V\to G_{V'}\). A compatible family of bases always uses
the same order of generators under trace.

For an odd prime \(\ell\), let \(a_\ell=\ell\) if
\(\ell\equiv1\bmod4\) and \(a_\ell=-\ell\) otherwise. Put
\[
             w_\ell=v_2(a_\ell-1)=v_2(\ell^2-1)-1 .
\]
In particular \(w_\ell\ge2\). For a nonempty set \(\mathcal P\)
of odd primes set \(w=\min_{\ell\in\mathcal P} w_\ell\) and
\(R=\Z[\ell^{-1}:\ell\in\mathcal P]\).

\begin{theorem}[Localization and simultaneous integral generators]\label{repair16}
In this setting the following conditions are equivalent.
\begin{enumerate}
\item Each \(M_V\otimes R\) is free over \(R[G_V]\).
\item Each \(M_V\) with \(\dim V\le w\) is free over \(\Z[G_V]\).
\item For every \(\ell\in\mathcal P\) with \(w_\ell=w\), one can
choose \(s\) elements in every \(M_V\), compatible under all
traces, spanning a free \(\Z[G_V]\)-submodule of finite
\(\ell\)-power index.
\end{enumerate}
Under these conditions \(M\otimes R\simeq\mathcal L(G,R)^s\).
For the integral choice in (3), fix a basis of \(W\) and let
\(t(x)\) be the number of basis vectors in the expression of
\(x\in W\). There are integers
\[
 0\le b_x<2^{\max(0,t(x)-w)}
\]
independent of \(V\) such that the quotient at \(V\) is
\(\bigoplus_{x\in V}\Z/\ell^{b_x}\Z\), with action on each
summand by \(x\).

Over \(\Z\) itself, freeness at each finite level implies
existence of trace-compatible bases at all levels. Whether
or not this holds, two systems of \(s\) integral elements,
compatible under all traces, suffice to generate the full
modules over \(\Z[G_V]\) simultaneously.
\end{theorem}
\begin{proof}
We first choose compatible dyadic bases. At each \(V\)
the space of ordered bases is a nonempty compact space, since
after any choice of basis it is the group
\(\operatorname{GL}_s(\Z_2[G_V])\), closed in a finite product
of copies of \(\Z_2\) by the augmentation test modulo two.
Trace of a basis to a lower level is a basis there. Indeed,
invariants commute with flat extension to \(\Z_2\), and in
a regular module invariants under a subgroup have basis the
coset sums. The trace equalities are closed conditions in the
product of the spaces of bases. Finitely many of them can be
met by tracing a basis at the sum of the finitely many subspaces,
by transitivity. Compactness gives simultaneous choices, written
as rows \(\mathbf q_V\).

For \(x\in V\), put \(e_x=\sum_{g\in G_V}x(g)g\), with the
ambient group understood. The integral \(x\)-eigenlattice
\(L_x\) in \(M_V\) is independent of \(V\) containing \(x\),
since its elements are invariant by the kernel of \(x\).
After completion it has basis \(e_x\mathbf q_V\), since
kernels commute with flat base change. This basis too is
independent of the level by trace compatibility. Fix an
integral basis \(\mathbf p_x\) of \(L_x\), and write
\[
 \mathbf p_x=(e_x\mathbf q_V)U_x,\qquad
 U_x\in\operatorname{GL}_s(\Z_2),\qquad
 u_x=\det U_x\equiv1\bmod4 .
\]
The last condition is obtained by changing one sign.
At any odd prime the idempotents \(e_x/|G_V|\) split the
completed module into its eigenlattices.

We use subsets to index the vectors of a fixed finite basis
expansion. For scalars \(v_T\in\Z_2^\times\) define
\(D_I(v)=\prod_{T\subseteq I}v_T^{(-1)^{|I|-|T|}}\).
By Lemma~\ref{glue15} and its proof, these scalars are the
evaluations of a group-ring unit precisely if
\(D_I(v)\equiv1\bmod 2^{|I|}\) for all nonempty \(I\).
An array \(Y_T\) of integral dyadic matrices consists of
evaluations of a group-ring matrix precisely if
\[
 \sum_{T\subseteq I}(-1)^{|I|-|T|}Y_T\equiv0\bmod2^{|I|}
                        \quad(I\ne\varnothing).
\]
Indeed the coefficient of \(\prod_{i\in I}(1-g_i)\) in each
entry is this difference divided by \(2^{|I|}\), using the
dual group basis \(g_i\). Such a matrix is invertible when
\(Y_\varnothing\) is invertible, by its determinant and the
augmentation test in Lemma~\ref{glue15}.

Suppose (1) holds. At a level of dimension at most \(w\), apply
each \(e_x\) to an \(R[G_V]\)-basis. The resulting basis of
\(L_x\otimes R\) has determinant relative to \(\mathbf p_x\)
in \(R^\times\). Thus the corresponding group-ring matrix
over \(\Z_2\) has determinant evaluations \(u_x c_x\) with
\(c_x\in R^\times\). Every \(c_x\) is congruent to \(1\)
or \(-1\) modulo \(2^w\), by the definition of \(w\), also
for negative powers of primes. Hence \(D_I(u)\) is congruent
to a sign modulo \(2^{|I|}\). As every \(u_x\) is one modulo
four, the sign can be taken positive. This gives the integral
determinant conditions on every subspace of dimension at most
\(w\). Likewise (2) gives these conditions directly with
\(c_x=\pm1\).

Here is the extension of these conditions to the full space.
In any basis one has
\[
                 D_I(u)\equiv1\bmod 2^{\min(|I|,w)}
                 \qquad(I\ne\varnothing).
\]
For larger sets view \(1+4\Z_2\) in additive group notation,
and use \(\Delta_y f(x)=f(x+y)-f(x)\) on functions on \(W\).
Then \(D_I\) in that notation is the corresponding iterated
difference at zero. Use
\[
 \Delta_y\Delta_z=\Delta_{y+z}-\Delta_y-\Delta_z .
\]
Each shortened list is still independent, so repeated reduction
ends in lists of \(w\) independent vectors. This argument uses
the hypotheses on all small subspaces, including those spanned
by sums of basis vectors.

Fix \(\ell\) attaining \(w\). For each finite subset \(T\) of
the chosen basis of \(W\), write \(x_T\) for its sum and abbreviate
the subscripts \(x_T\) by \(T\). Choose \(b_T=0\) for
\(|T|\le w\). In order of increasing size, choose the remaining
exponents so that
\[
              v_T=u_T a_\ell^{b_T},\qquad
              D_T(v)\equiv1\bmod 2^{|T|}.
\]
Indeed after adjusting proper subsets the difference is still
one modulo \(2^w\). The powers of \(a_\ell\) run through all
such residues modulo \(2^{|T|}\) exactly once in the stated
range. Squaring increases the valuation of the difference from
one by one since \(a_\ell\equiv1\bmod4\), and the subgroup has
order \(2^{|T|-w}\) when \(|T|>w\). The exponent at \(T\)
appears with sign \(+1\) and affects no earlier choice.

We now construct integral matrices \(C_T\) of determinant
\(a_\ell^{b_T}\) for which \(Y_T=U_T C_T\) satisfies the
matrix conditions above. Take \(C_\varnothing=1_s\).
At \(t=|T|\ge1\) set
\[
                  Y^0_T=-\sum_{J\subsetneq T}(-1)^{t-|J|}Y_J .
\]
Using this last entry on the cube \(T\) gives an invertible
group-ring matrix by the conditions for the proper subsets and
the invertible augmentation. Applying the determinant condition
to this matrix and comparing with \(D_T(v)\) gives
\(\det Y^0_T\equiv v_T\bmod2^t\). Thus
\[
 U_T^{-1}Y^0_T\,\operatorname{diag}(a_\ell^{-b_T},1,\ldots,1)
                   \bmod 2^t
\]
has determinant one. Lift it to a matrix \(B_T\) in
\(\operatorname{SL}_s(\Z)\) and set
\(C_T=B_T\operatorname{diag}(a_\ell^{b_T},1,\ldots,1)\).
For the lift, the rank-one case is immediate. For higher rank
a unimodular column over \(\Z/2^t\Z\) has a unit entry. Signed
row swaps, clearing entries by addition and paired diagonal
scaling reduce any determinant-one matrix to the identity.
These are elementary operations because, writing \(E_{ij}(x)\)
for addition of \(x\) times row \(j\) to row \(i\),
\[
 E_{12}(u) E_{21}(-u^{-1}) E_{12}(u)
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
\]
on two rows, and multiplying by the inverse for \(u=1\)
gives the paired diagonal. Lift the elementary parameters to
integers. This proves the claimed construction.

For arbitrary \(V\), including those not spanned by a sublist
of the basis, set
\[
            \mathbf Q_V=|G_V|^{-1}
                       \sum_{x\in V}\mathbf p_x C_x .
\]
These vectors belong to \(M_V\) at all odd primes and generate
there with the claimed elementary quotients, by the orthogonal
idempotents. At two take a finite coordinate space containing
\(V\). The invertible matrix constructed on its cube maps under
the group-ring quotient to a matrix with evaluations \(Y_x\)
on \(V\). By character orthogonality this gives exactly the
coordinates of \(\mathbf Q_V\) in \(\mathbf q_V\), so the
vectors are integral and generate at two. Intersecting the
local lattices proves integrality and the asserted quotient.
Trace eliminates the missing eigenvectors and cancels the
relative degree in the denominator. Thus the constructed
systems are compatible without a degree bound.

On any level of dimension at most \(w\), the same construction
with a basis chosen just for this level needs no correction
exponents. This proves (2) from (1). We have proved (3) from
(2), and (3) implies (1) on inverting \(\ell\). Passing to
the union using trace compatibility proves the assertion about
\(\mathcal L(G,R)\). If all levels are integrally free, use
the determinant conditions in all dimensions and the same
construction with every \(b_T=0\). Finally every level of
dimension at most two is automatically free, by the orientation
modulo four and the integral construction on that level.
Use \(\ell=3\) and \(\ell=5\) separately. Each system has
index a power of its own prime, so together the two systems
generate integrally at every level.
\end{proof}

There are two quantitative consequences of the proof. If \(m\) is
the first dimension at which an integral basis fails on some
subspace, then \(m\ge3\). A single odd prime \(\ell\) suffices
for compatible localized bases precisely when
\(\ell\not\equiv\pm1\bmod 2^m\), since this means \(w_\ell<m\).
The relative natural density of these primes among all primes
is \(1-2^{2-m}\) by Chebotarev for the cyclotomic field. When
there is no failure every odd prime works. In particular, if
compatible bases exist after inverting one prime at a time for
a set with unbounded \(w_\ell\), integral bases exist compatibly.

For a given \(V\) of dimension \(d\), use any basis of \(V\)
to form \(D_I(u)\) and put
\[
 e(V)=\max\big(\{0\}\cup
 \{\,|I|-v_2(D_I(u)-1):\varnothing\ne I\subseteq\{1,\ldots,d\}\,\}\big),
 \qquad v_2(0)=+\infty.
\]
Then \(M_V^{\oplus k}\), for \(k\ge1\), is free over \(\Z[G_V]\)
exactly when \(2^{e(V)}\mid k\). Indeed a direct sum replaces
the determinants by their \(k\)-th powers. For a unit congruent
to one modulo four and different from one, taking the \(k\)-th
power adds \(v_2(k)\) to the valuation of its difference from
one, by squaring and the geometric sum for an odd exponent.
Use the necessary and sufficient integral determinant conditions
in the proof. This also proves independence from all choices.
If all subspaces of dimension at most \(h\) pass the integral test,
the difference reduction shows
\(e(V)\le\max(0,d-\max(h,2))\).

\subsection{Classification, cancellation and the minimum number of generators}
Keep the hypotheses preceding Theorem~\ref{repair16}. Fix a
basis \(\mathcal B\) of \(W\) and write \(x_T\) for the sum
of a finite subset \(T\subseteq\mathcal B\). Use the normalized
determinants \(u_x\) of that proof. For finite
\(I\subseteq\mathcal B\) of size \(k\ge3\) put
\[
 D_I(u)=\prod_{T\subseteq I}u_{x_T}^{\,(-1)^{k-|T|}},
 \qquad 5^{c_I(M)}\equiv D_I(u)\pmod {2^k},
 \qquad c_I(M)\in\Z/2^{k-2}\Z.
\]
The exponent is unique since \(v_2(5^{2^a}-1)=a+2\) by
successive squaring, so the powers exhaust the units equal to
one modulo four.

\begin{theorem}[Simultaneous classification]\label{class18}
For fixed \(s\ge1\) the isomorphism classes of these discrete
\(G\)-modules are in bijection, via the \(c_I\), with
\[
 \prod_{\substack{I\subseteq\mathcal B\\ 3\le |I|<\infty}}
                      \Z/2^{|I|-2}\Z .
\]
There is no support condition. Direct sum adds the ranks and
the coordinates. Cancellation holds, and every module splits
off \(s-1\) copies of \(\mathcal L(G,\Z)\). The minimum number
of elements per level in a trace-compatible generating system
over all \(\Z[G_V]\) is \(s\) if the coordinates all vanish
and \(s+1\) otherwise.
\end{theorem}
\begin{proof}
On the coordinate space spanned by \(I\), a change of completed
basis multiplies the determinant array by evaluations of a
group-ring unit, possibly inverted. Its multiplicative
difference is one modulo \(2^k\) by Lemma~\ref{glue15}.
Integral eigenbasis changes give signs. The product of those
signs in this difference must be positive, since both normalized
differences and the unit difference are one modulo four.
This proves invariance, including under transport by isomorphisms.
Block diagonal bases show additivity.

For any normalized array \(u\) take formal eigenvectors \(p_x\)
over \(\Q\) with action by \(x\), and define
\[
 N(u)_V=\left\{\sum_{x\in V}z_x p_x:\ z_x\in\Z[1/2],\
                  \sum_{x\in V} z_x u_x e_x\in\Z_2[G_V]\right\}.
\]
Here the second sum uses the unnormalized \(e_x\) of the proof of
Theorem~\ref{repair16}. Evaluation gives \(|G_V|z_x\in\Z\),
since \(u_x\) is a unit and the only possible denominator is
a power of two. Thus this stable lattice lies between the standard
integral lattice and its multiple by \(1/|G_V|\). At odd primes it
is standard. At two the displayed map identifies its completion
with the full group ring. Indeed \(\Z[1/2]^V\) is dense in
\(\Q_2^V\), the linear map is invertible there, and the target
lattice is open and closed. In a larger level the coefficients
of the second sum repeat along fibers. Hence the union \(N(u)\)
is discrete with the required invariants, and the \(p_x\) are
primitive eigenvectors. The dyadic bases corresponding to \(1\)
are compatible, since trace in the upper ring maps \(1\) to the
kernel sum, the image of \(1\) by repetition. This realizes
the prescribed determinants. In particular \(N(1)=\mathcal L(G,\Z)\)
up to isomorphism, by sending \(p_x\) to the function \(x\).
At two this is the displayed group-ring model, and at odd primes
the character table is invertible.

Two arrays with the same coordinates have ratio satisfying all
unit congruences on every finite coordinate space, including sizes
one and two by normalization. The resulting units project to any
subspace \(V\) inside such a space. Multiplying the second sum
by that unit leaves integrality unchanged, so the lattices agree.
Conversely any coordinates occur. Lift them to integers \(a_I\)
and set \(u_{x_T}=\prod_{I\subseteq T,\ |I|\ge3}5^{a_I}\).
Multiplicative inclusion--exclusion recovers each prescribed
difference.

To reduce general rank to this model write
\(A_x=\operatorname{diag}(u_x,1,\ldots,1)\).
We claim that there are \(C_x\in\operatorname{SL}_s(\Z)\)
such that \(Y_x=U_x C_x A_x^{-1}\) are evaluations of invertible
dyadic group-ring matrices on every finite level. Start with
\(C_0=1\). For a subset \(T\) of size \(t>0\), suppose all
smaller subsets have been treated and set
\[
 Y^0=-\sum_{J\subsetneq T}(-1)^{t-|J|}Y_{x_J}.
\]
With this temporary last value the additive test in the proof of
Theorem~\ref{repair16} gives a matrix over the group ring on
the cube, invertible by its value at zero. Since the preceding
determinants are one, its determinant gives
\(\det Y^0\equiv1\bmod 2^t\). Lift
\(U_{x_T}^{-1}Y^0 A_{x_T}\bmod 2^t\) to \(C_{x_T}\) in
\(\operatorname{SL}_s(\Z)\) by the elementary reduction there
(trivial for \(s=1\)). The new last value still satisfies the
test. This induction works independently for all subsets of a
given size. Projection gives matrices \(Y_V\) for arbitrary
subspaces, compatible because evaluations are injective.

In the new bases the relation is
\(\mathbf p_x C_x=(e_x\mathbf q_V Y_V)A_x\).
Map the formal eigenbases of the diagonal model to
\(\mathbf p_x C_x\). This rational isomorphism identifies the
lattices at two by the relation, and at all odd primes by the
eigenspace splitting. Intersecting the local lattices gives
\[
          M\simeq N(u)\oplus\mathcal L(G,\Z)^{s-1}.
\]
The map is independent of the level on each eigenvector, hence
commutes also with traces. This proves classification and, by
subtraction of the coordinates, cancellation.

Each regular summand has one compatible generator per level.
For the remaining summand two suffice by Theorem~\ref{repair16}.
Fewer than \(s\) are impossible by ranks. With \(s\), a
surjection at each level is an isomorphism by equal integral
ranks, forcing all coordinates to vanish. The zero array gives
the regular model, proving the converse.
\end{proof}

For finite groups this should be read in the context of the
class groups of integral group rings \cite{froh15} and the finite class number results for elementary abelian groups in \cite{mc19}. The additional
point here is the choice of a single integral decomposition
respecting every trace, even without an exhausting sequence of
finite levels.

\subsection{Prescribing the integral classes at several levels}
For a subspace \(U\le W\), possibly infinite dimensional, use the
quotient \(G/U^\perp\) and the module \(M^{U^\perp}\), the union
of \(M_V\) for finite dimensional \(V\le U\). Indeed each discrete
vector has open stabilizer, so its orbit factors through a finite
quotient. If fixed by \(U^\perp\), its stabilizer contains that
subgroup and the characters of the resulting finite quotient
belong to \(U\), by duality. We refer to this operation as taking
the class at \(U\).

\begin{proposition}[Simultaneous extension criterion]\label{extend19}
Fix a common rank \(s\) and prescribe one class as in
Theorem~\ref{class18} at each member \(U_j\) of any family of
subspaces. Choose a basis \(\mathcal B_j\) of each \(U_j\).
For every finite \(I\subseteq\mathcal B_j\) of size \(k\ge3\)
let \(m_I=2^{k-2}\) and write \(c_{j,I}\) for the prescribed
coordinate modulo \(m_I\). In the free abelian group on \(W\),
with formal generators \([x]\), put
\[
       v_{j,I}=\sum_{T\subseteq I}(-1)^{k-|T|}[x_T].
\]
The prescriptions are simultaneously attained if and only if for
every finitely supported integer array \((b_{j,I})\) one has
\[
 \sum_{j,I}\frac{b_{j,I}}{m_I}v_{j,I}\in\Z^{(W)}
 \quad\Longrightarrow\quad
 \sum_{j,I}\frac{b_{j,I}c_{j,I}}{m_I}\in\Z ,
\]
where arbitrary integer lifts can be used in the last sum.

For subspaces spanned by subsets of one common basis it suffices
that the classes agree on pairwise intersections. In particular
this suffices for any two subspaces, and every single class extends.
\end{proposition}
\begin{proof}
Every normalized \(u_x\) has a unique expression \(5^{a_x}\)
with \(a_x\in\Z_2\) by the compatible finite logarithms used
above. The class at each subspace is computed from this same
array by the model \(N(u)\) and the regular summands. Thus the
required congruences are
\(\langle v_{j,I},a\rangle\equiv c_{j,I}\pmod {m_I}\).
Pairing proves necessity, since a rational with power-of-two
denominator in \(\Z_2\) is an integer.

Conversely consider a finite subsystem. Its image as \(a\)
varies is a subgroup of the finite product of the target cyclic
groups. An element outside the image is detected by a character
of the quotient, by its decomposition into cyclic groups.
Every character on the product is represented in \(\Q/\Z\)
by the sum on the right of the criterion. Such a character
vanishes on the image exactly when the vector on the left has
integral entries, as one sees by testing the single-coordinate
vectors. Hence every finite subsystem has a solution. Each
congruence defines a closed subset of the compact product
\(\Z_2^W\). Compactness gives a simultaneous solution, realized
by the model of Theorem~\ref{class18}.

In a common coordinate basis, assign each specified coordinate
once. Agreement on intersections makes this consistent, and
all unassigned coordinates are arbitrary. For two subspaces
extend a basis of the intersection separately to bases of both.
Their union is independent, by moving the two parts of a relation
into the intersection. Extend the union to a basis of \(W\).
\end{proof}

\begin{corollary}[The first dependent family]\label{plane19}
On a family of three-dimensional subspaces \(U_j\) the prescribed
bits are attainable exactly when their sum vanishes for each
finite subfamily covering every \(x\in W\) an even number of times.
If \(\dim W=4\), the pattern on the fifteen hyperplanes
\(\ker \lambda\), \(0\ne \lambda\in W^\vee=\operatorname{Hom}(W,\F_2)\),
is exactly the restriction of an affine function of \(\lambda\).
The number of nonfree hyperplanes can be \(0,7,8,15\) and no other value.
\end{corollary}
\begin{proof}
Each bit is the sum of \(a_x\bmod 2\) over the subspace, since
all signs disappear. The first assertion follows by reducing
the criterion modulo two. In dimension four put
\(A=\sum_x a_x\bmod 2\) and \(w=\sum_x(a_x\bmod 2)x\).
The bit at \(\ker \lambda\) is \(A+\lambda(w)\), by multiplying by the
indicator \(1+\lambda(x)\). Prescribe \(w\) by the entries on a basis
and adjust \(A\) at zero, setting all other entries to zero.
A nonconstant affine function is one at eight of the sixteen
arguments before zero is removed. The two constant functions
give the other weights. These bits detect nonfreeness by
Theorem~\ref{class18}. In particular pairwise compatibility
alone fails here, since every intersection of distinct
hyperplanes has dimension two and a single nonzero bit is
impossible.
\end{proof}

\paragraph{Open question.}
Which of these compatible class patterns can occur for groups
of actual points satisfying the integral hypotheses of
Theorem~\ref{repair16}? The construction of \(N(u)\) realizes
abstract modules and supplies no arithmetic realization theorem.

\subsection{The exact kernel of all bounded-level tests}
The classification has an intrinsic filtration. Let \(\mathcal C_{\rm int}(W)\)
denote the group of arrays of Theorem~\ref{class18}, identified
at rank one, with zero the regular class. The group law can be
read off by adding two rank-one classes and removing a regular
summand. The theorem makes this independent of the chosen basis.
Write \(\rho_U\) for passage to a subspace \(U\le W\), as above.
These maps are homomorphisms by direct sum and uniqueness of the
rank-one complement.

\begin{proposition}[Depth of the first visible obstruction]\label{depth20}
For every integer \(h\ge2\), including for infinite \(W\),
\[
 \bigcap_{\dim U\le h}\ker\rho_U=2^{h-2}\mathcal C_{\rm int}(W).
\]
If \(\dim W\ge h\) it suffices to test exactly dimension \(h\).
For \(\dim W=d<\infty\) the image of the simultaneous test has
order
\[
     2^{\,\sum_{k=3}^d\binom dk\min(k-2,h-2)}.
\]
A nonzero class is first detected in dimension \(3+e\), where
\(e\) is the greatest integer for which it is divisible by \(2^e\).
\end{proposition}
\begin{proof}
The inclusion from right to left follows from the exponent
bound at each level. A subspace of dimension at most \(h\)
extends to one of dimension \(h\) when the latter exists.
It remains to prove divisibility. Fix a basis \(\mathcal B\)
and lift the coordinates to integers \(a_I\) as in
Theorem~\ref{class18}, always taking zero for a zero coordinate.
Use the function
\[
       f(x_T)=\sum_{\substack{I\subseteq T\\|I|\ge3}}a_I
       \qquad(T\subseteq\mathcal B\text{ finite})
\]
and the normalized determinants \(5^{f(x_T)}\).
For \(j=3,\ldots,h\) we show successively that all \(a_I\)
are divisible by \(2^{j-2}\). At the start of step \(j\) they
are divisible by \(2^{j-3}\), and those of size less than \(j\)
are zero, since the corresponding coordinate moduli divide
\(2^{j-3}\). Put \(g=f/2^{j-3}\bmod 2\).
For independent \(y_1,\ldots,y_j\), freeness on their span
gives
\[
                 \sum_{T\subseteq\{1,\ldots,j\}}
               g\left(\sum_{i\in T}y_i\right)=0 .
\]
Indeed take the difference in that basis, divide the exponent
congruence by \(2^{j-3}\) and reduce modulo two. Now \(g\)
vanishes on sums of fewer than \(j\) basis vectors. For a
larger finite support partition it into \(j\) nonempty parts
and take the \(y_i\) to be their sums. They are independent by
disjointness. Every proper partial sum has smaller support, so
induction on support size gives \(g=0\) everywhere. Integer
inclusion--exclusion now gives the desired divisibility of all
coefficients. This finishes the induction. Dividing the lifts
coordinatewise gives a class, even on an infinite basis, by
Theorem~\ref{class18}.

The order formula follows on taking the quotient coordinate by
coordinate. A nonzero coordinate lies in a finite cyclic group,
so the common divisibility depth of a nonzero array is finite.
The kernel formula at \(h=e+2,e+3\) proves the last assertion.
\end{proof}

In particular, at \(h=3\) the image has binary dimension
\(2^d-1-d-\binom d2\). This also follows by identifying the
kernel on Boolean functions with the functions of degree at
most two. The preceding proof gives every higher layer at once.
For \(d>h\ge2\) the exponent \(2^{d-h}\) on the undetected
classes is attained by placing \(2^{h-2}\) only on the full
basis. These sharpness examples are abstract modules. The
arithmetic realization question after Corollary~\ref{plane19}
therefore applies to each level of this filtration.

\subsection{Application to actual points and a limit of selection}\label{arithproof16}
\begin{corollary}[Points at all levels of one tower]\label{arith16}
In Theorem~\ref{normal15} the same tower and set of parameters
can be chosen so that for both curves and every indicated twist
\(A\), the group \(A(D_\infty)\) has no torsion. The following
conclusions hold simultaneously.
\begin{enumerate}
\item For every intermediate field \(K\) of infinite degree over
\(\Q\), put \(H=\Gal(D_\infty/K)\). There is an isomorphism
\[
             A(D_\infty)\simeq\mathcal L(H,\Z)^{(\mathbb N)}
\]
of discrete \(H\)-modules. Thus for each such \(K\), the groups
\(A(F)\) for all finite extensions \(F/K\) in \(D_\infty\)
have countable free bases over \(\Z[\Gal(F/K)]\) compatible
under trace.
\item Over \(\Q\), for each odd prime \(\ell\) with
\(w_\ell\le\max(h,2)\) there is a trace-compatible choice of
points \(Q_{D,\ell}\in A(D)\) in every finite subfield \(D\)
such that their respective orbits span subgroups of \(\ell\)-power
index. In particular, writing \(R_D=\Z[\Gal(D/\Q)]\), one has
\[
                A(D)=R_D Q_{D,3}+R_D Q_{D,5}
\]
without a degree bound. Each of these orbits alone is a basis
after inverting its indicated prime.
\end{enumerate}
\end{corollary}
\begin{proof}
Adjoin to the avoidance field \(B\) the coordinates of all torsion
of the two original curves over the compositum of the quadratic
fields. This is finite by the two good reductions in the proof
of Theorem~\ref{quarticfamily}. In the construction of
Theorem~\ref{normal15} all the chosen primes are unramified in the
normal closure of this enlargement. Each nonempty squarefree
product gives a quadratic field ramifying at one of them, so
the full multiquadratic extension generated by their square
roots is disjoint from that closure. In particular the original
curve has only rational torsion in \(D_\infty(\sqrt c)\).
A torsion point on its twist over \(D_\infty\) would correspond
to a rational torsion point negated by the involution of
\(D_\infty(\sqrt c)/D_\infty\), which is quadratic by disjoint
support. Such a point is killed by two and hence zero by the
irreducible two-torsion cubic.

Set \(M=A(D_\infty)\) with the discrete topology and take
\(G=\Gal(D_\infty/\Q)\). Each point is defined at a finite
level and invariants are points over the corresponding field.
The completed modules at two are regular by the proof of
Theorem~\ref{normal15}. The ranks there give the other
hypothesis in the last sentence of Theorem~\ref{restrict16},
since all the finite degrees are powers of two. That theorem
applies exactly when \([K:\Q]\) is infinite. Taking invariants
gives the asserted bases for \(F/K\). For (2) apply
Theorem~\ref{repair16} with the singleton \(\{\ell\}\), using
Theorem~\ref{normal15} and automatic freeness in dimensions
at most two. Both \(3\) and \(5\) have \(w_\ell=2\).
\end{proof}

In particular, take any product of \(s\) of the indicated
twists over the same tower, allowing repetitions. Its points
are the direct sum of their modules. By Theorem~\ref{class18}
at most \(s+1\) compatible orbits suffice over every finite
level over \(\Q\), with exactly \(s\) required simultaneously
if and only if the sums of the coordinates of the factors all vanish.

The two assertions use different bases. In (1) no relation
between choices for distinct \(K\) is needed. In (2) an integral
basis consisting of one orbit at every degree over \(\Q\) for
a fixed twist is still open in this construction. The following
obstruction explains why passing successively to homogeneous
blocks at greater precision needs additional arithmetic input.

\begin{proposition}[Obstruction on every infinite affine subspace]\label{limit16}
Fix \(h\ge2\) and let \(W=\bigoplus_{i\ge1}\F_2\), with
\(G=\operatorname{Hom}(W,\{1,-1\})\) in the product topology.
There is a module as in Theorem~\ref{repair16} with \(s=1\)
and integral bases at every level of dimension at most \(h\).
Yet on every infinite dimensional affine subspace \(c+W'\)
of \(W\) the translated determinant data \(x\mapsto u_{c+x}\)
on \(W'\) fail the integral tests in arbitrarily large dimensions,
even after any fixed positive power. Moreover restriction of
this module to any open subgroup still gives nonfree lattices
at arbitrarily large finite levels, even for a fixed positive
number of direct summands equal to the restricted module.
\end{proposition}
\begin{proof}
For \(x\in W\) let \(j(x)\) be the largest index in its support,
with \(j(0)=0\). Put \(u_x=1+2^{h+j(x)}\). We realize these as
actual data of a compatible family of lattices. In the rational
direct sum with formal eigenvectors \(p_x\) of character \(x\)
take at level \(V\) the lattice of all
\[
 \sum_{x\in V} z_x p_x,\qquad z_x\in\Z[1/2],\qquad
                  \sum_{x\in V}z_x u_x e_x\in\Z_2[G_V].
\]
It is stable under the group action and contains the integral
span of the \(p_x\). Evaluation at \(x\) shows
\(|G_V|z_x\in\Z\), by the unit condition and the allowed
denominators. Thus this is a full lattice. At two the indicated
map identifies its completion with the regular module. Indeed
the eigenvectors give an isomorphism over \(\Q_2\), and the
dyadic rational coordinates are dense in the inverse image of
the open lattice \(\Z_2[G_V]\). In a single eigenline the test
is \(z_x\in\Z_2\), giving primitive generator \(p_x\). In a
larger space the group-ring coefficients for a vector supported
on \(V\) just repeat along the fibers of the quotient. Hence
these lattices are nested and equal to the respective invariants
of their union. The trace there agrees with the quotient on
the completed regular modules, since it annihilates the missing
characters and multiplies surviving orbit sums by the relative
degree. This realizes the stated determinants. They all agree
modulo \(2^h\), proving the small-level assertion.

Choose \(y_1,y_2,\ldots\) in \(W'\) with nonempty successive
disjoint supports strictly beyond the support of \(c\).
At each step killing the initial coordinates leaves an infinite
dimensional kernel. In the top multiplicative difference on
the first \(m\) directions, terms whose last direction has
index at least two cancel in pairs by toggling the first
direction. The remaining ratio is \(u_{c+y_1}/u_c\) or
its inverse. Its difference from one has valuation exactly
\(h+j(c)\), and taking a fixed positive power \(k\) raises
this to \(h+j(c)+v_2(k)\). Thus every larger \(m\) fails.

We also show that the infinite index in
Theorem~\ref{restrict16} is essential in general. Here is
the restriction rule in the setting of Theorem~\ref{repair16}.
For any open subgroup \(H\subseteq G\), put
\(C=\{a\in W:a|_H=1\}\), \(n=|C|\). Choose a complement
\(W_0\) to \(C\) in \(W\), so \(W_0\) identifies with the
character group of \(H\). Restriction to \(H\) gives the
same hypotheses with rank \(ns\) and permits oriented
determinants
\[
                        u'_x=\prod_{a\in C}u_{x+a}
                        \qquad(x\in W_0).
\]
Indeed, for finite dimensional \(V\subseteq W_0\), take the
basis \(\mathbf q_{C+V}\) and its translates by a fixed system
of representatives of \(G/H\), including the identity.
These \(n\) rows form a regular basis over the image of \(H\),
which has index \(n\) at that level, compatibly under traces
as \(V\) varies. For \(x\in V\) the direct sum of the old
eigenlattices at \(x+a\) is contained in the new \(x\)-eigenlattice.
It has full rank and index a power of two by the odd idempotents.
Relative to the new dyadic eigenbasis, the old integral bases
together have determinant
\[
                \pm n^{ns/2}\prod_{a\in C}u_{x+a}.
\]
In fact the change before applying the old matrices \(U_{x+a}\)
is the character table of \(G/H\), with columns signed by the
values of \(x\) on the representatives, repeated \(s\) times.
Orthogonality gives determinant of absolute value \(n^{n/2}\)
for a single table. Thus the index equals \(n^{ns/2}\) by
its dyadic valuation. Passing to a basis of the new integral
eigenlattice divides the determinant by this index up to sign.
Orientation fixes the sign and proves the rule.

In the example, choose successive disjoint directions in
\(W_0\) above the supports of all \(a\in C\).
The top difference for \(u'_x\) is now, up to inversion,
\[
         \frac{(1+2^{h+j(y_1)})^n}{\prod_{a\in C}(1+2^{h+j(a)})}.
\]
This is a rational number strictly greater than one, independent
of the dimension. Every fixed positive power differs from one
by an element of finite dyadic valuation, giving failure in all
sufficiently large dimensions. The example concerns abstract
lattices and does not establish failure for a Mordell--Weil group.
\end{proof}

\subsection{Independent windows for the marked primes}\label{windowproof16}
The interior of the exponent range permits a whole rectangle of choices of large divisors. We count distinct classes even when no individual prime is prescribed.

\begin{theorem}[Reciprocal mass of exceptional tuples]\label{windows16}
Keep the assumptions of Proposition~\ref{orbits15} with \(2\le g\le4\) and \(j\ge2\). Use the same integral factorization \(F=bF_1\cdots F_j H\). Choose
\[
 0<a_i<b_i<g,\qquad \sum_i b_i<2,\qquad \theta_i>\max(b_i,g-a_i).
\]
Take ordered tuples \(\boldsymbol\ell\) of distinct primes \(X^{a_i}<\ell_i\le X^{b_i}\), each with a projective root of \(F_i\) modulo \(\ell_i\). Put \(M=\prod_i\ell_i\). Let \(N_{\boldsymbol\ell}\) count distinct square classes with the local, height and rank conditions there, having a primitive representative vector at which each \(F_i\) has order one at \(\ell_i\) and all prime factors of its value are at most \(X^{\theta_i}\). Then \(N_{\boldsymbol\ell}\ll X^2/M\) and for each \(\eta>0\) there is \(c_\eta>0\) such that, for sufficiently large \(X\),
\[
 \sum_{N_{\boldsymbol\ell}<c_\eta X^2/M} M^{-1}\le\eta .
\]
In particular a common odd-support bound \(X^\theta\) for every \(\theta>g-2/j\) permits \(\asymp X^2\) distinct classes.
\end{theorem}
\begin{proof}
For the upper bound choose roots at all the primes. There are at most \(g^j\) choices. In the resulting lattice of determinant \(M\), either the vectors in the height box span at most one rational line or the second minimum is \(O(X)\). In the latter case the planar row bound of Proposition~\ref{orbits15} is \(O(X^2/M)\), since \(\lambda_1\lambda_2\asymp M\). In the former the line gives at most one class and \(M<X^2\).

For the lower bound fix one root at each eligible prime and the coset modulo \(m\) and rectangle of that proposition, shrinking the rectangle inside the open unit box by positive dilation. Write \(\Delta=2-\sum_i b_i>0\) and choose \(0<\sigma<\Delta/2\). Discard tuples with \(\lambda_1<M X^{-1+\sigma}\). In a dyadic range \(D\le M<2D\) a nonzero witness has norm at most \(2D X^{-1+\sigma}\). Each such vector specifies boundedly many tuples since each \(F_i\) is irreducible of degree at least two, hence nonzero on the vector, and of polynomial size in \(X\). There are \(O(D^2 X^{-2+2\sigma})\) possible witnesses, with zero if the radius is below one. Summing the reciprocal masses over dyadic \(D\ll X^{2-\Delta}\) costs \(O(X^{2\sigma-\Delta})=o(1)\).

For the other tuples a reduced basis has lengths \(O(X^{1-\sigma})\). Tile the plane with translates of the half-open parallelogram on the basis vectors scaled by \(m(2j+1)\), starting at a point of the local coset modulo \(m\). All tiles meeting the concentric half rectangle are inside the full dilated rectangle for large \(X\). Area comparison gives \(\gg X^2/M\) such tiles. Each contains a full grid of the coset, and the \(2j\) linear exclusions of Proposition~\ref{orbits15} leave a survivor. Each selected prime divides exactly its own factor once. Its cofactor is \(O(X^{g-a_i})\). Passing to primitive coordinates removes only factors and cannot remove any \(\ell_i\). Projective local classes are unchanged.

To control repetitions we may discard an arbitrarily small fixed proportion of \(X^2\) vectors in the entire box. Start by discarding gcd above a large fixed \(D_0\) as in Theorem~\ref{pair14}. On the remaining vectors consider the first two factors. For a prime power \(q^e\) the number of primitive directions of height at most \(X\) on which either factor vanishes modulo \(q^e\) is \(O(1+X^2/q^e)\). Indeed there are boundedly many projective roots, by simple lifting away from a fixed set. At a fixed bad prime use the two integral charts. A Bezout identity for the polynomial and its derivative bounds the derivative order by a constant \(a\) at all solutions of sufficiently high order \(e\). For \(e>2a\) in this range Hensel's lemma puts each solution within order \(e-a\) of a local root. This again leaves boundedly many classes. In one class the lattice has determinant \(q^e\), and the two cases of the upper bound above apply. Each direction has at most \(2D_0\) remaining vectors, with extra factors from the gcd costing bounded logarithm per vector.

For \(0<\kappa<1/4\), sum the logarithms of the parts supported at \(q\le X^\kappa\) of \(|F_1 F_2|\), with multiplicities. The bound just proved gives
\[
 \ll_{D_0} X^2(1+\kappa\log X)+X^\kappa\log X
\]
by summing \((\log q)/q^e\) geometrically and using \(q^e\ll X^g\) on primitive vectors. Discard vectors with this small part above \(X^{1/2}\), at cost \(O_{D_0}(\kappa X^2)+o_{D_0}(X^2)\). Squares of primes \(q>X^\kappa\) in either factor cost
\[
 \ll_{D_0} X^{2-\kappa}+ X^{g/2}/\log X=o(X^2)
\]
by the same direction estimate and the prime counting upper bound. The saving for quartics uses the logarithm. Large primes cannot divide two distinct factors by the fixed resultants.

Now the product of all primes above \(X^\kappa\) in the first two factors has size \(\gg X^{2g-1/2}\) on each survivor, with \(O_g(1/\kappa)\) primes, each of odd order in \(F\). The rectangle ensures both factors have absolute size comparable to \(X^g\). For a fixed class take this product from one survivor. Every other survivor of that class reduces to a projective root of \(F\) at each such prime. For a common assignment of roots any two vectors have determinant divisible by that product, hence zero. There are boundedly many assignments and at most \(2D_0\) vectors per line. Discarding the finite exceptional directions of Lemma~\ref{gram8} costs only \(O_{D_0}(1)\) vectors.

Each discarded vector appeared for boundedly many prime tuples, independently of \(D_0,\kappa\), by the fixed positive lower exponents. If a tuple loses half its initial lower bound it accounts for at least \(cX^2/M\) discarded incidences for a fixed \(c>0\). Choose \(D_0\) large and then \(\kappa\) small to make the reciprocal mass of all such tuples less than \(\eta/2\). The short-vector exception costs less than the remaining \(\eta/2\) eventually. Bounded multiplicity proves the assertion.

Finally choose all windows just below \(2/j\), so \(\theta_i=\theta\) is admissible. The other factors have size \(O(X^{g-1})\). The reciprocal mass is bounded below by a positive constant by partial summation over completely split primes, since repeated-prime diagonals have mass \(o(1)\) by summing reciprocal squares. Choose \(\eta\) below half this lower bound. Each class contains the chosen primes in its squarefree representative of polynomial size and thus supports boundedly many tuples. Summing proves the last claim.
\end{proof}

For a finite comparison consider the two quadratic factors \(u^2+v^2,u^2+2v^2\). In \(1\le u\le v\le X\) with \(\gcd(u,v)=1\), the factors are coprime by subtraction. The following counts are numbers of distinct squarefree parts of their product, with the indicated largest allowed prime of odd order.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
\(X\)&Pairs&\(\lfloor\sqrt X\rfloor\)&\(X\)&Unrestricted\\
\midrule
64&1260&2&54&1259\\
256&19948&5&876&19941\\
1024&318964&24&15765&318934\\
2048&1275586&69&64847&1275542\\
\bottomrule
\end{tabular}
\end{center}
The independent square-removal and trial-division checks are recorded with \texttt{orbits16\_cpu.py} and the prime-stream receipts. These are finite class counts before specialization exclusions. They give no uniform lower bound at or below the endpoint.

\section{Examples and limits}\label{examplesii}
The first two values \(1048641\) and \(6912121\) share 43. They illustrate why individual squarefreeness does not suffice for the discriminant formula. The first and third values \(1048641=3\cdot11\cdot43\cdot739\) and \(21807281=163\cdot353\cdot379\) are coprime. They give degree four, rank at least two, analytic rank at least four and, by (R), algebraic rank at least four. The count concerns only the displayed family. We do not assert that rank equals its lower bound.

For \(1\le n\le20000\) factorization gives \(16070\) squarefree
values. Inclusion--exclusion on common prime supports gives
\(102817498\) unordered coprime pairs. The computation in
\texttt{cpu.py} is independent of the limiting argument.

\subsection{Binary forms and certificates}
For a wider test than the single progression in Theorem~\ref{sextic}, take odd
\(1\le u\le2047,\ 1\le v\le511,\ u>4v,\ \gcd(u,v)=1\).
Keep \(A_*=G/16\) integral, squarefree and prime to \(3\), with \(3A_*\equiv1\bmod8\) and \(3A_*\) a nonzero square modulo seven. The proof in Section~\ref{sxpoints} still works. The odd factors \(B,C/16\) exceed one and are coprime, and the local sign test is unchanged. The \(2{,}826\) accepted pairs yield distinct values in this range and \(2{,}771{,}434\) unordered pairs of coprime values. For example \((15,1)\) gives \(A_*=721579\). The associated field \(\Q(\sqrt{2164737})\) has rank at least two for \(E\). This is an illustration of the bound, with no claim that the rank is exactly two.

\subsection{A field specified by 106 generators}
For the exact progression of Theorem~\ref{sextic} write \(u=15+2688i\), \(v=1+2688j\), \(0\le i\le128\), \(0\le j\le32\). Of the \(2145\) pairs with \(u>4v\), \(1730\) give squarefree \(A_*\), all distinct. There are \(1{,}037{,}247\) unordered coprime pairs of these values. In lexicographic order on \((i,j)\), keep a squarefree value if it shares no prime with any previously kept value. This gives \(106\) values. The first three correspond to \(u=15,5391,10767\) and \(v=1\), with respective prime supports
\[
 \{23,137,229\},\; \{5,233,15583,5812577,14539529\},\;
 \{13,43,1409,6329,1348379,14486999\}.
\]
Thus already these three give a degree-eight field of rank at least six. Taking all \(106\) gives a specified field of degree \(2^{106}\), rank at least \(212\) and fine corank at least \(106\) at every prime. These are consequences of Theorem~\ref{sextic} applied to the listed inputs. Maximality of the selection is not needed, and the rank estimate grows linearly in the logarithm of the degree.

\subsection{An enlarged search in the same progression}
Take \(0\le i\le512\), \(0\le j\le128\) with the same \(u,v\) and inequality \(u>4v\). Of the \(33153\) admissible grid positions before testing squarefreeness, \(26594\) pass and their values are distinct. For each prime \(p\) occurring, let \(f_p\) be the number of passing values divisible by \(p\). Order the passing values by increasing
\[
 \sum_{p\mid A_*}(f_p-1)
\]
and then by lexicographic grid index. Accept a value exactly when it shares no prime with the previously accepted ones. The resulting list has \(875\) entries. By Theorem~\ref{sextic} it specifies a field of degree \(2^{875}\) with rank at least \(1750\), and everywhere locally trivial corank at least \(875\) for every prime. This procedure does not optimize the list length.

\subsection{An explicit simultaneous field from local tests}
Let \(\mathcal P_{24}\) consist of the primes \(q\le2^{24}\)
outside \(\{2,3,7,23,37\}\) split in both
\(\Q(\sqrt{-7})\) and \(\Q(\sqrt{-23})\) for which \(X^3-4X+2\)
and \(X^3-6\) are irreducible modulo \(q\). Define
\[
 U_{24}=\ker\!\left(\F_2^{\mathcal P_{24}}\longrightarrow
   (\Z/8\Z)^\times,\quad (a_q)_q\longmapsto \prod_q q^{a_q}\bmod8\right).
\]
Take \(D_{24}\) generated by the square roots of all these kernel
products. The map to square classes is injective by prime
factorization. Irreducibility gives order three on both
two-torsion groups, so both discriminant classes \(37,-3\)
are squares modulo \(q\). Reciprocity implies that each \(q\)
is a local square at three and 37. By the kernel condition every
product used is also a square at two. The proof of
Theorem~\ref{twin14} therefore applies to \(D_{24}\) and all
its subfields for the two original curves. The dyadic localization
proof in Section~\ref{normalproof15} uses just splitting at two
and the regular module and applies as well. Since the
Tate--Shafarevich groups have odd order, the Kummer sequence
and reduction modulo \(2^n\) give, for each \(A=E_*, E_\diamond\)
and each \(D\subseteq D_{24}\),
\[
 A(D)/2^n A(D)\ \simeq\ \Sel_{2^n}(A/D)\
      \simeq\ \prod_{v\mid 2} A(D_v)/2^n A(D_v)
                  \qquad(n\ge1).
\]
This realizes the two maps of \cite[Corollary 9.4]{selmer}.

The recorded numbers of accepted primes in the four classes
\(1,3,5,7\bmod8\) are \(7381,7466,7501,7485\), respectively.
Thus the map to residues is onto and the dimension is
\(29833-2=29831\). This gives a field of degree \(2^{29831}\)
with both ranks of each curve equal to the degree. Disjoint
pairing within equal residue classes would give only \(14915\)
independent products. The rank assertion is deduced from the
rational twist theorem and the local tests.

The script \texttt{checks/local15\_cpu.py} uses Eratosthenes,
reciprocity and cubic splitting tests. For \(q\equiv1\bmod3\)
the second cubic splits precisely when six is a cube.
For the first we give the details. In the prime field put
\(a,b=-1\pm\sqrt{-37/27}\), so \(ab=(4/3)^3\).
The square root exists by the two discriminant conditions.
For a cube root \(u\) of \(a\), let \(v=4/(3u)\). The three
roots are \(\zeta^i u+\zeta^{-i}v\) for \(0\le i\le2\), where
\(\zeta\) is a primitive cube root of unity in the prime field.
Expansion proves the equation, and the roots are distinct since
\(a\ne b\). If \(a\) is a cube all roots lie in the prime field.
Conversely the inverse three-term Fourier transform recovers
\(u\) from a split triple, so \(a\) is a cube. The recorded output is in the corresponding text file.

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880774}{\texttt{10.5281/zenodo.25880774}}.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

The independent finite checks in \texttt{tower16.py} compare the
correction exponents of Theorem~\ref{repair16} with inverse
character sums, test the predicted freeness of direct sums
and exhibit the cancellations in Proposition~\ref{limit16}.
They use only integer arithmetic and do not test an assertion
of infinite selection.

The program \texttt{checks/tower15.py} checks the signed
character congruences of Lemma~\ref{glue15} in degree eight
and compares the multiplicative test with inverse character
sums through degree 256. It also checks the prime assignment
multiplicities in Theorem~\ref{transfer15} on three primes.
It does not compute generators of the Mordell--Weil groups.

Run \texttt{python3 checks/tower14.py} from the source directory
to reproduce the small-prime checks of Lemma~\ref{base24314} and
a finite test of the joint Frobenius and local conditions of
Theorem~\ref{twin14}. This does not compute Heegner logarithms
or verify analytic ranks.

The script \texttt{rank13.py} tests finite smooth configurations
for one split curve and checks the support and the local square
classes of all products in a simplex construction for the curve
of conductor 37. It checks the relevant Frobenius conditions by
testing the two-division cubic for roots modulo the selected
primes. It uses \(y^2=x^3-x\) for the smooth test, taking
\(v=16Pt\) for \(t=1,9,17,25\) with \(P\) the product of
the prescribed primes. It requires \(v<u\), \(u+v\le10^6\),
\(u\equiv P\bmod8\) and all prime divisors of
\(u(u-v)(u+v)\) strictly below the first specified prime.
It verifies the twist equation and uses the nonintegral abscissa
of the double as a certificate of infinite order. The single prime
907 gives 4956 distinct classes and the pair 151 and 157 gives
eleven. Some smaller tests give none. For \(37\mathrm{a}1\)
the script checks the local squares at 2, 3 and 37 and all
nonzero products through five generators. At five generators
each of the 31 nonzero classes has exactly 32 prime factors.
The analytic input on twists is the theorem of Kriz and Li.
No finite check proves a growth rate or a starting index.

The script \texttt{rank12.py} checks the affine exponent inequalities at both endpoints of \(0\le\delta\le1/200\). It also tests the interpretation of a last prime on \(y^2=x^3+ax+b\) for \((a,b)=(-1,0),(1,2),(1,1)\). It takes coprime \(1\le u,v\le240\), square classes supported on good primes in \([7,997]\), and requires squares at infinity, two, three and five. It tests the integral twist equation and discards points whose double has integral abscissa. The Nagell--Lutz criterion leaves \(47,48,65\) distinct certified classes respectively. On this finite prefix we order primes by their value for split cubics or first-kind primes and by their square otherwise, breaking ties by norm. Grouping by the last prime gives maximum observed class counts \(2,2,3\). Empty groups are allowed in a finite prefix. These examples test character membership and do not locate the asymptotic threshold.

The additional test \texttt{local11.py} takes the same triples and rank criterion as below. It retains only positive squarefree classes that are squares at \(2,3,5\). For \((A,B)=(1,1),(1,0),(-1,0)\) this leaves \(165,5,30\) independent classes respectively. At the unramified primes \(193,19,59\), respectively, the Legendre character is negative on \(83,4,17\) of them. Thus the final quadratic step above the kernel of this character in the space of classes supplies at least these gains. These small samples test the local conditions and the interpretation of a hyperplane. They do not test the asymptotic order of growth.

The program \texttt{three\_primes.py} tests the short-vector construction on \(y^2=x^3+Ax+B\) over \(\Q\). Take the first forty completely split good primes at least \(101\). For each increasing triple assign the least, middle and largest roots respectively and reduce the resulting two-dimensional lattice by nearest-integer reduction. Keep the nonzero values for which each assigned valuation is one after removing the common divisor of the coordinates. If \(vF(u,v)=dz^2\) with \(d\) squarefree, check the point \((du/v,d^2z/v^2)\) on the integral twist with coefficients \(Ad^2,Bd^3\). Retain only points whose doubles have nonintegral abscissa, hence of infinite order by Nagell--Lutz. Binary elimination on the sign and prime parities gives
\[
\begin{array}{c|rrr}
(A,B)&\text{last prime}&\text{distinct classes}&\text{span dimension}\\\hline
 (1,1)&1741&7106&2030\\
 (1,0)&593&7661&648\\
 (-1,0)&313&9879&465
\end{array}
\]
Each row gives a lower bound on rank gain equal to the number of distinct classes in the multiquadratic field of the indicated dimension. These finite examples impose neither avoidance nor local conditions. They illustrate character reuse and do not test an asymptotic constant.

The independent check \texttt{self6.py} verifies the split reduction orders and the polynomial identity of the self-twist isogeny in Corollary~\ref{cm6}.

The script \texttt{rank5.py} checks the three finite certificates in Corollary~\ref{rankthree5}, including all group orders, the matrices and the equations. It also checks the degree-twelve factorization in the example of Proposition~\ref{split12}.

In the enlarged search \texttt{r3\_grid\_cpu.py} factors the
values, verifies the two rational sections and checks all pairwise
gcds in the selected list. The list and its complete prime supports appear in \texttt{r3\_selected.csv}. The script \texttt{quartic.py} checks the quartic example.

The exact progression uses \texttt{strict\_progression.py} and \texttt{strict\_parameters.csv}. Each of the three factors \(B,C_+/2,C_-/8\) is below \(2^{40}\) in this box. They are factored separately. The products and coordinates of the two sections use arbitrary precision. The column \texttt{greedy\_selection} marks the retained values.

The program \texttt{sextic\_cpu.py} checks the larger residue
set by arbitrary-precision factorization and verifies both
rational sections. Symbolic checks of the octic, section identities
and local examples are in \texttt{identities.py}.

Run \texttt{python3 checks/growth18.py} for the small-cube tests
of Theorem~\ref{class18}. These enumerate every class in dimensions
three and four and check recovery of the coordinates and their
addition. The output is in \texttt{checks/growth18.txt}.

\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. In \texttt{RingIdentities.lean}, \texttt{splitCubic} verifies the factorization of the cubic defining \(2A(n)\) in Theorem~\ref{fields}. The binary calculation in \texttt{ranks\_check.py} checks the character evaluation vectors used for Theorem~\ref{every13}. These calculations do not address the density estimate or the passage from individual points to the rank of a tower.

\section*{Provenance}

ChatGPT and Codex assisted with literature searches, mathematical arguments, calculations, adversarial checks, programs and drafting. The external formal proofs have not been replayed here.

\end{document}